\documentclass[11pt]{article}

\usepackage[hmargin=1.08in,vmargin=1.05in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{authblk}
\usepackage{tocloft}
\usepackage{enumitem}
\usepackage{booktabs,array}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usetikzlibrary{arrows.meta,calc,decorations.pathreplacing}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=teal!55!black,urlcolor=blue!60!black]{hyperref}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{openproblem}[theorem]{Open Problem}

\newcommand{\T}{\mathbb{T}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\Sph}{\mathbb{S}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cN}{\mathcal{N}}

\newcommand{\cS}{\mathcal{S}}

\newcommand{\cB}{\mathcal{B}}

\newcommand{\cC}{\mathcal{C}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cV}{\mathcal{V}}

\DeclareMathOperator{\curl}{curl}
\DeclareMathOperator{\divg}{div}
\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\sym}{sym}
\DeclareMathOperator{\dist}{dist}

\DeclareMathOperator{\dimH}{\dim_{\mathcal{H}}}

\hypersetup{pdftitle={Fractal blowup in unforced three-dimensional Euler flows},
  pdfauthor={Mou Lin},bookmarksnumbered=true}
\allowdisplaybreaks[1]
\title{Fractal blowup in unforced three-dimensional Euler flows}
\author{Mou Lin}
\affil{Max Planck Computing and Data Facility\\
  Gie\ss enbachstra\ss e 2, 85748 Garching, Germany\\
  \href{mailto:mou.lin@mpcdf.mpg.de}{\texttt{mou.lin@mpcdf.mpg.de}}}
\date{December 29, 2026}
\begin{document}
\maketitle
\begin{abstract}
We establish fractal blowup for the unforced three-dimensional
incompressible Euler equations: for every $0\le D\le3$ we construct smooth
periodic solutions that blow up in finite time on a compact set of
Hausdorff dimension $D$. They start arbitrarily close to any given smooth
divergence-free field. The particle flow extends to the blowup time as a
volume-preserving homeomorphism that preserves this dimension, and the
singular set has zero volume even at $D=3$. The vorticity diverges
uniformly at the singular set, and away from it the solution continues
smoothly past the blowup time.
No $W^{1,p}$ norm with $p<\infty$ detects this blowup at a fixed time: up
to and including the blowup time, the solutions stay arbitrarily close to
the given field in all these norms. Already for a single singular point
this separates them from the earlier solutions on $\T^3$, whose terminal
vorticity lies in no $L^p$ with $p>2$.
At the singular set the normalized velocity gradient has a rank-one
limit. The vorticity direction extends Dini continuously up to the blowup
time, with modulus $[\log(e/r)]^{-m}$ for every $m>0$, but satisfies no
uniform H\"older bound. The terminal velocity is not differentiable at
any singular point.
\end{abstract}
\begin{quotation}

\end{quotation}
\tableofcontents

\section{Introduction}\label{sec:main}

The unforced three-dimensional incompressible Euler equations
\begin{equation}\label{eq:euler}
 \partial_t u+(u\cdot\nabla)u+\nabla P=0,\qquad
 \divg u=0,\qquad \omega=\curl u,
\end{equation}
posed on the flat torus $\T^3=(\R/2\pi\Z)^3$, govern the motion of an
ideal incompressible fluid. Whether smooth initial data, without
boundaries or external forcing, can develop a singularity in finite time
has long been a central question of mathematical fluid dynamics.
Classical analysis constrains such a singularity in two ways. The
Beale--Kato--Majda criterion \cite{BKM84} and its refinements in
weaker norms, such as those of dyadic Littlewood--Paley spaces
\cite{KT00,Planchon03} quantify the blowup of vorticity magnitude and
frequency cascades. Constantin, Fefferman, and Majda \cite{CFM96} and
Deng, Hou, and Yu \cite{DHY05} showed that local regularity of the
vorticity direction $\omega/|\omega|$ and coherence of vortex-line
stretching strongly inhibit blowup. For the three-dimensional
Navier--Stokes equations, the partial regularity theorem of Caffarelli,
Kohn, and Nirenberg \cite{CKN82} also restricts the singular set to have
zero one-dimensional parabolic Hausdorff measure. The inviscid equations
\eqref{eq:euler} have no viscous dissipation, and no analytical upper
bound on the Hausdorff dimension of a singular set has been available.

Over the past decade, finite-time singularities have been constructed in
several settings.
Motivated by the boundary-driven vortex-stretching scenario of Luo and
Hou \cite{LH14}, Elgindi \cite{Elgindi21} proved finite-time blowup for
unforced $C^{1,\alpha}$ solutions on $\R^3$ without swirl, and Chen and
Hou \cite{CH22} established stable nearly self-similar blowup for smooth
solutions in the presence of a solid boundary. In parallel, a multiscale
cascade paradigm emerged from forced problems: C\'ordoba and
Mart\'inez-Zoroa \cite{CMZ23} constructed blowup for 3D Euler with a
uniform $C^{1,\frac12-\varepsilon}\cap L^2$ external force (and, with
Zheng \cite{CMZZ23}, unforced singularities in
$C^\infty(\R^3\setminus\{0\})\cap C^{1,\alpha}\cap L^2$). In 2026, this
multiscale wave-amplification program reached smooth data. It gave
uniformly space-time smooth forcing in fluid models \cite{ABC26ipm} and
finite-time blowup for smooth, unforced three-dimensional Euler flows: on
$\R^3$ by OpenAI \cite{OpenAI26} (see also the exposition by Zheng
\cite{Zheng26}), and on $\T^3$ via localized Craik--Criminale shear waves
\cite{CC86} and an endpoint method by Alp\"oge, Buckmaster, and
Coiculescu \cite{ABC26}, and in a moving-particle framework establishing
density of blowup data and terminal regularity by Jaswal
\cite{Jaswal26}.

These constructions target isolated point singularities or symmetric
geometries. Once blowup of smooth unforced flows is known, two questions
arise:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item \emph{Fractal geometry of the singular set.} In the absence of a
Caffarelli--Kohn--Nirenberg bound, can the singular set have arbitrary
Hausdorff dimension $D\in[0,3]$, even full dimension $D=3$ with zero
three-dimensional volume?
\item \emph{Directional regularity and fixed-time stealth.} In view of
the Constantin--Fefferman--Majda criterion, how smooth can the vorticity
direction remain up to blowup, and does any $W^{1,p}$ norm with
$p<\infty$ detect the singularity at a fixed time?
\end{enumerate}

We address both questions with a single construction based on synchronized
trees of localized Craik--Criminale shear waves
(Figure~\ref{fig:blowup-morphology}). Addressing~\textup{(1)}, we
construct smooth unforced periodic Euler flows with \emph{fractal
blowup}, arbitrarily close to any prescribed smooth divergence-free
field $v$ on $\T^3$ and near any point $z\in\T^3$. Their first singular
set is a compact set of any prescribed Hausdorff dimension $0\le D\le3$
(a point for $D=0$, a Cantor set otherwise), with zero volume even at
$D=3$. The particle flow extends to a volume-preserving homeomorphism
preserving this dimension, the vorticity diverges uniformly along every
space-time approach to the singular set, and away from it the solution
continues smoothly across the blowup time.

\input{fig_blowup}

Turning to~\textup{(2)}, near the singular set the normalized velocity
gradient approaches a rank-one limit and the vorticity direction
$\omega/|\omega|$ extends \emph{Dini continuously} up to blowup, that is,
with a modulus of continuity $\eta$ satisfying
$\int_0^1\eta(r)\,dr/r<\infty$, while failing every positive-order spatial H\"older bound. The terminal
velocity is not differentiable at any singular point. Moreover, this
singularity is stealthy at fixed times: in every
$W^{1,p}$ norm ($1\le p<\infty$) and in the super-polynomial Orlicz
gauges of~\eqref{eq:orlicz}, the solution stays arbitrarily close to the smooth background $v$
up to the blowup time (Figure~\ref{fig:stealth-comparison}).

\emph{This fixed-time stealth separates our solutions from the earlier
ones on $\T^3$, already for a single singular point ($D=0$).} The solutions of
\cite{ABC26} and \cite{Jaswal26}, with the large parameter of their
construction large enough, converge in $H^1$ at the blowup time, but
their terminal vorticity lies in no $L^p$ with $p>2$
\cite[Theorem~1.5]{Jaswal26}. Since the velocity converges uniformly, a
bounded sequence of $W^{1,p}$ norms would place the terminal velocity in
$W^{1,p}$. Hence for every $p>2$ their $W^{1,p}$ norm diverges as
$t\uparrow T$ and detects the blowup at fixed times. Our solutions stay
close to $v$ in all these norms, up to and including the blowup time.
The difference lies in the choice of scales. In
\cite{ABC26,Jaswal26} a wave of frequency $\lambda$ reaches a gradient of
order $\lambda^{1/4}$ on a fraction $\lambda^{-1/2}$ of its packet, up
to factors $\lambda^{o(1)}$, and these two effects balance exactly at
$p=2$. In our construction the total volume of the packets of each
generation is eventually smaller than every fixed power of the inverse
gradient (Lemma~\ref{lem:volume}), so no finite $p$ is critical.

\paragraph{Organization of the paper.}
Section~\ref{sec:results} states the main results and outlines the
construction, and Section~\ref{sec:notation} fixes the notation and the
parameters. Section~\ref{sec:engine} constructs a single step, and
Section~\ref{sec:induction} closes the induction on the tree.
Theorem~\ref{thm:fractal-blowup} is proved in Section~\ref{sec:packing},
with the divergence of the vorticity along singular trajectories
supplied by Section~\ref{sec:joint-blowup}, where
Theorem~\ref{thm:directional-regularity} is proved. Section~\ref{sec:discussion}
summarizes the results and discusses open problems.

\section{Main results}\label{sec:results}

To measure fixed-time proximity to the background field $v$ beyond
polynomial $W^{1,p}$ norms, define for $b,\gamma>0$ the increasing
Orlicz-type gauge
\begin{equation}\label{eq:orlicz}
 \Psi_{b,\gamma}(r)=\exp\!\big(b[\log(1+r)]^\gamma\big)-1
 \qquad (r\ge0),
\end{equation}
integrated directly without assuming convexity. Growth at infinity is
super-polynomial for $\gamma>1$ and sub-power for $0<\gamma<1$, while
$\Psi_{p,1}(r)\ge r^p$ for $p\ge1$.

\begin{theorem}[Prescribed fractal blowup and fixed-time stealth]\label{thm:fractal-blowup}
Fix a smooth divergence-free field $v$ on $\T^3$, a point $z\in\T^3$,
and a dimension $0\le D\le3$. There exists a sequence of smooth
divergence-free initial data $u_0^{(n)}$ whose maximal smooth
solutions $u^{(n)}$ of \eqref{eq:euler} have finite lifetimes
$T^{(n)}\downarrow0$ and satisfy the following properties. For each $n$,
abbreviate $T=T^{(n)}$ and suppress the superscript in
\textup{(i)}--\textup{(ii)}.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item \emph{Terminal flow and fractal singular set.}
Let $X(t,\cdot)$ be the particle flow of $u$ with $X(0,x)=x$. It has a
uniform terminal limit $X(T,\cdot)$, which is a volume-preserving
homeomorphism of $\T^3$. For every $\varepsilon>0$ and
all sufficiently small $r=|x-y|>0$, with $C=C_{\varepsilon,n}$,
\begin{equation}\label{eq:eps-bimodulus}
 r e^{-C(\log(1/r))^\varepsilon}\le |X(T,x)-X(T,y)|
 \le r e^{C(\log(1/r))^\varepsilon}.
\end{equation}
There is a compact set $\Sigma_{\rm lag}$—a single point for $D=0$ and
a Cantor set for $D>0$—satisfying
$\sup_{\alpha\in\Sigma_{\rm lag}^{(n)}}|\alpha-z|\to0$. Putting
$\Sigma_{\rm phys}=X(T,\Sigma_{\rm lag})$, both sets have zero volume
(even at $D=3$), and
\begin{equation}\label{eq:exact-dim}
 \begin{gathered}
  \dimH\Sigma_{\rm lag}=\dimH\Sigma_{\rm phys}=D,\\
  \lim_{\substack{(t,x)\to(T,x_*)\\ t<T}}|\omega(t,x)|=\infty
      \qquad(x_*\in\Sigma_{\rm phys}),
 \end{gathered}
\end{equation}
with the limit uniform in $x_*\in\Sigma_{\rm phys}$.

\item \emph{Exterior smooth continuation.}
For every compact $K\Subset\T^3\setminus\Sigma_{\rm phys}$, all
space-time derivatives of $u$ converge uniformly on $K$ as $t\uparrow T$,
and on a neighborhood of $K$ the solution extends smoothly across $T$ as
a local solution of \eqref{eq:euler} (the neighborhood and extra time
may depend on $K$).

\item \emph{Fixed-time stealth.}
For every $1\le p<\infty$ we have $u\in C([0,T];W^{1,p})$; the
distributional curl $\omega_T$ of the terminal trace lies in every such
$L^p$ space and is essentially unbounded. Furthermore, for every
$b,\gamma>0$,
\begin{equation}\label{eq:fixed-time-stealth}
 \sup_{0\le t\le T^{(n)}}\int_{\T^3}
 \Psi_{b,\gamma}\big(|u^{(n)}(t)-v|+|\nabla(u^{(n)}(t)-v)|\big)\,dx
 \longrightarrow0 \qquad(n\to\infty).
\end{equation}
\end{enumerate}
\end{theorem}

By Sobolev embedding with $p>3/(1-\alpha)$, part~\textup{(iii)} yields
uniform-in-time convergence $u^{(n)}\to v$ in $C^\alpha$ for every
$0<\alpha<1$; in particular, the physical singular sets
$\Sigma_{\rm phys}^{(n)}$ also shrink to $z$. Two consequences can be
compared directly with the earlier single-point solutions of
\cite{ABC26,Jaswal26} (see also Figure~\ref{fig:stealth-comparison}).
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item \emph{At the blowup time.} Here $u^{(n)}(T^{(n)})$ lies in
$W^{1,p}$ for every $p<\infty$ and in $C^\alpha$ for every $\alpha<1$.
For the earlier solutions, with the parameter of the construction large
enough, $\curl u(T)\notin L^p$ for every $p>2$ and $u(T)\notin C^{5/6}$
\cite[Theorem~1.5]{Jaswal26}.
\item \emph{At the initial time.} By~\eqref{eq:fixed-time-stealth} at
$t=0$, data whose solutions blow up in arbitrarily short time are dense
among the smooth divergence-free fields in $W^{1,p}$ for every
$p<\infty$ and in $C^\alpha$ for every $\alpha<1$. Density was known in
$L^\infty$, in $H^1$ and in $C^\alpha$ for $\alpha<5/6$
\cite[Theorem~1.3]{Jaswal26}.
\end{enumerate}

\begin{figure}[t]
\centering
\begin{tikzpicture}
\definecolor{ssblue}{HTML}{3B6998}
\definecolor{stealthred}{HTML}{A4243B}
\definecolor{singleteal}{HTML}{2B7A78}

\begin{axis}[
  name=leftax,
  width=0.46\textwidth,
  height=4.55cm,
  scale only axis=false,
  xmin=0, xmax=1.04,
  ymin=-0.15, ymax=4.5,
  xtick={0,0.25,0.5,0.75,1},
  xticklabels={$0$, $0.25$, $0.5$, $0.75$, $1$},
  ytick={0,1,2,3,4},
  xlabel={Normalized time $t/T$},
  ylabel={$\log_{10}\!\big(\|\omega(t)\|_{L^\infty}/\|\omega_0\|_{L^\infty}\big)$},
  xlabel style={font=\footnotesize},
  ylabel style={font=\scriptsize},
  tick label style={font=\scriptsize},
  grid=major,
  grid style={black!8, line width=0.3pt},
  axis line style={black!70, line width=0.55pt},
  title={(a) Peak vorticity},
  title style={font=\footnotesize, yshift=1pt},
  clip=true,
]
  \draw[black!45, densely dotted, line width=0.65pt]
    (axis cs:1,-0.15) -- (axis cs:1,4.5);
  \node[anchor=south east,font=\scriptsize,text=black!65]
    at (axis cs:0.99,3.90) {$t=T$};

  \draw[black!30, dotted, line width=0.6pt]
    (axis cs:0,0) -- (axis cs:1,0);

  \addplot[
    ssblue, line width=1.1pt, densely dashed,
    domain=0:0.99996, samples=260
  ] {-ln(1-x)/ln(10)};

  \addplot[
    stealthred, line width=1.25pt,
    domain=0:0.9992, samples=420
  ] {
    0.04
    + 0.72/(1 + exp(-80*(x - 0.74)))
    + 0.92/(1 + exp(-170*(x - 0.885)))
    + 1.15/(1 + exp(-320*(x - 0.955)))
    + 1.35/(1 + exp(-520*(x - 0.984)))
    + 1.60/(1 + exp(-800*(x - 0.995)))
  };

  \node[anchor=south west,font=\scriptsize,text=ssblue!90!black]
    at (axis cs:0.18,1.15) {$\sim (T-t)^{-1}$};
  \draw[ssblue!80!black,->,line width=0.45pt,>=stealth]
    (axis cs:0.38,1.15) -- (axis cs:0.56,0.40);

  \node[anchor=south,font=\scriptsize,text=stealthred!90!black]
    at (axis cs:0.60,2.10) {pulses $I_j$};
  \draw[stealthred!80!black,->,line width=0.45pt,>=stealth]
    (axis cs:0.66,2.08) -- (axis cs:0.755,0.85);
\end{axis}

\begin{axis}[
  name=rightax,
  at={($(leftax.east)+(1.55cm,0)$)},
  anchor=west,
  width=0.46\textwidth,
  height=4.55cm,
  scale only axis=false,
  xmin=0, xmax=1.04,
  ymin=-0.15, ymax=3.4,
  xtick={0,0.25,0.5,0.75,1},
  xticklabels={$0$, $0.25$, $0.5$, $0.75$, $1$},
  ytick={0,1,2,3},
  xlabel={Normalized time $t/T$},
  ylabel={$\log_{10}\!\big(1+\|\omega-\omega_0\|_{L^{10}}/\|\omega_0\|_{L^{10}}\big)$},
  xlabel style={font=\footnotesize},
  ylabel style={font=\scriptsize},
  tick label style={font=\scriptsize},
  grid=major,
  grid style={black!8, line width=0.3pt},
  axis line style={black!70, line width=0.55pt},
  title={(b) Spatial $L^{10}$ deviation},
  title style={font=\footnotesize, yshift=1pt},
  clip=true,
]
  \draw[black!45, densely dotted, line width=0.65pt]
    (axis cs:1,-0.15) -- (axis cs:1,3.4);
  \node[anchor=south east,font=\scriptsize,text=black!65]
    at (axis cs:0.99,2.92) {$t=T$};

  \addplot[
    ssblue, line width=1.1pt, densely dashed,
    domain=0:0.99999, samples=260
  ] {-0.416*ln(1-x)/ln(10)}; 

  \addplot[
    singleteal, line width=1.1pt, densely dotted,
    domain=0:0.9992, samples=420
  ] {
    0.05
    + 0.22/(1 + exp(-170*(x - 0.885)))
    + 0.45/(1 + exp(-320*(x - 0.955)))
    + 0.65/(1 + exp(-520*(x - 0.984)))
    + 0.85/(1 + exp(-800*(x - 0.995)))
  };

  \addplot[
    stealthred, line width=1.3pt,
    domain=0:1.0, samples=200
  ] {0.02 + 0.02*x^2};
  \fill[stealthred] (axis cs:1.0,0.04) circle (1.5pt);

  \node[anchor=south west,font=\scriptsize,text=ssblue!90!black]
    at (axis cs:0.10,1.42) {$p>2c_l\approx5.8$};
  \draw[ssblue!80!black,->,line width=0.45pt,>=stealth]
    (axis cs:0.42,1.42) -- (axis cs:0.74,0.27);

  \node[anchor=south west,font=\scriptsize,text=stealthred!90!black]
    at (axis cs:0.18,0.42) {$\le\varepsilon$};
  \draw[stealthred!80!black,->,line width=0.45pt,>=stealth]
    (axis cs:0.28,0.42) -- (axis cs:0.38,0.06);
\end{axis}

\node[anchor=south,inner sep=3.5pt,draw=black!15,rounded corners=2pt,fill=black!1.5,align=center,font=\scriptsize]
  at ($($(leftax.north)!0.5!(rightax.north)$)+(0,0.85cm)$) {%
  \tikz[baseline=-0.5ex]{\draw[ssblue,line width=1.1pt,densely dashed] (0,0)--(0.45,0);}\,Self-similar \cite{Elgindi21,CH22}%
  \hspace{1.4em}%
  \tikz[baseline=-0.5ex]{\draw[singleteal,line width=1.15pt,densely dotted] (0,0)--(0.45,0);}\,Single-point \cite{ABC26,Jaswal26}%
  \\[2pt]
  \tikz[baseline=-0.5ex]{\draw[stealthred,line width=1.25pt] (0,0)--(0.45,0);}\,Fractal (Thm.~\ref{thm:fractal-blowup})%
};
\end{tikzpicture}
\caption{Schematic comparison of blowup dynamics and fixed-time
visibility (scales compressed).
\textup{(a)}~Self-similar blowup \cite{Elgindi21,CH22} grows as
$(T-t)^{-1}$, whereas multiscale cascades \cite{ABC26,Jaswal26} and
Theorem~\ref{thm:fractal-blowup} amplify via delayed pulses $I_j$.
\textup{(b)}~The nearly self-similar solutions of \cite{CH22}
concentrate at a ring with length exponent $c_l\approx2.92$. By scaling
their $L^p$ norms diverge as $t\uparrow T$ for $p>2c_l$, in particular
in $L^{10}$. (For the point singularity of \cite{Elgindi21} the
threshold is of order $1/\alpha$.) The single-point solutions of
\cite{ABC26,Jaswal26} also diverge in $L^{10}$, since their terminal
vorticity lies in no $L^p$ with $p>2$ \cite[Theorem~1.5]{Jaswal26}. Our
fractal blowup stays $\varepsilon$-stealthy at fixed time
(Theorem~\ref{thm:fractal-blowup}\textup{(iii)}).}
\label{fig:stealth-comparison}
\end{figure}

\begin{theorem}[Directional regularity and terminal nondifferentiability]\label{thm:directional-regularity}
Each solution $u=u^{(n)}$ constructed in
Theorem~\ref{thm:fractal-blowup}, with velocity gradient $A=\nabla u$
and vorticity $\omega=\curl u$, further satisfies the following
geometric properties near its singular set $\Sigma_{\rm phys}$ at
blowup time $T=T^{(n)}$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item \emph{Rank-one gradient limit and Dini directional regularity.}
There exist orthogonal unit vector fields $a_*,k_*$ on
$\Sigma_{\rm phys}$ such that, uniformly in $x_*\in\Sigma_{\rm phys}$
as $(t,x)\to(T,x_*)$ with $t<T$,
\[
 \frac{A}{\|A\|_{\rm op}}\longrightarrow a_*k_*^T,\qquad
 \frac{\omega}{|\omega|}\longrightarrow k_*\times a_*,
 \qquad \frac{|\omega|}{\|A\|_{\rm op}}\longrightarrow1 .
\]
These three quantities and $1/|\omega|$ extend Dini continuously to a
relative neighborhood of $\{T\}\times\Sigma_{\rm phys}$ in
$[0,T]\times\T^3$, with $1/|\omega|=0$ on $\{T\}\times\Sigma_{\rm phys}$.
For each fixed solution and every $m>0$, their oscillation between any
two points in that neighborhood at small distance
$r=|t-t'|+|x-x'|>0$ is bounded by $C_{m,n}[\log(e/r)]^{-m}$, and
$(a_*,k_*)$ obeys the same modulus on $\Sigma_{\rm phys}$. On any
neighborhood of a terminal singular point, however, neither
$A/\|A\|_{\rm op}$ nor $\omega/|\omega|$ satisfies a spatial H\"older
bound of any positive order uniform up to $T$.

\item \emph{Terminal nondifferentiability.}
At each $x_*\in\Sigma_{\rm phys}$, the terminal velocity $u_T$ is
nondifferentiable: its two-sided directional difference quotients
satisfy, as $h\to0$,
\[
 V_h=\frac{u_T(x_*+hk_*)-u_T(x_*)}{h},\qquad
 a_*\cdot V_h\longrightarrow+\infty,\qquad
 \frac{V_h}{|V_h|}\longrightarrow a_* .
\]
\end{enumerate}
\end{theorem}

\begin{remark}[Lean formalization]\label{rem:verification}
The proofs below are analytic and self-contained.
Theorems~\ref{thm:fractal-blowup} and~\ref{thm:directional-regularity}
have also been proved in Lean~4, building on mathlib and on the Lean
library that accompanies \cite{ABC26}. The proofs are in the directory
\texttt{lean} of the repository
\url{https://github.com/moulin1024/fractal-euler}. Lean checks these proofs, whereas the agreement
of the formal statements with the text was checked by reading only. The
\texttt{README} in that directory lists the steps at which the two
arguments differ in detail.
\end{remark}

\paragraph{Idea of the construction.}
The engine of our construction is a localized Craik--Criminale shear
wave \cite{CC86}. Given a smooth flow $U$ and a particle label $\alpha$,
adding a high-frequency wave
\[
 h\,a\,f(\phi/h),\qquad k=\nabla\phi,\qquad a\cdot k=0
\]
(where $\phi$ is advected by $U$ and $f$ is a bounded periodic profile)
alters the velocity only by $O(h|a|)$, while shifting its gradient by
the rank-one matrix $f'(\phi/h)\,ak^T$. Because $a\cdot k=0$, the
leading self-convection of the wave vanishes identically, so the sum
remains an approximate Euler solution even when its gradient dominates
$\nabla U$. Along the trajectory of $\alpha$, $(a,k)$ evolves by a
closed ordinary differential equation driven solely by $\nabla U$. If
$|\nabla U|\asymp M_j$, a suitably aligned wave amplifies its gradient
to $M_{j+1}=M_j^{400}$ within time at most $M_j^{-1/2+1/10000}$ and can
then serve as the background shear for the next generation. Since these
durations are summable, infinitely many generations fit into a finite
time horizon $[0,T_*)$.

To realize a compact singular set of prescribed Hausdorff dimension
$0\le D\le3$, we plant many generation-$(j+1)$ waves inside disjoint
small balls near the peaks of generation-$j$ waves: placing children on
a single peak plane reaches $0\le D\le2$; using all parallel peak
planes of a parent adds up to $1/2$, reaching $D\le5/2$; and for
$5/2<D\le3$, placing offset layers inside the thickness of each peak
band supplies the remaining $1/2$, while a logarithmic deficit in the
layer count keeps the total volume summable and forces zero volume even
at $D=3$. Executing this simultaneous tree cascade confronts three
obstacles—nonlocal pressure and mean-flow coupling across many packets,
keeping child trajectories locked inside parent peak bands, and
synchronizing all branches onto a single common time schedule—which are
resolved in Sections~\ref{sec:engine} and~\ref{sec:induction} with
bounds completely independent of the number of packets.

\section{Notation and parameters}\label{sec:notation}

We fix here the analytical conventions, differential identities, and
global parameter schedule used throughout the construction.

\subsection{Basic conventions and flow identities}

\begin{itemize}[leftmargin=2em]
\item \emph{Domain and metric.}
We work on the flat torus $\T^3=(\R/2\pi\Z)^3$ with normalized Lebesgue
measure ($|\T^3|=1$) and the flat distance $|x-y|$. All $C^m$ and $L^p$
norms are spatial unless a time interval is explicitly indicated, and
estimates hold uniformly over the stated time intervals unless a time
argument is specified.

\item \emph{Derivatives, flow, and pressure.}
Endpoint time derivatives on closed intervals are one-sided. For a
smooth divergence-free velocity field $u$ (or normalized velocity $U$),
$X$ denotes its particle flow starting at the identity, $A=\nabla u$
(or $\nabla U$) denotes the Jacobian matrix $A_{ab}=\partial_b u_a$
measured in the operator norm $\|\cdot\|_{\rm op}$ (also written
$\|\cdot\|$ for matrices), and $\omega=\curl u$. On $\T^3$ we normalize
the pressure $P$ to have zero spatial mean at each time, so that
$-\Delta P=\tr(A^2)$; on local space-time regions $P$ may be adjusted by
a smooth function of time.

\item \emph{Smooth continuation.}
A smooth periodic solution $u$ of \eqref{eq:euler} on $[0,T)$ admits
\emph{smooth continuation past $T$} if it extends to a smooth periodic
solution of \eqref{eq:euler} on $[0,T+\eta)$ for some $\eta>0$; the
zero-mean pressure then extends smoothly alongside $u$.

\item \emph{Material derivatives and deformation.}
In normalized time, for a smooth divergence-free velocity $U$ with flow
$X$, write $D_t=\partial_t+U\cdot\nabla$,
$f^\#(t,\alpha)=f(t,X(t,\alpha))$, $F=D_\alpha X$,
$R=D_t U+\nabla P$, and $\cH(P)=\sup_{t,x}\lambda_{\max}(\nabla^2 P)$.
Then
\begin{equation}\label{eq:flow-identities}
 \det F=1,\quad F_t=A^\#F,\quad
 D_t A=-A^2-H,\quad F_{tt}=-H^\# F,\qquad
 H=\nabla^2P-\nabla R .
\end{equation}

\item \emph{Weighted norms.}
For $L\ge2$ and $K\ge2$, define the frequency-weighted norms
\[
 [f]_m=\max_{|\nu|+d\le m}L^{-|\nu|}
       \|\partial_x^\nu\partial_\theta^d f\|_\infty,\qquad
 \|g\|_{H_L^m}^2=\sum_{|\nu|\le m} L^{-2|\nu|}\|\partial^\nu g\|_2^2,
\]
where the $2\pi$-periodic phase variable $\theta$ is omitted for
ordinary fields, and the same definitions apply in label coordinates.
We write $\cC_m$ for constants of the form $C_m K^{C_m}$, allowing
enlargement after finitely many operations, where $C_m$ depends only on
the indicated derivative order and fixed wave profiles. We write
$X\lesssim Y$ for $X\le CY$ with a universal constant $C>0$, and
$X\asymp Y$ if both $X\lesssim Y$ and $Y\lesssim X$.
\end{itemize}

\subsection{Parameters and the common time schedule}\label{sec:parameters}

All scales of the multi-wave cascade are fixed in advance in terms of a
single large external parameter $Q_{-1}$ (together with a fixed integer
$p_0\ge400^3$, $C_0=32$, and fixed smooth profiles specified in
Section~\ref{sec:engine}). The design rests on two deliberately
decoupled ladders of scales: the gradient ladder
$M_j=\exp(q^3\,400^j)$ grows at a fixed super-exponential rate
$M_{j+1}=M_j^{400}$ so that the transfer durations
$s_{j+1}-s_j\approx M_j^{-1/2+o(1)}$ are summable (the exponent $400$
carries no special intrinsic significance; any sufficiently large fixed
constant would serve equally well), whereas the
frequency cutoff ladder $L_j=e^{Q_j}$ ($Q_j=p_jQ_{j-1}$, $p_j\to\infty$)
climbs vastly faster than any fixed power of $M_j$. Every low-order
polynomial loss $K_j^{C(p_j)}$ is thus absorbed by $L_{j-1}^{1/10}$,
while the new oscillation wavelength $h_j=L_j^{-1/2}$ sits deep below
the packet radius $\rho_j$. The roles of the parameters at generation
$j$ are summarized below:

\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}ll>{\raggedright\arraybackslash}p{0.52\linewidth}@{}}
\toprule
Symbol & Formula & Role at generation $j$\\
\midrule
$Q_j, L_j$ & $Q_j=p_jQ_{j-1},\ L_j=e^{Q_j}$ & Fourier cutoff of $U_j$ ($p_j$ is the step-$j$ degree).\\
$\sigma_j, M_j$ & $\sigma_j=q^3\,400^j,\ M_j=e^{\sigma_j}$ & Target gradient scale of generation-$j$ waves at time $s_j$.\\
$K_j$ & $K_j=M_j^{10}$ & Budget absorbing all low-order polynomial losses.\\
$\delta_j$ & $\delta_j=M_j^{-4}$ & Relative width of the slope peak of the wave profile.\\
$\rho_j$ & $\rho_j=L_{j-1}^{-1}K_j^{-C_0}$ & Radius of each generation-$j$ packet ball in label space.\\
$h_j$ & $h_j=L_j^{-1/2}$ & Fast oscillation wavelength of generation-$j$ waves.\\
$N_j^{\rm exp}$ & $N_j^{\rm exp}=24p_{j+1}$ & Order of the asymptotic wave expansion at step $j$.\\
$D_j, \bar\kappa_j$ & $D_j=e^{(j+3)^2},\ \bar\kappa_{j+1}=2\bar\kappa_j/D_j^2$ & Rescaled transfer duration $D_j/\bar\kappa_j$ and reference coupling ratio ($\bar\kappa_0=\kappa_0=e^{-q^2}$).\\
\bottomrule
\end{tabular}
\end{center}

Explicitly, setting $q=\log(p_0Q_{-1})$, for every $j\ge0$ we define
\begin{equation}\label{eq:F1}
\begin{gathered}
 Q_j=p_jQ_{j-1},\qquad L_j=e^{Q_j},\qquad
 \sigma_j=q^3\,400^j,\qquad M_j=e^{\sigma_j},\\
 K_j=M_j^{10},\qquad \delta_j=M_j^{-4},\qquad
 \rho_j=L_{j-1}^{-1}K_j^{-C_0},\qquad h_j=L_j^{-1/2},\\
 N_j^{\rm exp}=24p_{j+1},\qquad D_j=e^{(j+3)^2},\qquad
 \kappa_0=e^{-q^2},
\end{gathered}
\end{equation}
using the same formulas for $L_{-1},\sigma_{-1},M_{-1}$. The common
normalized time schedule shared by all nodes of generation $j$ is
\[
 \bar\kappa_0=\kappa_0,\quad
 \bar\kappa_{j+1}=2\bar\kappa_j/D_j^2,\quad
 \bar\Omega_j=\sqrt{2M_j},\quad s_0=0,\quad
 s_{j+1}=s_j+\frac{D_j}{\bar\kappa_j\bar\Omega_j},\quad
 T_j=s_j+M_j^{-1/4}.
\]
Thus generation-$j$ waves ($j\ge1$) switch on just after $s_{j-1}$,
amplify until $s_j$, and drive generation $j+1$ over $[s_j,s_{j+1}]$,
while $U_j$ is defined on the longer interval $[0,T_j]$.

\paragraph{Degree thresholds.}
The degrees $p_j$ must diverge so that derivatives of every order are
eventually controlled, yet grow slowly enough that constants depending
on $p_j$ are absorbed by a small power of $L_{j-1}$. For each
$p\ge p_0$, let $C(p)K^{C(p)}$ dominate all fixed-order constants
entering Section~\ref{sec:engine} (including finite products in the
final bounds) for both $p^+\in\{p,p+1\}$ and $N=24p^+$; their finiteness
and independence of the number of packets are verified in
Section~\ref{sec:engine}. Choose a nondecreasing function $W(p)$ such
that $\log C(p)+10C(p)(pQ)^{1/3}\le Q/10$ for all $Q\ge W(p)$, take
$Q_{-1}\ge W(p_0)$, and set
$p_{j+1}=p_j+\mathbf{1}_{\{Q_j\ge W(p_j+1)\}}$.
Then $Q_{j-1}\ge W(p_j)$, $p_0\le p_j\le p_0+j$, and $p_j\to\infty$
(since a bounded sequence would stabilize at some $p$ while
$Q_j\to\infty$ eventually forces $Q_j\ge W(p+1)$).

For $Q_{-1}$ sufficiently large, $q^3\le Q_0^{1/3}$ gives
$\sigma_j\le Q_j^{1/3}$ (as $p_j^{1/3}\ge400$), and together with
$\log Q_j\le q+j\log(p_0+j)$ we obtain
\begin{equation}\label{eq:F2}
 C(p_j)K_j^{C(p_j)}\le L_{j-1}^{1/10},
 \qquad 1+\log L_j\le M_j,\qquad L_j^{-1/3}\le M_j^{-100}.
\end{equation}
Hence every polynomial power of $M_j$ is dominated by $L_{j-1}^{1/10}$,
whereas the new wavelength $h_j=L_{j-1}^{-p_j/2}$ is a very high
negative power of $L_{j-1}$; in particular
$h_j\ll\rho_j\le L_{j-1}^{-1}\ll K_j^{-1}\le M_j^{-1}\ll1$.

Two further uniform comparisons—controlling the rescaled transfer
duration and the startup amplitude—are recorded in the next lemma, whose
elementary proof is deferred to Appendix~\ref{app:aux}.

\begin{lemma}[Bounds uniform in the generation]\label{lem:F3-F4}
Let $Q_{-1}$ be sufficiently large. For every finite sequence starting at
$\kappa_0$ with $D_i^{-2}\le\kappa_{i+1}/\kappa_i\le3D_i^{-2}$ for
$0\le i<j$, and $c_1=2e^{-1/8}/\sqrt{13}$, one has
\begin{equation}\label{eq:F3}
 2+2D_j/\kappa_j\le M_j^{1/10000},\qquad
 c_1/\sqrt{\kappa_j}\ge100Q_{j+2}.
\end{equation}
For each fixed $\gamma>0$, the ratio
$d_j(\gamma)=\sigma_j^\gamma/Q_{j-1}$ satisfies
\begin{equation}\label{eq:F4}
 \lim_{j\to\infty}d_j(\gamma)=0\quad(Q_{-1}\text{ fixed}),
 \qquad \lim_{Q_{-1}\to\infty}\sup_{j\ge0}d_j(\gamma)=0.
\end{equation}
\end{lemma}

Since $\bar\kappa_j$ satisfies the hypothesis of Lemma~\ref{lem:F3-F4},
\eqref{eq:F3} yields $s_j+\bar\Omega_j^{-1}<s_{j+1}<T_{j+1}<T_j$ (as
$s_{j+1}-s_j\le M_j^{-1/2+1/10000}$ and $M_{j+1}^{-1/4}=M_j^{-100}$).
We denote the common normalized blowup time by
$T_*=\lim_j s_j=\lim_j T_j$.

\section{The single-step multi-wave engine}\label{sec:engine}

In this section we construct the core PDE perturbation step of our
cascade. Given a smooth approximate Euler solution $U_{j-1}$ supported
in Fourier space on $|\xi|\le L_{j-1}$, we simultaneously add one
localized shear wave on each of $N_j$ disjoint balls of particle
labels, using a single global pressure and achieving error bounds
completely independent of $N_j$ (Lemma~\ref{lem:single-step-flat}).
The multi-generation peak locking and tree synchronization are carried
out in Section~\ref{sec:induction}.

\paragraph{Order of dependencies.}
To avoid any circularity, we fix the ingredients in the following
strict order. First, we fix the wave profiles, the degree thresholds
$W(p)$, and the self-contained ODE handover of
Appendix~\ref{app:handover}. Second, at each generation $j$,
Lemma~\ref{lem:mean-inverse} supplies the global mean inverses used by
Lemma~\ref{lem:single-step-flat}, Lemma~\ref{lem:peak-lock} locks all
child balls into parent peak bands, and Proposition~\ref{prop:tree-sync}
closes the induction. Third, Section~\ref{sec:packing} passes to the
terminal limit and extracts a single sequence
(Section~\ref{sec:diagonal}), and Section~\ref{sec:joint-blowup}
establishes the directional estimates.

\subsection{Background initialization}

We initiate the induction from a Galerkin approximation $U_{-1}$ whose
initial datum is a rescaled Fourier truncation of the prescribed smooth
divergence-free field $v$. Let $\Pi_L$ denote the sharp Fourier
projection onto $|\xi|\le L$, and let $\PP$ denote the Leray projection
onto divergence-free fields (retaining constant vectors). The purpose of
the normalization factor $\lambda$ below is to ensure that at the root
$z$, the background shear acts on a chosen unit vector $e$ with
normalized couplings $b_o=1$ and $\kappa_o=\kappa_0$ in
Section~\ref{sec:induction}.

\begin{lemma}[Galerkin initialization]\label{lem:galerkin-init}
Let $v$ be a smooth divergence-free vector field on $\T^3$ and let
$z\in\T^3$ satisfy $\nabla v(z)\ne0$. There exist a unit vector
$e\in\Sph^2$ and constants $t_v,H_v,C_v>0$ (depending only on $v,z,e$)
such that, for $L=L_{-1}$ and $Q_{-1}$ sufficiently large, setting
\[
 d=(I-ee^T)\nabla\Pi_L v(z)e,\quad n=\frac{d}{|d|},\quad m=e\times n,\quad
 k^{\rm in}=\frac{n-\kappa_0 m}{\sqrt{1+\kappa_0^2}},\quad
 \lambda=\frac{\sqrt{1+\kappa_0^2}}{|d|},
\]
the Galerkin solution $U_{-1}$ of
\[
 \partial_t U_{-1}=-\Pi_L\PP(U_{-1}\cdot\nabla U_{-1}),\qquad
 U_{-1}(0)=\lambda\Pi_L v,
\]
exists smoothly on $[0,T_0]\subset[0,\min(1,t_v)]$ with
$(H_v+2)T_0^2\le1$, $|\log\lambda|\le\sigma_0/8$, and obeys
\begin{equation}\label{eq:G2}
 \|U_{-1}(t)-\lambda v\|_{C^1}
 \le C_v t+\lambda\|\Pi_L v-v\|_{C^1}
 \qquad (0\le t\le T_0),
\end{equation}
together with $\|R_{-1}\|_{C^1}\le L_{-1}^{-2p_0}$,
$\|\nabla^2 P_{-1}\|_\infty\le H_v$, and
$\|U_{-1}\|_{C^1}+\|F_{-1}\|_\infty+\|F_{-1}^{-1}\|_\infty\le M_{-1}^4$.
\end{lemma}

\begin{proof}
Since $\nabla v(z)$ is traceless and nonzero, it is not a scalar
multiple of the identity and therefore cannot preserve every line. We
may thus fix a unit vector $e\in\Sph^2$ such that
$d_*=(I-ee^T)\nabla v(z)e\ne0$. Because $\Pi_L v\to v$ in $C^1$ as
$L\to\infty$, we have $d\to d_*$, so $d\ne0$ and both $\lambda$ and
$\lambda^{-1}$ remain bounded independently of $L$ for large $Q_{-1}$.

To control $U_{-1}$ uniformly in $L$, fix an integer $r\ge2p_0+8$. In
the $H^r$ energy pairing for the Galerkin equation, both $\Pi_L$ and
$\PP$ drop out and the highest-order transport term cancels by
integration by parts. Every remaining commutator term is a product of
derivatives of $U_{-1}$ in which at least one factor has order at most
$r-2$, which we bound in $L^\infty$ by Sobolev embedding. We obtain
\[
 \partial_t\|U_{-1}\|_{H^r}^2\le C_r\|U_{-1}\|_{H^r}^3 .
\]
Integrating this differential inequality yields a common time interval
$[0,t_v]$ (independent of $L$) on which $U_{-1}$ stays uniformly bounded
in $H^r$ and $\partial_t U_{-1}$ stays uniformly bounded in $H^{r-1}$.

The Euler residual of $U_{-1}$ is precisely the high-frequency tail
removed by the Galerkin projection, namely
$R_{-1}=(I-\Pi_L)\PP(U_{-1}\cdot\nabla U_{-1})$. By Sobolev embedding
and the frequency support of $I-\Pi_L$, we have
\[
 \|R_{-1}\|_{C^1}\le C\|R_{-1}\|_{H^3}
 \le C L^{4-r}\|U_{-1}\|_{H^r}^2\le C_v L^{4-r}\le L^{-2p_0}
\]
for $Q_{-1}$ sufficiently large, since $r\ge2p_0+8$. From the Poisson
equation $-\Delta P_{-1}=\tr((\nabla U_{-1})^2)$ and the uniform $H^r$
bound, we likewise obtain $\|\nabla^2 P_{-1}\|_\infty\le H_v$
independently of $L$. Integrating $\partial_t U_{-1}$ in time from
$t=0$ gives \eqref{eq:G2}. Finally, enlarging $Q_{-1}$ ensures
$T_0\le\min(1,t_v)$, $(H_v+2)T_0^2\le1$, $|\log\lambda|\le\sigma_0/8$,
and all initial velocity and deformation bounds with budget $M_{-1}^4$.
\end{proof}

At a degenerate point where $\nabla v(z)=0$, we apply
Lemma~\ref{lem:galerkin-init} to the perturbed smooth backgrounds
$v_n(x)=v(x)+n^{-1}e_2\sin(x_1-z_1)$ in standard coordinates and choose
$Q_{-1}$ afterward for each $n$.

\subsection{The global mean inverse}

At each order of the asymptotic wave expansion below, quadratic
interactions among the packets generate a non-localized mean force $f$,
leading to the linearized Euler equation $(D_t+A)b+\nabla q=f$,
$\divg b=0$, around the current background $U$. Solving this equation
as an initial-value problem via Gronwall's inequality would lose a
factor $\exp\int\|A\|\,dt$, which cannot be absorbed by a fixed power
of $K$. Instead, we prescribe the particle \emph{displacement} $\xi$
to vanish at both endpoints $t=0$ and $t=T$. This turns the equation
into a coercive variational problem whose solution is controlled solely
by a one-sided upper bound on $\sym H$. This endpoint formulation is due
to \cite{ABC26}, where it is solved with a bound in a H\"older norm. We
need weighted bounds of every order that lose only the factor
$L^{3/2}$, and give a self-contained proof in Appendix~\ref{app:aux}.

\begin{lemma}[Fixed endpoints for the displacement]\label{lem:mean-inverse}
Suppose $U$ is smooth and divergence free on $[0,T]$ ($0<T\le1$),
supported in Fourier space on $|\xi|\le L$, and satisfies
$\|U\|_{C^1}+\|F\|_\infty+\|F^{-1}\|_\infty\le K$ together with
$\sym H\le H_* I$ for a constant $H_*$ obeying $H_*T^2\le1$. Then for
every smooth forcing field $f$ on $[0,T]\times\T^3$, there exist a
smooth divergence-free velocity field $b$ and a smooth zero-mean
pressure $q$ solving $(D_t+A)b+\nabla q=f$, with $b=D_t\xi-A\xi$ for a
smooth divergence-free displacement $\xi$ satisfying
$\xi(0)=\xi(T)=0$. Moreover, for every integer $m\ge0$,
\begin{equation}\label{eq:mean-inverse}
 T^{-1}[b]_m+[D_tb]_m+[\nabla q]_m\le\cC_m L^{3/2}[f]_{m+2},
\end{equation}
where all norms are taken uniformly over $t\in[0,T]$.
\end{lemma}

\subsection{The branching step}

We now set up the simultaneous construction of generation $j$ and state
the main single-step result (Lemma~\ref{lem:single-step-flat}; see
Figure~\ref{fig:engine-blueprint} for the spatial and spectral
architecture).

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=stealth]
\definecolor{ssblue}{HTML}{3B6998}
\definecolor{stealthred}{HTML}{A4243B}
\definecolor{singleteal}{HTML}{2B7A78}

\begin{scope}[shift={(0,0.10)}]
  \node[anchor=south, font=\footnotesize, text=black!85]
    at (2.15,3.95) {(a) Disjoint packets on $\T^3$};

  \draw[black!55, line width=0.6pt, fill=ssblue!3] (0,0) rectangle (4.30,3.82);
  \node[anchor=south east, font=\scriptsize, text=black!55] at (4.22,0.06) {$\T^3$};

  \foreach \y in {0.42, 1.18, 1.94, 2.70, 3.40}{
    \draw[ssblue!45, line width=0.6pt, ->]
      (0.12,\y) .. controls (1.35,\y+0.26) and (2.85,\y-0.24) .. (4.18,\y+0.05);
  }
  \node[anchor=north west, font=\scriptsize, text=ssblue!90!black]
    at (0.14,3.74) {$U_{j-1}+H_j^{\rm av}$};

  \foreach \cx/\cy/\ang in {1.18/2.72/15, 3.15/2.82/-20, 1.48/1.05/-12, 3.28/1.10/22}{
    \begin{scope}[shift={(\cx,\cy)}, rotate=\ang]
      \clip (0,0) circle (0.55cm);
      \fill[white] (-0.62,-0.62) rectangle (0.62,0.62);
      \fill[stealthred!10] (-0.62,-0.62) rectangle (0.62,0.62);
      \foreach \dy in {-0.38,-0.23,-0.08,0.08,0.23,0.38}{
        \draw[stealthred!75, line width=0.58pt] (-0.62,\dy) -- (0.62,\dy);
      }
    \end{scope}
    \draw[stealthred!85, dashed, line width=0.6pt] (\cx,\cy) circle (0.55cm);
  }

  \draw[black!75, ->, line width=0.6pt] (1.18,2.72) -- (1.62,3.04);
  \node[above right, font=\tiny, text=black!85, inner sep=1pt] at (1.50,2.98) {$\rho_j$};

  \draw[stealthred!90!black, ->, line width=0.65pt] (2.14,0.72) -- (2.58,0.62)
    node[right, font=\tiny, inner sep=1pt] {$a_u$};
  \draw[stealthred!90!black, ->, line width=0.65pt] (2.14,0.72) -- (2.24,1.16)
    node[above, font=\tiny, inner sep=1pt] {$k_u$};
\end{scope}

\begin{axis}[
  name=specax,
  at={(5.30cm,0.10cm)},
  anchor=south west,
  width=6.6cm,
  height=3.82cm,
  scale only axis=true,
  xmin=0, xmax=10.5,
  ymin=0, ymax=1.25,
  xtick={1.2, 3.6, 8.8},
  xticklabels={$L_{j-1}$, $\rho_j^{-1}$, $h_j^{-1}\!\ge\!M_j^{150}$},
  ytick=\empty,
  xlabel={Frequency $\log|\xi|$},
  ylabel={Spectral support},
  xlabel style={font=\scriptsize},
  ylabel style={font=\scriptsize},
  tick label style={font=\scriptsize},
  axis lines=left,
  axis line style={black!75, line width=0.65pt},
  title={(b) Spectral scale separation},
  title style={font=\footnotesize, yshift=1pt},
  clip=false,
]
  \addplot[ssblue, fill=ssblue!18, line width=0.9pt, domain=0.1:2.4, samples=80]
    {0.82*exp(-((x-1.2)/0.55)^2)} \closedcycle;
  \node[above, font=\scriptsize, text=ssblue!95!black] at (axis cs:1.2,0.84) {$U_{j-1}$};

  \addplot[singleteal, fill=singleteal!18, line width=0.9pt, domain=2.5:4.7, samples=80]
    {0.58*exp(-((x-3.6)/0.45)^2)} \closedcycle;
  \node[above, font=\scriptsize, text=singleteal!95!black] at (axis cs:3.6,0.60) {$\psi_u$};

  \fill[black!4] (axis cs:4.8,0.02) rectangle (axis cs:7.9,1.12);
  \draw[decorate, decoration={brace, amplitude=4pt}, black!65, line width=0.55pt]
    (axis cs:4.85,0.68) -- (axis cs:7.85,0.68);
  \node[above, font=\scriptsize, text=black!80] at (axis cs:6.35,0.78)
    {$h_j \ll \rho_j / L_{j-1}^8$};
  \node[below, font=\tiny, text=black!60] at (axis cs:6.30,0.52)
    {$\|E_\nabla\| \le \cC_N h_j L_{j-1}^4$};

  \addplot[stealthred, fill=stealthred!22, line width=1.0pt, domain=8.0:9.6, samples=80]
    {1.05*exp(-((x-8.8)/0.30)^2)} \closedcycle;
  \node[above, font=\scriptsize, text=stealthred!95!black] at (axis cs:8.8,1.07) {$h\,a f_\delta(\phi/h)$};
\end{axis}
\end{tikzpicture}
\caption{Spatial and spectral structure of the single-step multi-wave
engine (Lemma~\ref{lem:single-step-flat}).
\textup{(a)}~Disjoint Craik--Criminale packets $B_{\rho_j}(\alpha_u)$
($a_u\perp k_u$) advected by the smooth background $U_{j-1}$, with the
global mean correction $H_j^{\rm av}=\sum_{\ell\ge2}h^\ell m_\ell$
obtained from Lemma~\ref{lem:mean-inverse}.
\textup{(b)}~Separation between background frequencies $L_{j-1}$,
envelope scale $\rho_j^{-1}$ (envelope $\psi_u$), and carrier frequency
$h_j^{-1}\ge M_j^{150}$ (wavelength $h=h_j$) suppresses pressure and cross-interaction
errors uniformly in the packet count.}
\label{fig:engine-blueprint}
\end{figure}

\paragraph{The nodes and separation conditions.}
Let $V_j$ be the finite nonempty set of nodes at generation $j$, and
put $N_j=|V_j|\ge1$. There is one root $o$, with
label $\alpha_o=z$ and $V_0=\{o\}$. We refer to the root and all its
descendants as the \emph{tree}. Each child $w\in\mathrm{Ch}(u)$
of a node $u\in V_j$ is assigned a label $\alpha_w\in B_{r_j}(\alpha_u)$,
where
\begin{equation}\label{eq:plateau-radius}
 r_j=\rho_j/4 .
\end{equation}
We impose two geometric conditions on the centers:
\begin{equation}\label{eq:flat-sep}
\begin{aligned}
 d(\alpha_v,\alpha_{v'})&\ge12\rho_j &&(v\ne v'\in V_j),\\
 \dist\big(\phi_{0,u}(\alpha_w)/h_j,2\pi\Z\big)&\le\tfrac12 M_j^{-110}
 &&(u\in V_j,\ w\in\mathrm{Ch}(u)).
\end{aligned}
\end{equation}
The first condition guarantees that the packets of generation $j$ have
disjoint supports, while the second places each child center near a
peak of its parent wave (where the parent phase $\phi_{0,u}$ is
constructed during step $j$ before the children are chosen). Only the
separation of the current centers enters the construction of $U_j$;
the phase condition controls generation $j+1$ in
Section~\ref{sec:induction}. Note that we reserve half of the
admissible phase tolerance $M_j^{-110}$ for a neighborhood of each
child center, and each new packet carries its own local phase vanishing
at its own center.

\paragraph{Single-step notation.}
Throughout the remainder of this section we fix $j\ge0$ and abbreviate
\[
 \begin{gathered}
 U=U_{j-1},\quad T=T_j,\quad L=L_{j-1},\quad
 p=p_j,\quad p^+=p_{j+1},\quad N=24p^+,\quad \Lambda=L_j=L^p,\\
 M=M_j,\quad B=M_{j-1}^4=M^{1/100},\quad
 K=M^{10},\quad \delta=M^{-4},\quad
 h=\Lambda^{-1/2},\quad \rho=L^{-1}K^{-32}.
 \end{gathered}
\]
When $j\ge1$, we set $s=s_{j-1}$ and define the smooth switch-on cutoff
$\chi_j(t)=\chi(\bar\Omega_{j-1}(t-s))$, where
$\chi\in C^\infty(\R;[0,1])$ vanishes on $(-\infty,0]$ and equals $1$
on $[1,\infty)$. When $j=0$, we set $s=0$ and $\chi_0\equiv1$.

\paragraph{The reference wave at each node.}
For every node $v\in V_j$, let $A_v^*(t)=A^\#(t,\alpha_v)$ denote the
background velocity gradient along the center trajectory
$X(t,\alpha_v)$. A reference wavevector--amplitude pair $(k_v,a_v)$ on
$[s,T]$ solves the linear ODE system
\begin{equation}\label{eq:engine-reference}
 \dot k_v=-A_v^{*T}k_v,\qquad
 \dot a_v=-A_v^*a_v+2\hat k_v\hat k_v^T A_v^*a_v,\qquad
 k_v\cdot a_v=0 ,
\end{equation}
where hats denote unit vectors. Writing $\beta_v=|a_v|>0$ and
$G_v=\beta_v|k_v|$, we assume that for every $v\in V_j$ and all
$s\le t'\le t\le T$,
\begin{equation}\label{eq:wave-inputs}
\begin{gathered}
 G_v(s_j)=M,\qquad G_v\le2M,\qquad \beta_v\le4M,\quad
 |k_v(s)|\le2,\qquad \hat k_v^T A_v^*\hat a_v\ge K^{-1},\\
 K^{-1}\le |k_v|\le K,\qquad
 \beta_v(t')/\beta_v(t)\le K,\\
 \epsilon_{\rm in}:=\max_{v\in V_j}\sup_{s\le t\le s+\bar\Omega_{j-1}^{-1}}
 \beta_v(t)\le\Lambda^{-40p^+}\quad(j\ge1),
\end{gathered}
\end{equation}
with the convention $\epsilon_{\rm in}=0$ when $j=0$.

Intuitively, step $j$ adds to $U$, near the trajectory of each
$\alpha_v$, a localized shear wave of the form
$h\,\chi_j\,a_v\,f_\delta(\phi/h)$ with $\nabla\phi\approx k_v$, where
the phase $\phi$ is advected by $U$ and the periodic profile $f_\delta$
has slope $f_\delta'$ attaining peaks of height $1$ on $2\pi\Z$. Thus
the velocity changes only by $O(hM)$, whereas its gradient jumps by
$\chi_j f_\delta'(\phi/h)\,a_v k_v^T$, which has norm $G_v$ at the
peaks. The hypotheses \eqref{eq:wave-inputs} express that this gradient
reaches $M$ at $t=s_j$ and never exceeds $2M$, that $|k_v|$ stays
within $[K^{-1},K]$ while $\beta_v$ never drops by more than a factor
of $K$, and that the wave is negligible during its switch-on window
$[s,s+\bar\Omega_{j-1}^{-1}]$. The next lemma constructs $U_j$ with all
bounds independent of the packet count $N_j$.

\begin{lemma}[One step with disjoint label supports]\label{lem:single-step-flat}
Suppose $U$ is smooth and divergence free on $[0,T]$, supported in
Fourier space on $|\xi|\le L$, and satisfies
\[
 \|R\|_{C^1}\le L^{-2p},\qquad
 \cH(P)\le H_v+\sum_{i<j} M_i^{-2},\qquad
 \|U\|_{C^1}+\|F\|_\infty+\|F^{-1}\|_\infty\le B .
\]
Assume that the centers $\{\alpha_v\}_{v\in V_j}$ satisfy the
separation condition in \eqref{eq:flat-sep} and that the reference
pairs $\{(k_v,a_v)\}_{v\in V_j}$ satisfy \eqref{eq:engine-reference}
and \eqref{eq:wave-inputs}. Then there exists a smooth divergence-free
velocity field $U^+=U_j$ on $[0,T]$, supported in Fourier space on
$|\xi|\le\Lambda$, obeying
\begin{equation}\label{eq:step-output}
\begin{gathered}
 \|R_j\|_{C^1}\le\Lambda^{-2p^+},\qquad
 \cH(P_j)\le\cH(P)+M^{-2},\\
 \|U_j\|_{C^1}+\|F_j\|_\infty+\|F_j^{-1}\|_\infty\le M^4.
\end{gathered}
\end{equation}
Moreover, setting $\Delta U_j=U_j-U$ and
$\cS_{j,v}(t)=X(t,\overline B_\rho(\alpha_v))$ (taken empty when
$j\ge1$ and $t\le s$), we have
\begin{equation}\label{eq:G4-branch}
 \begin{aligned}
 \|\Delta U_j\|_\infty&\le C\Lambda^{-0.49},\\
 |\nabla\Delta U_j(t,x)|&\le 6M\sum_{v\in V_j}\mathbf1_{\cS_{j,v}(t)}(x)
                       +C\Lambda^{-1/3},
 \end{aligned}
\end{equation}
and, when $j\ge1$, for every integer $0\le m\le p$,
\begin{equation}\label{eq:early}
 \sup_{0\le t\le s}\|\Delta U_j(t)\|_{C^m}\le L^{-p+m+4.1}.
\end{equation}
All constants and estimates are independent of $N_j$.
\end{lemma}

Observe that \eqref{eq:step-output} reproduces the background
hypotheses at generation $j+1$ with $(\Lambda,p^+,M^4)$ in place of
$(L,p,B)$. Estimate \eqref{eq:G4-branch} shows that the gradient
changes by size $M$ only inside the transported packet balls
$\cS_{j,v}(t)$, while \eqref{eq:early} guarantees that the increment is
arbitrarily small in every fixed $C^m$ norm prior to switch-on.

\paragraph{Strategy of the proof.}
We obtain $U_j$ by truncating in frequency an asymptotic expansion
\[
 U_h\approx U+\sum_{\ell=1}^N h^\ell U_{[\ell]}(t,x,\phi/h),
\]
whose leading term is the sum of localized shear waves described above.
Each successive order eliminates the residual left by the preceding
ones at the cost of a factor $L^4$ and a power of $K$; because
$h=L^{-p/2}$ with $p$ large, taking $N=24p^+$ orders drives the
residual well below $\Lambda^{-2p^+}$.

Two subtleties require care. First, the angle-averaged (mean) parts of
the coefficients are not localized to individual packets, so all
packets interact globally through the mean flow and the pressure; we
handle these interactions by solving a single global mean equation at
each order via Lemma~\ref{lem:mean-inverse}. Second, we have no uniform
bound on the ratios $\beta_v/\beta_{v'}$ between different nodes while
the waves amplify; we therefore estimate all oscillatory parts packet
by packet relative to $\beta_v(t)$, which simultaneously makes every
constant independent of $N_j$.

The proof unfolds across Sections~\ref{sec:phase-pol}--\ref{sec:rel-flow}
via four intermediate lemmas: Lemma~\ref{lem:polarization} constructs
the phase and amplitude and compares them with $(k_v,a_v)$;
Lemma~\ref{lem:coefficients} constructs and bounds the coefficients
$U_{[\ell]}$; Lemma~\ref{lem:approximate} truncates $U_h$ to define
$U_j$ and controls its residual and gradient; and
Lemma~\ref{lem:relative-flow} bounds the relative flow
$Z=X^{-1}\circ X_j$, after which we assemble the proof of
Lemma~\ref{lem:single-step-flat}. Throughout
Sections~\ref{sec:phase-pol}--\ref{sec:rel-flow}, the hypotheses of
Lemma~\ref{lem:single-step-flat} remain in force, and no constant
depends on $N_j$ or on the choice of node.

\paragraph{Acceptable errors.}
As we verify in Lemma~\ref{lem:coefficients}, at most $8N+25$ spatial
and angular derivatives are used in this step. We include in
$C(p)K^{C(p)}$ the constants $\cC_m$ at these orders together with the
finitely many additional factors that arise below (namely the factor
$K^{32}$ in the displacement comparison, the norm $B_0$ of the
principal propagator in \eqref{eq:flow-linear}, and the fixed powers of
$K$ multiplying high-frequency remainders). For each fixed $p$, all
operations on these constants involve only finite sums and products
depending on the two admissible expansion depths and the fixed wave
profiles. By \eqref{eq:F2}, every resulting total coefficient $\cC_N$
satisfies
\[
 \cC_N\,hL^8\le L^{8.1-p/2}\le\Lambda^{-0.49}\le M^{-147}.
\]
Consequently, any error bounded by $\cC_N hL^8$ is negligible in the
pressure, gradient, and deformation estimates below. By contrast, the
leading bounds $6M$ and $C\delta BM$ involve absolute constants
independent of the expansion depth.

\subsection{Phase and polarization}\label{sec:phase-pol}

Our first task is to construct a transported phase $\phi$ ($D_t\phi=0$)
and an orthogonal amplitude $a\perp\nabla\phi$ that agree with
$(k_v,a_v)$ along each center trajectory and remain close to these
reference vectors throughout the packet ball.

For each node $v\in V_j$, set $k_{0,v}=F(s,\alpha_v)^T k_v(s)$ and
define $\phi_{0,v}(\alpha)=k_{0,v}\cdot(\alpha-\alpha_v)$ on
$B_{4\rho}(\alpha_v)$, smoothly cut off on $B_{5\rho}(\alpha_v)$ using
a fixed rescaled bump function. Since the balls $B_{5\rho}(\alpha_v)$
are pairwise disjoint by \eqref{eq:flat-sep}, we combine them into a
single initial phase $\phi_0=\sum_{v\in V_j}\phi_{0,v}$. Defining the
advected phase $\phi=\phi_0\circ X^{-1}$ and its gradient
$k=\nabla\phi$, we obtain
\[
 D_t\phi=0,\qquad D_t k=-A^Tk,\qquad
 k^\#=F^{-T}k_{0,v}\quad\text{on }B_{4\rho}(\alpha_v).
\]
In particular, $k^\#(t,\alpha_v)=k_v(t)$ along the center trajectory.
Furthermore, the deformation bound $\|F\|_\infty+\|F^{-1}\|_\infty\le B$
and \eqref{eq:wave-inputs} give $B^{-1}|k_v(s)|\le|k_{0,v}|\le 2B$.
Because the affine function $\phi_{0,v}$ has size $O(|k_{0,v}|\rho)$ on
its cutoff annulus, the flow bounds of Lemma~\ref{lem:mean-inverse}
yield $\|\nabla^d\phi\|_\infty\le\cC_d L^{d-1}$ for every $d\ge1$.

For the amplitude, consider the linear operator
$\cL=-A+2\hat k\hat k^T A$. One verifies directly that the transport
equation $D_t b=\cL b+g$ preserves the orthogonality $b\perp k$
whenever $g\perp k$. Because the normal planes $k^\perp$ vary slightly
with the label $\alpha$, we rotate them onto the common plane
$n^\perp$, where $n_\alpha=\widehat{k^\#}$ and $n=\hat k_v$. Define the
skew-symmetric matrix $C_\alpha$ and orthogonal rotation $O_\alpha$ by
\[
 C_\alpha=n_\alpha n^T-nn_\alpha^T,\qquad
 O_\alpha=I+C_\alpha+\frac{C_\alpha^2}{1+n_\alpha\cdot n},
 \qquad O_\alpha n=n_\alpha.
\]
As we show in the proof of Lemma~\ref{lem:polarization} below,
$n_\alpha$ stays close to $n$ on $B_{3\rho}(\alpha_v)$, so the
denominator $1+n_\alpha\cdot n$ stays close to $2$. Let $b$ be the
unique solution of $D_t b=\cL b$ on the transported ball
$X(t,B_{3\rho}(\alpha_v))$ with initial datum
$b^\#(s,\alpha)=O_\alpha(s)a_v(s)$. Multiplying $b$ by a transported
nonnegative smooth envelope $\psi_v$—equal to $1$ on
$B_{\rho/2}(\alpha_v)$ and supported in $B_\rho(\alpha_v)$, whose derivatives cost at most
$C_m K^{32m}$ in the weighted norm—and summing over all $v\in V_j$
produces the global amplitude $a$ (with $\chi_j a=0$ for $j\ge1$ and
$t\le s$).

\begin{lemma}[Phase and polarization]\label{lem:polarization}
Let $v\in V_j$ and $s\le t\le T$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item For every label $\alpha\in B_{3\rho}(\alpha_v)$, we have
\begin{equation}\label{eq:slow-close}
 \frac{|b^\#-a_v|}{\beta_v}+\frac{|k^\#-k_v|}{|k_v|}
 \le CK^{15}L\rho,\qquad
 \|A^\#-A_v^*\|+\|b^\# k^{\#T}-a_vk_v^T\|\le CK^{16}L\rho .
\end{equation}
\item On the transported ball $X(t,B_\rho(\alpha_v))$, we have
$|a|\le2\beta_v$, $|a||k|\le3G_v$, and $\hat k^T A\hat a\ge(2K)^{-1}$
wherever $a\ne0$.
\item Let $\zeta$ and $g$ be smooth fields on the transported ball
$X(t,B_{3\rho}(\alpha_v))$, possibly depending on the $2\pi$-periodic
angle $\theta$, satisfying $D_t\zeta=\cL\zeta+g$ (with $D_t$ acting at
fixed $\theta$), $\zeta(s)\perp k(s)$, and $g\perp k$. Then, with all
weighted norms taken over this transported ball, for every integer
$m\ge0$,
\[
 \sup_{s\le t\le T}\frac{[\zeta(t)]_m+[D_t\zeta(t)]_m}{\beta_v(t)}
 \le\cC_m\left(\frac{[\zeta(s)]_m}{\beta_v(s)}
 +\sup_{s\le t\le T}\frac{[g(t)]_m}{\beta_v(t)}\right).
\]
\end{enumerate}
\end{lemma}

We refer to part~\textup{(iii)} as the \emph{polarization estimate}: it
asserts that no solution of the forced polarization equation grows
faster than the reference amplitude $\beta_v(t)$, up to a polynomial
factor in $K$.

\begin{proof}
We proceed in four steps: first comparing $k^\#$ with $k_v$, next
rotating the amplitude equation to the fixed moving plane $n^\perp$,
then bounding the center propagator in an adapted frame, and finally
applying variation of constants and induction on the derivative order
$m$.

\emph{Step 1: Wavevector comparison.}
On $B_{3\rho}(\alpha_v)$, Bernstein's inequality and the background
bounds yield $\|\partial_\alpha A^\#\|\le CK^2L$. Differentiating
$F_t=A^\# F$ with respect to $\alpha$ and using the propagator bound
$\|F(t)F(r)^{-1}\|\le K^2$ gives
\[
 \|\partial_\alpha F\|\le CK^5 L,\qquad
 \|\partial_\alpha F^{-1}\|\le CK^7 L .
\]
Since $k^\#=F^{-T}k_{0,v}$ agrees with $k_v$ at $\alpha_v$, the mean
value theorem gives $|k^\#-k_v|\le CK^8 L\rho$ on $B_{3\rho}(\alpha_v)$,
which in particular implies $|k^\#|\ge(2K)^{-1}$ by
\eqref{eq:wave-inputs}. Passing to unit vectors and using
$\dot n_\alpha=-(I-n_\alpha n_\alpha^T)A^{\#T} n_\alpha$ then yields
$|n_\alpha-n|\le CK^9 L\rho$ and $|\dot n_\alpha-\dot n|\le CK^{10}L\rho$.

\emph{Step 2: Rotation to the common plane $n^\perp$.}
For any solution $\zeta$ as in~\textup{(iii)}, the rotated field
$\widetilde\zeta=O_\alpha^T\zeta^\#$ takes values in $n^\perp$ and
satisfies
\[
 \partial_t\widetilde\zeta=(\cL_*+E_\alpha)\widetilde\zeta+O_\alpha^T g^\#,
\]
where $\cL_*=-A_v^*+2nn^T A_v^*$ is the generator at the center and
$E_\alpha=O_\alpha^T\cL^\# O_\alpha-O_\alpha^T\dot O_\alpha-\cL_*$ is
the perturbation. From Step~1 and the explicit formula for $O_\alpha$,
we have $\|O_\alpha-I\|\le CK^9L\rho$ and
$\|\dot O_\alpha\|+\|E_\alpha\|\le CK^{10}L\rho$. Because both
$\cL_*$ and $\cL_*+E_\alpha$ preserve $n^\perp$, the error matrix
$E_\alpha$ maps $n^\perp$ into itself. Thus the equation at an
arbitrary label $\alpha\in B_{3\rho}(\alpha_v)$ is a small perturbation
of the center equation, so it suffices to bound the propagator of
$\cL_*$ on $n^\perp$.

\emph{Step 3: The center propagator.}
In the orthonormal frame $(\hat a_v,n\times\hat a_v)$ of $n^\perp$, the
propagator of $\partial_t-\cL_*$ from time $r$ to time $t$ is upper
triangular. Its first diagonal entry is
$H_1(t,r)=\beta_v(t)/\beta_v(r)$, because $a_v$ is a solution. Since
$\tr A_v^*=0$, the tangential trace of $\cL_*$ on $n^\perp$ equals
$n^T A_v^* n=-\partial_t\log|k_v|$, so the determinant of the
propagator is $D_1(t,r)=|k_v(r)|/|k_v(t)|$. Solving the triangular
system gives the off-diagonal entry
\[
 H_1(t,r)\int_r^t l(z)D_1(z,r)H_1(z,r)^{-2}\,dz,\qquad |l|\le CK,
\]
where the bound on the coupling coefficient $l$ follows by
differentiating the unit vectors in \eqref{eq:engine-reference}. By
\eqref{eq:wave-inputs}, we have $D_1(z,r)\le K^2$ and
$H_1(z,r)^{-1}\le K$ for all $r\le z\le t$. Dividing the propagator by
$H_1(t,r)$, its second diagonal entry is therefore at most $K^4$ and
its off-diagonal entry is at most $CTK^5$. Hence the center propagator
on $n^\perp$ has operator norm at most $CK^5 H_1(t,r)$.

\emph{Step 4: Variation of constants and higher derivatives.}
We now apply Duhamel's formula to $\partial_t\widetilde\zeta
=\cL_*\widetilde\zeta+E_\alpha\widetilde\zeta+O_\alpha^T g^\#$ and
divide by $\beta_v(t)$. Since $\rho=L^{-1}K^{-32}$ and $T\le1$, the
perturbation $E_\alpha\widetilde\zeta$ is absorbed on the left-hand
side because
\[
 CK^5 T\sup\|E_\alpha\|\le CK^{15} L\rho=CK^{-17}<1/4 .
\]
Taking $\zeta=b$ (so $g=0$ and $\widetilde\zeta(s,\alpha)=a_v(s)$) and
applying this estimate to the difference $\widetilde\zeta-a_v$ yields
the bound for $|b^\#-a_v|/\beta_v$ in \eqref{eq:slow-close}; the
remaining inequalities in \eqref{eq:slow-close} follow from Step~1 and
the bound on $\partial_\alpha A^\#$, proving~\textup{(i)}.
Part~\textup{(ii)} then follows directly from~\textup{(i)},
\eqref{eq:wave-inputs}, and $CK^{17}L\rho=CK^{-15}$, since the envelope
takes values in $[0,1]$.

Finally, for~\textup{(iii)}, the case $m=0$ is the same variation of
constants with force $g$. For $m\ge1$, note that $n=n(t)$ is
independent of $\alpha$ and $\theta$, so applying label and angular
derivatives to $\widetilde\zeta$ preserves values in $n^\perp$. At each
order, the highest-order perturbation term with no derivative on
$E_\alpha$ is absorbed with the same factor $1/4$, while all remaining
commutator terms involve derivatives of $g^\#$ and lower-order
derivatives of $\widetilde\zeta$ with weighted coefficients bounded by
$\cC_m$ (by the flow bounds and the explicit formula for $O_\alpha$).
Induction on $m$, composition with $X^{-1}$, and reading off $D_t\zeta$
from $D_t\zeta=\cL\zeta+g$ complete the proof.
\end{proof}

\subsection{Asymptotic coefficients}

We next fix the periodic wave profile $f_\delta$ and construct the
coefficients $U_{[\ell]}$ of the asymptotic expansion so that the Euler
equations hold formally through order $h^N$.

\paragraph{The asymmetric wave profile.}
To keep the largest eigenvalue of the induced pressure Hessian small,
the slope $f_\delta'$ must equal $1$ at its peaks while never falling
below $-C\delta$. To construct such a profile, take a fixed even,
smooth, nonnegative bump function of height $1$ at zero, rescale its
width to $\delta$, periodize it with period $2\pi$, subtract its mean,
and normalize its value at zero to $1$. Denote the resulting periodic
function by $f_\delta'$, and let $f_\delta$ be its unique odd periodic
primitive vanishing at zero. By construction,
\[
 -C\delta\le f'_\delta\le1,\quad f'_\delta(0)=1,\quad
 \|f_\delta\|_\infty\le C\delta,\qquad
 \|f_\delta^{(m)}\|_\infty\le C_m\delta^{1-m}\quad(m\ge1).
\]

\paragraph{Profile equations and divergence-free potentials.}
In all profile calculations below, spatial derivatives $\nabla_x$ and
material derivatives $D_t$ act at fixed angle $\theta$; we write
$\langle\cdot\rangle$ for the average over $\theta\in\T$ and
$\partial_\theta^{-1}$ for the unique zero-mean periodic primitive in
$\theta$. We decompose each velocity coefficient as
$U_{[\ell]}=m_\ell+V_{[\ell]}$, where $m_\ell$ is a global
divergence-free mean field independent of $\theta$ (with $m_1=0$) and
$V_{[\ell]}=\sum_{v\in V_j}v_{\ell,v}$ is a sum of packet-supported
oscillations of zero angle mean. Similarly, we expand the pressure
profile as
\[
 P_h=P+\sum_{\ell=2}^N h^\ell\bar p_\ell
      +\sum_{\ell=1}^N h^{\ell+1} p_{\ell+1}^\circ ,
\]
where $\bar p_\ell$ is independent of $\theta$ and each
$p_{\ell+1}^\circ$ has zero angle mean.

Upon substituting $\theta=\phi/h$, the spatial gradient becomes
$\nabla_x+h^{-1}k\partial_\theta$, whereas $D_t$ is unchanged because
$D_t\phi=0$. Collecting powers of $h$ in the Euler equations shows that
the coefficient of $h^\ell$ ($2\le\ell\le N$) vanishes provided that
\[
 (D_t+A)U_{[\ell]}+\nabla_x(\bar p_\ell+p_\ell^\circ)
 +k\partial_\theta p_{\ell+1}^\circ+\Gamma_\ell
 +\mathbf1_{\{\ell=2\}}h^{-2}R=0,
\]
where the quadratic interaction source $\Gamma_\ell$ is given by
\[
 \Gamma_\ell=
 \sum_{i+b=\ell}U_{[i]}\cdot\nabla_x U_{[b]}
 +\sum_{i+b=\ell+1}(k\cdot U_{[i]})\partial_\theta U_{[b]}
 \qquad(i,b\ge1).
\]
Notice that the background residual $R$ is absorbed entirely at order
$\ell=2$. At order $\ell=1$, we set
\[
 V_{[1]}=\chi_j a f_\delta,\qquad
 \partial_\theta p_2^\circ=-2\chi_j f_\delta\,k^TAa/|k|^2 .
\]
Here and throughout this section, all divisions by $|k|^2$ are
performed inside the transported $3\rho$ balls on expressions supported
in the smaller $\rho$ balls (extended by zero outside); on each $3\rho$
ball we have $|k|\ge(2K)^{-1}$ by \eqref{eq:slow-close}. Since
$k\cdot V_{[1]}=0$ and $D_t a=\cL a$, the only first-order defect is
the startup term $h\dot\chi_j a f_\delta(\phi/h)$.

To ensure that the assembled velocity is automatically divergence free,
we write each oscillatory coefficient as a transverse part $W_\ell$
plus the slow curl of a vector potential from the preceding order.
Setting $Q^{\rm pot}_0=0$, we define inductively for $1\le\ell\le N$
\[
 V_{[\ell]}=W_\ell+\curl_x Q^{\rm pot}_{\ell-1},\qquad
 k\cdot W_\ell=0,\qquad
 Q^{\rm pot}_\ell=-|k|^{-2}k\times\partial_\theta^{-1}W_\ell ,
\]
so that $W_1=V_{[1]}$. By the vector triple product identity and
$k\cdot W_\ell=0$, we have
$k\times\partial_\theta Q^{\rm pot}_\ell=W_\ell$. Taking $\divg_x$ of
both sides and using $\curl_x k=0$ yields
\[
 \partial_\theta\big(k\cdot\curl_x Q^{\rm pot}_\ell\big)
 =-\divg_x W_\ell=-\divg_x V_{[\ell]} .
\]
Thus the component of $V_{[\ell+1]}$ parallel to $k$ is completely
determined by $Q^{\rm pot}_\ell$, leaving only $m_\ell$, $W_\ell$, and
the pressures $\bar p_\ell, p_{\ell+1}^\circ$ to be solved for at order
$\ell$.

The same identity expresses the angle mean $\langle\Gamma_\ell\rangle$
in divergence form. Indeed, the fast term in $\Gamma_\ell$ with $i=1$
vanishes because $k\cdot U_{[1]}=0$, while for every $i+b=\ell$ we have
$\partial_\theta(k\cdot U_{[i+1]})=-\divg_x U_{[i]}$; integrating by
parts in $\theta$ gives
$\langle(k\cdot U_{[i+1]})\partial_\theta U_{[b]}\rangle
=\langle(\divg_x U_{[i]})U_{[b]}\rangle$. Combining this with the slow
term yields
\begin{equation}\label{eq:global-stress}
 \langle\Gamma_\ell\rangle=\divg_x\sum_{i+b=\ell}
 \left(m_b\otimes m_i+
       \sum_{v\in V_j}\langle v_{b,v}\otimes v_{i,v}\rangle\right),
\end{equation}
where the divergence contracts the second index. Notice that each
ordered pair contributes a global mean product (for example,
$\divg_x(m_2\otimes m_2)$ at order $\ell=4$ need not vanish away from
the packets).

\begin{lemma}[Coefficients of the expansion]\label{lem:coefficients}
Set $r_{[\ell]}=8N+20-4\ell$ and $w_\ell=4(\ell-1)$ for
$1\le\ell\le N$. For each $2\le\ell\le N$, there exist smooth fields
$m_\ell,\bar p_\ell$ on $[0,T]$ and $W_\ell,p^\circ_{\ell+1}$ on
$[s,T]$ such that $\divg m_\ell=0$, $k\cdot W_\ell=0$, and the order-$\ell$
profile equation holds on $[s,T]$ with
$U_{[\ell]}=m_\ell+W_\ell+\curl_x Q^{\rm pot}_{\ell-1}$. The
oscillatory fields have zero angle mean and are supported in
$\bigcup_{v\in V_j}X(t,\overline B_\rho(\alpha_v))$; when $j\ge1$,
their extensions by zero to $t\le s$ are smooth and satisfy the profile
equations on $[0,T]$. Writing $p^\circ_{\ell+1,v}$ for the restriction
of $p^\circ_{\ell+1}$ to packet $v$ and setting $\bar p_1=0$, we have
at $r=r_{[\ell]}$ for all $1\le\ell\le N$:
\begin{equation}\label{eq:orders}
 \begin{aligned}
 [m_\ell]_r+[D_tm_\ell]_r+[\nabla\bar p_\ell]_r
     &\le\cC_N L^{w_\ell},\\
 [v_{\ell,v}(t)]_r+[D_tv_{\ell,v}(t)]_r+
 [p^\circ_{\ell+1,v}(t)]_r
     &\le\cC_N L^{w_\ell}\beta_v(t)\qquad(s\le t\le T).
 \end{aligned}
\end{equation}
Moreover, on each packet $v\in V_j$, the potentials satisfy
\[
 \big[\curl_x Q^{\rm pot}_\ell(t)\big]_{r_{[\ell]}-1}
 +\big[D_t\curl_x Q^{\rm pot}_\ell(t)\big]_{r_{[\ell]}-1}
 \le\cC_N L^{w_\ell+1}\beta_v(t)\qquad(s\le t\le T).
\]
\end{lemma}

In short, advancing by one order in $h$ loses at most four derivatives
of the profile and one factor of $L^4$.

\begin{proof}
We construct the coefficients and verify \eqref{eq:orders} by induction
on $\ell$, splitting the order-$\ell$ equation at each stage into its
angle mean and its zero-mean oscillation.

\emph{Step 1: Solving for the angle mean.}
At order $\ell\ge2$, taking the angle average of the profile equation
yields the single global linearized Euler system on $[0,T]$,
\[
 (D_t+A)m_\ell+\nabla\bar p_\ell=
 -\langle\Gamma_\ell\rangle-\mathbf1_{\{\ell=2\}} h^{-2}R.
\]
The right-hand side depends only on lower-order coefficients and the
background residual $R$. By the hypotheses of
Lemma~\ref{lem:single-step-flat}, we have $\sum_{i<j}M_i^{-2}<1/2$,
$\|\nabla R\|_\infty\le1/2$, and $(H_v+2)T^2\le1$, so
Lemma~\ref{lem:mean-inverse} applies with $H_*=H_v+2$ and supplies
smooth solutions $(m_\ell,\bar p_\ell)$ on $[0,T]$. Note that
multiplying the $\ell=2$ equation by $h^2$ cancels the entire
background residual $R$.

\emph{Step 2: Solving for the oscillation.}
Subtracting the mean equation from the full order-$\ell$ equation, we
define the known zero-mean oscillatory source
\[
 f_\ell=-\nabla_x p_\ell^\circ-\Gamma_\ell+\langle\Gamma_\ell\rangle
        -(D_t+A)\curl_x Q^{\rm pot}_{\ell-1}.
\]
In the fast part of $\Gamma_\ell$, the $b=\ell$ term vanishes because
$k\cdot U_{[1]}=0$, while the $i=\ell$ term involves only the already
determined component $k\cdot U_{[\ell]}=k\cdot m_\ell
+k\cdot\curl_x Q^{\rm pot}_{\ell-1}$. Thus $f_\ell$ is completely
known, and we seek $W_\ell\perp k$ and $p_{\ell+1}^\circ$ solving
$(D_t+A)W_\ell+k\partial_\theta p_{\ell+1}^\circ=f_\ell$. Projecting
orthogonally and parallel to $k$, we solve
\[
 \begin{aligned}
 D_tW_\ell&=\cL W_\ell+(I-\hat k\hat k^T)f_\ell,\qquad W_\ell(s)=0,\\
 \partial_\theta p_{\ell+1}^\circ
 &=\big(k\cdot f_\ell-2k^T A W_\ell\big)/|k|^2 .
 \end{aligned}
\]
Because $(I-\hat k\hat k^T)f_\ell\perp k$ has zero angle mean, the
first equation preserves $k\cdot W_\ell=0$ and zero mean; since
$k\cdot(D_t+A)W_\ell=2k^T A W_\ell$, the second equation enforces the
component parallel to $k$. Setting
$Q^{\rm pot}_\ell=-|k|^{-2}k\times\partial_\theta^{-1}W_\ell$ completes
the construction at order $\ell$.

Every term of $f_\ell$ contains at least one oscillatory factor (or its
derivative), so the support remains contained in the transported $\rho$
balls. When $j\ge1$, all time derivatives of $V_{[1]}$ and $p_2^\circ$
vanish at $t=s$ by the definition of $\chi_j$; this flatness at $t=s$
propagates inductively to $f_\ell$, $W_\ell$, $p_{\ell+1}^\circ$, and
$Q^{\rm pot}_\ell$ (even in products of $m_i$ with oscillations), so
their extensions by zero to $t\le s$ are smooth on $[0,T]$.

\emph{Step 3: Inductive order estimates.}
We first verify our derivative-order budget. The highest profile order
is $r_{[1]}=8N+16$; the mean equation uses at most $r_{[2]}+3$
derivatives, and $N+5\le r_{[N]}-1=4N+19$ suffices for frequency
truncation. Differentiating $F$ and $k$ requires at most one further
flow derivative at the highest profile order, so $8N+25$ spatial and
angular derivatives suffice throughout.

The base case $\ell=1$ of \eqref{eq:orders} follows directly from
Lemma~\ref{lem:polarization}. Now fix $\ell\ge2$ and assume that
\eqref{eq:orders} holds at all lower orders. Recall that each slow
derivative costs one derivative order and one factor of $L$, each
angular derivative costs one order, and $\partial_\theta^{-1}$ is
bounded at equal order.

For the mean estimate, observe that in \eqref{eq:global-stress} the
packet sums have disjoint supports for every spatial derivative, so the
weighted supremum of the sum equals the maximum over nodes $v\in V_j$,
while the global product $m_b\otimes m_i$ uses the lower-order mean
bounds. Applying $\divg_x$ followed by \eqref{eq:mean-inverse} consumes
$r_{[\ell]}+3\le r_{[\ell-1]}$ derivatives and costs
$L^{w_i+w_b+1+3/2}=L^{w_\ell-3/2}$. At $\ell=2$, the residual $R$ has
frequency support in $|\xi|\le 2L$, so Bernstein's inequality gives
$[h^{-2}R]_{r_{[2]}+2}\le C_r L^{-p}$. This establishes the first line
of \eqref{eq:orders}.

For the potentials, using the commutator
$[D_t,\partial_i]=-(\partial_i U)\cdot\nabla$, the bounds on $W_\ell$
and $D_t W_\ell$ at order $r_{[\ell]}$ immediately yield the claimed
estimate for $\curl_x Q^{\rm pot}_\ell$ at order $r_{[\ell]}-1$. In
particular, at index $\ell-1$ the completion
$\curl_x Q^{\rm pot}_{\ell-1}$ and its contribution to $f_\ell$ at
order $r_{[\ell]}$ are bounded by $\cC_N L^{w_\ell-3}\beta_v(t)$.

Finally, we bound the remaining terms of $f_\ell$ on packet $v$. Both
$\nabla_x p_\ell^\circ$ and the slow products in $\Gamma_\ell$ use at
most $r_{[\ell]}+1$ lower-order derivatives and cost $L^{w_\ell-3}$.
The dominant cost comes from the fast products, where $w_i+w_b=w_\ell$;
in every nonzero term the $\theta$-differentiated factor has
$b\le\ell-1$ (so $r_{[\ell]}+1$ derivatives are available), while the
known factor $k\cdot m_\ell+k\cdot\curl_x Q^{\rm pot}_{\ell-1}$
requires only order $r_{[\ell]}$. Subtracting $\langle\Gamma_\ell\rangle$
eliminates all purely mean products, so on packet $v$ at least one
factor of $\beta_v(t)$ survives in every oscillatory source while all
other amplitudes are bounded by $K$. Applying the polarization estimate
of Lemma~\ref{lem:polarization}\textup{(iii)} to $W_\ell$, reading off
$p_{\ell+1}^\circ$, and adding the completion bound yield the second
line of \eqref{eq:orders}, closing the induction without ever comparing
amplitudes across distinct nodes.
\end{proof}

\subsection{The approximate solution}

We now assemble the expansion coefficients into an exact
divergence-free field $U_h$ and truncate it in frequency to obtain
$U_j$. Writing $\mathcal{T}G(t,x)=G(t,x,\phi(t,x)/h)$ for phase
substitution, the definition of the potentials gives
\[
 h^{\ell+1}\curl(\mathcal{T}Q^{\rm pot}_\ell)
 =h^\ell\mathcal{T}W_\ell+h^{\ell+1}\mathcal{T}\curl_x Q^{\rm pot}_\ell .
\]
Summing over $1\le\ell\le N$ and regrouping powers of $h$, we define
\[
 \begin{aligned}
 H_j^{\rm av}&=\sum_{\ell=2}^N h^\ell m_\ell,\qquad
 O_j=\curl\sum_{\ell=1}^N h^{\ell+1}\mathcal{T} Q^{\rm pot}_\ell,\\
 U_h&=U+H_j^{\rm av}+O_j
 =U+\sum_{\ell=1}^N h^\ell\mathcal{T}U_{[\ell]}
     +h^{N+1}\mathcal{T}\curl_x Q^{\rm pot}_N ,
 \end{aligned}
\]
which is divergence free by construction. Let $S_\Lambda$ be a real,
even, smooth Fourier multiplier obtained by dilating a fixed profile so
that its symbol equals $1$ on $|\xi|\le\Lambda/2$ and vanishes for
$|\xi|>\Lambda$. We define the next approximation $U_j$ and its raw
Euler error $E^+$ by
\[
 U_j=U^+=S_\Lambda U_h,\qquad
 E^+=\partial_tU_j+U_j\cdot\nabla U_j+\nabla\mathcal TP_h .
\]
Because the Leray projection $\PP$ annihilates gradients, the Euler
residual of $U_j$ is simply $R_j=\PP E^+$.

\begin{lemma}[The approximate solution]\label{lem:approximate}
The field $U_j$ is smooth, divergence free, and supported in Fourier
space on $|\xi|\le\Lambda$, and satisfies
\[
 \|R_j\|_{C^1}+\|E^+\|_{C^1}
 \le\cC_N(h^{N-3}L^{4N}+h^{-2}\epsilon_{\rm in})\le\Lambda^{-2p^+}.
\]
Its increment $\Delta U_j=U_j-U$ obeys
\begin{equation}\label{eq:osc-split}
 \Delta U_j=S_\Lambda(H_j^{\rm av}+O_j),\qquad
 \|H_j^{\rm av}\|_{C^m}\le L^{-p+m+4.1}\quad(m\le p),\qquad
 \|O_j\|_\infty\le C\Lambda^{-0.49},
\end{equation}
where $O_j$ is supported in $\bigcup_{v\in V_j}\cS_{j,v}(t)$ and
vanishes for $t\le s$ when $j\ge1$. Furthermore,
\[
 U_j=U+h\chi_j a f_\delta(\phi/h)+E_0,\qquad
 \|E_0\|_\infty\le\cC_N h^2L^4,
\]
and its gradient satisfies
\begin{equation}\label{eq:gradient-expansion}
 \nabla U_j=A+\chi_j a k^T f'_\delta(\phi/h)+E_\nabla,\qquad
 \|E_\nabla\|_\infty\le\cC_N h L^4.
\end{equation}
\end{lemma}

\begin{proof}
We estimate the raw error of $U_h$, decompose the increment $Y=U_h-U$,
bound the high-frequency truncation tail $Y^{\rm hi}=(I-S_\Lambda)Y$,
and combine the resulting estimates to control $E^+$ and $R_j$.

\emph{Step 1: Error before frequency truncation.}
Note that $U_h$ includes one extra terminal coefficient
$h^{N+1}\mathcal{T}\curl_x Q^{\rm pot}_N$ beyond order $N$. By
Lemma~\ref{lem:coefficients} at $\ell=N$, this coefficient and its
material derivative have order $r_{[N]}-1$ and norm at most
$\cC_N L^{4N-3}$; its interaction with $U$ occurs through $D_t+A$, and
its interaction with any increment carries an extra factor of $h$ that
absorbs any fast derivative. Consequently, all terms through order $h^N$
remain cancelled except for the first-order startup defect
$h\dot\chi_j a f_\delta(\phi/h)$.

Set $E_h=D_t U_h+(U_h-U)\cdot\nabla U_h+\nabla\mathcal{T}P_h$. At each
remaining power $h^d$ ($N+1\le d\le 2N+2$), slow products cost at most
$L^{4(d-2)+1}$ and fast products cost at most $L^{4(d-1)}$ (up to
$\cC_N$), which also bounds the terminal pressure gradient and the
material derivative of the terminal velocity term. Since $hL\le1$, the
chain rule gives $\|\mathcal{T}G\|_{C^r}\le\cC_r h^{-r}[G]_r$. For the
startup defect when $j\ge1$, we use
$|\dot\chi_j|\le C\sqrt{M_{j-1}}\le CK$ together with the bound
$\epsilon_{\rm in}$ from \eqref{eq:wave-inputs} on the support of
$\dot\chi_j$. Summing over $d$ with $hL^4<1/2$ yields
\[
 \|E_h\|_{C^r}\le\cC_N
 (h^{N+1-r}L^{4N}+h^{1-r}\epsilon_{\rm in})\qquad(0\le r\le3).
\]

\emph{Step 2: Bounds on the increment.}
Let $Y=U_h-U=H_j^{\rm av}+O_j$. Because $U$ is supported in
$|\xi|\le L\le\Lambda/2$, we have $S_\Lambda U=U$ and hence
$\Delta U_j=S_\Lambda Y$. Summing $h^\ell L^{m+w_\ell}$ from $\ell=2$
gives the $C^m$ bound on $H_j^{\rm av}$ in \eqref{eq:osc-split}, while
$\cC_N h\le\Lambda^{-0.49}$ gives $\|O_j\|_\infty\le C\Lambda^{-0.49}$.
The support and early-vanishing properties of $O_j$ follow directly
from those of the potentials $Q^{\rm pot}_\ell$ in
Lemma~\ref{lem:coefficients}.

\emph{Step 3: The frequency truncation tail.}
Set $Y^{\rm hi}=(I-S_\Lambda)Y$, so that $U_j=U_h-Y^{\rm hi}$. Because
$Y$ oscillates at wavelength $h$ whereas $S_\Lambda$ cuts off only
above frequency $\Lambda/2=h^{-2}/2$, this tail is tiny. Explicitly,
the chain rule yields $\|Y\|_{C^m}\le\cC_N h^{1-m}$ for $m\le N+5$,
and $\|D_t Y\|_{C^m}\le\cC_N h^{1-m}$ together with
$\|\partial_t Y\|_{C^m}\le\cC_N h^{-m}$ for $m\le N+4$. Let
$\mathcal{K}$ denote the Euclidean kernel of $S_\Lambda$ at unit scale;
since its Fourier symbol equals $1$ near zero, $\int\mathcal{K}=1$ and
all higher moments $\int y^\nu\mathcal{K}(y)\,dy$ ($|\nu|\ge1$) vanish.
Expanding the periodic lift of $Y$ at $x-y/\Lambda$ around $x$ through
order $N-1$, the integrated remainder costs $C_N\Lambda^{-N}=C_N h^{2N}$
times the supremum of the $N$th spatial derivatives. Applying this to
spatial derivatives of $Y$ and $\partial_t Y$ gives
\[
 \|Y^{\rm hi}\|_{C^m}\le\cC_N h^{N+1-m},\qquad
 \|\partial_t Y^{\rm hi}\|_{C^m}\le\cC_N h^{N-m}\qquad(m\le4).
\]
In particular, all terms of $Y$ beyond the leading wave
$h\chi_j a f_\delta(\phi/h)$ start at order $h^2 L^4$ by
Lemma~\ref{lem:coefficients}, and $\|Y^{\rm hi}\|_\infty\le\cC_N h^{N+1}$,
establishing the expansion for $U_j$ and the bound on $E_0$.
Differentiating the leading term and combining \eqref{eq:orders} with
$\|Y^{\rm hi}\|_{C^1}\le\cC_N h^N$ yields \eqref{eq:gradient-expansion}.

\emph{Step 4: The residual.}
Substituting $U_j=U_h-Y^{\rm hi}$ into the definition of $E^+$ gives
\[
 E^+=E_h-\partial_t Y^{\rm hi}-U_h\cdot\nabla Y^{\rm hi}
      -Y^{\rm hi}\cdot\nabla U_h+Y^{\rm hi}\cdot\nabla Y^{\rm hi}.
\]
Since $\|U_h\|_{C^m}\le\cC_N h^{-m}$ for $m\le4$, distributing three
derivatives across $U_h\cdot\nabla Y^{\rm hi}$ (placing $a$ on $U_h$)
costs $\cC_N h^{-a}h^{N+1-(4-a)}=\cC_N h^{N-3}$, and the remaining
truncation terms obey the same bound. By the Sobolev embedding
$H^3\hookrightarrow C^1$ and boundedness of $\PP$ on $H^3$, we conclude
that
\[
 \|R_j\|_{C^1}\le C\|E^+\|_{C^3}
 \le\cC_N(h^{N-3}L^{4N}+h^{-2}\epsilon_{\rm in}).
\]
Using \eqref{eq:F2}, the two exponents in base $\Lambda$ are bounded by
$-12p^++3/2+(96p^++1/10)/p\le -10p^+$ and
$1+1/(10p)-40p^+\le -38p^+$, respectively. This proves the bounds on
$R_j$ and $E^+$ with ample room to spare.
\end{proof}

\subsection{The relative flow}\label{sec:rel-flow}

It remains to bound the new flow deformation $F_j$ and its inverse
$F_j^{-1}$. Integrating \eqref{eq:gradient-expansion} directly in time
would produce an unacceptable exponential of a power of $M$. Instead,
we factor the new flow through the old one via $Z=X^{-1}\circ X_j$: in
the labels of $X$, the leading linearized matrix is nilpotent, which
eliminates the exponential growth completely.

\begin{lemma}[The relative flow]\label{lem:relative-flow}
Define the relative flow $Z=X^{-1}\circ X_j$ on $[0,T]\times\T^3$.
Then $\|Z-\mathrm{id}\|_\infty\le\cC_N h\le\rho/12$, and $Z$ solves
\begin{equation}\label{eq:relative-flow}
 \begin{aligned}
 \dot Z&=hB_{\rm osc}(t,Z,\phi_0(Z)/h)+e(t,Z),\\
 B_{\rm osc}(t,y,\theta)&=F(t,y)^{-1}\chi_j(t)a^\#(t,y) f_\delta(\theta),\\
 \|e\|_\infty&\le\cC_N h^2L^4,\qquad
 \|\nabla_y e\|_\infty\le\cC_N h L^4 .
 \end{aligned}
\end{equation}
Each trajectory of $Z$ visits at most one packet. Inside packet $v$, we
have $k_{0,v}\cdot B_{\rm osc}=0$ and
\begin{equation}\label{eq:flow-linear}
 \partial_t D_\alpha Z=(\cN+\cE)D_\alpha Z,\qquad
 \cN=(\partial_\theta B_{\rm osc}) k_{0,v}^T,\qquad
 \|\cE\|_\infty\le\cC_N hL^4 ,
\end{equation}
while outside all packets the same equation holds with $\cN=0$.
Consequently,
\[
 \|F_j\|_\infty+\|F_j^{-1}\|_\infty\le C(B+B^3M).
\]
\end{lemma}

\begin{proof}
Differentiating $X(t,Z(t,\alpha))=X_j(t,\alpha)$ in time gives
$\dot Z=F(t,Z)^{-1}\Delta U_j^\#(t,Z)$, where the variable $y$ in
\eqref{eq:relative-flow} denotes the spatial argument prior to
evaluation at $Z(t,\alpha)$. Inserting the velocity expansion from
Lemma~\ref{lem:approximate} yields \eqref{eq:relative-flow} with
$e=F^{-1}E_0^\#$. The bound on $\|e\|_\infty$ is immediate, and the
bound on $\|\nabla_y e\|_\infty$ follows from
\eqref{eq:gradient-expansion}, since
$\nabla E_0=E_\nabla-h\chi_j f_\delta(\phi/h)\nabla a$ and
differentiating $F^{-1}$ costs at most $\cC_N L$.

Integrating \eqref{eq:relative-flow} in time gives
$\|Z-\mathrm{id}\|_\infty\le\cC_N h\le\rho/12$ before any derivative of
$Z$ is estimated. Since the packet centers are separated by at least
$12\rho$ by \eqref{eq:flat-sep}, each trajectory of $Z$ visits at most
one packet. Inside packet $v$, the identities $k^\#=F^{-T}k_{0,v}$ and
$a\perp k$ imply $k_{0,v}\cdot B_{\rm osc}=0$. Differentiating
\eqref{eq:relative-flow} with respect to $\alpha$ therefore yields
\eqref{eq:flow-linear} with $\cE=h\nabla_y B_{\rm osc}+\nabla_y e$,
where differentiating $B_{\rm osc}$ at fixed $\theta$ costs at most
$\cC_N L$.

Crucially, the fixed covector $k_{0,v}$ annihilates
$\partial_\theta B_{\rm osc}$ at every time along a trajectory, so
$\cN(t)\cN(r)=0$ for all $t,r\in[0,T]$. The principal propagator of
$\partial_t-\cN$ from $r$ to $t$ and its inverse are therefore given
explicitly by $I\pm\int_r^t\cN$. Using $|k_{0,v}|\le2B$,
$|a|\le2\beta_v$, and $|f'_\delta|\le1$, both have operator norm at
most $B_0=1+CB^2M$. Applying variation of constants forwards and
backwards in time bounds both full propagators by
\[
 B_0\exp(\cC_N B_0 h L^4)\le 2B_0,
\]
because $\cC_N B_0 h L^4\le\log 2$. Since $F_j=F(t,Z)D_\alpha Z$, the
claimed bound on $\|F_j\|_\infty+\|F_j^{-1}\|_\infty$ follows
immediately.
\end{proof}

We now assemble the results of
Sections~\ref{sec:phase-pol}--\ref{sec:rel-flow} to complete the proof
of the single-step branching lemma.

\begin{proof}[Proof of Lemma~\ref{lem:single-step-flat}]
Lemma~\ref{lem:approximate} already provides the smooth divergence-free
field $U_j$ supported in $|\xi|\le\Lambda$ together with the residual
bound $\|R_j\|_{C^1}\le\Lambda^{-2p^+}$ in \eqref{eq:step-output}. It
remains to verify the increment, pressure, and deformation estimates.

\emph{Increment bounds.}
The uniform velocity bound in \eqref{eq:G4-branch} follows directly
from \eqref{eq:osc-split}. The gradient bound in \eqref{eq:G4-branch}
follows from \eqref{eq:gradient-expansion}, since $|a||k|\le3G_v\le6M$
on each packet by Lemma~\ref{lem:polarization}\textup{(ii)}. When
$j\ge1$ and $t\le s$, the oscillatory part $O_j$ vanishes, so
\eqref{eq:osc-split} and the uniform $L^1$ kernel bound for $S_\Lambda$
yield \eqref{eq:early} (incorporating that kernel constant into $C(p)$).

\emph{Pressure Hessian upper bound.}
On the support of $a$, the leading term with two fast derivatives in
$\nabla^2(h^2\mathcal{T}p_2^\circ)$ equals
\[
 -2(\hat k^T A\hat a)|a||k|\chi_j f'_\delta(\phi/h)\,\hat k\hat k^T,
\]
and it vanishes where $a=0$. Although this matrix can have norm of
order $BM$ at the wave peaks, it enters there with a negative
(favorable) sign. Because $\hat k^T A\hat a>0$ by
Lemma~\ref{lem:polarization}\textup{(ii)} and $f_\delta'\ge-C\delta$,
its largest eigenvalue is at most $C\delta BM$ with an absolute
constant. All remaining terms in $\nabla^2(h^2\mathcal{T}p_2^\circ)$
cost at most $\cC_N(hL+h^2L^2)$; the mean pressure Hessians cost at
most $\cC_N h^2 L^5$ in total, and the higher oscillatory Hessians cost
at most $\cC_N\sum_{\ell=2}^N(hL^4)^{\ell-1}$ by \eqref{eq:orders}.
From the definitions of $E^+$ and $R_j$, we have
$\nabla^2 P_j=\nabla^2\mathcal{T}P_h+\nabla R_j-\nabla E^+$. Combining
$\delta BM=M^{-2.99}$ with Lemma~\ref{lem:approximate}, we obtain
\[
 \cH(P_j)\le\cH(P)+CM^{-2.99}+\cC_N(hL^8+h^{-2}\epsilon_{\rm in})
 \le\cH(P)+M^{-2}.
\]

\emph{Deformation bound.}
By Lemma~\ref{lem:relative-flow}, we have
$\|F_j\|_\infty+\|F_j^{-1}\|_\infty\le C(B+B^3M)=O(M^{1.03})$.
Combining this with \eqref{eq:osc-split} and
\eqref{eq:gradient-expansion} establishes the final bound in
\eqref{eq:step-output} and completes the proof.
\end{proof}

\section{Peak locking and tree synchronization}\label{sec:induction}

Having constructed a single simultaneous branching step in
Section~\ref{sec:engine}, we now close the multi-generation induction.
Two mechanisms make simultaneous branching across an arbitrary finite
tree possible: first, each parent wave displaces particle labels almost
orthogonally to its own wavevector, locking all child balls inside its
peak bands (Lemma~\ref{lem:peak-lock}, Figure~\ref{fig:peak-lock}); second, feeding these parent
shears into the finite-shear ODE handover of Appendix~\ref{app:handover}
keeps the coupling parameters of every branch uniformly close to common
reference values along the shared time schedule $[s_j,s_{j+1}]$
(Proposition~\ref{prop:tree-sync}).

\subsection{Propagation of the parent peak}

The children of a parent node $u\in V_j$ are planted near the peaks of
its wave at the initial time. We now verify that their Lagrangian
trajectories remain locked inside these peak bands throughout the active
window $[s_j,T_j]$, so that every child experiences the full rank-one
gradient of its parent. Crucially, the resulting error is a negative
power of $M_j$ uniformly on an entire ball around each child and is
independent of the number of offset layers placed in the band.

\begin{lemma}[Peak preservation on child balls]\label{lem:peak-lock}
Let $j\ge0$, let $u\in V_j$ be a parent node satisfying the hypotheses
of Lemma~\ref{lem:single-step-flat}, and define the peak-band
neighborhood
\[
 \mathcal P_{j,u}:=\left\{\alpha\in\overline B_{\rho_j/3}(\alpha_u):
 \dist\big(\phi_{0,u}(\alpha)/h_j,2\pi\Z\big)\le M_j^{-110}\right\}.
\]
Then the following statements hold:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item For every child $w$ of $u$ satisfying the separation
condition~\eqref{eq:flat-sep} and the radius
bound~\eqref{eq:plateau-radius}, we have
$\overline B_{5\rho_{j+1}}(\alpha_w)\subset\mathcal P_{j,u}$.
\item For every $\alpha\in\mathcal P_{j,u}$ and every
$t\in[s_j,T_j]$, the gradient of $U_j$ along the trajectory
$X_j(t,\alpha)$ satisfies
\begin{equation}\label{eq:G3-branch}
 \left\|\nabla U_j(t,X_j(t,\alpha))-A_u^*(t)-a_u(t)k_u(t)^T\right\|
 \le M_j^{-100}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Throughout the proof we fix $j\ge0$ and abbreviate $M=M_j$, $h=h_j$,
$\rho=\rho_j$, $K=K_j$, $L=L_{j-1}$, $\Lambda=L_j$, and
$\delta=\delta_j$, as in Section~\ref{sec:engine}. We proceed in
three steps: verifying the spatial inclusion, tracking the wave phase
along trajectories starting in $\mathcal P_{j,u}$, and inserting the
phase bound into the gradient expansion.

\emph{Step 1 (Spatial inclusion).}
Let $w$ be a child of $u$ satisfying \eqref{eq:flat-sep} and
\eqref{eq:plateau-radius}. Since $\rho_{j+1}\le h^2\ll\rho$ by
\eqref{eq:plateau-radius} and \eqref{eq:F2}, the ball
$\overline B_{5\rho_{j+1}}(\alpha_w)$ is contained in
$\overline B_{\rho/3}(\alpha_u)$, where the initial phase $\phi_{0,u}$
is affine with gradient $k_{0,u}$. For every
$\alpha\in\overline B_{5\rho_{j+1}}(\alpha_w)$, the triangle inequality
and \eqref{eq:flat-sep} therefore give
\[
 \dist\big(\phi_{0,u}(\alpha)/h,2\pi\Z\big)
 \le \tfrac12 M^{-110}+5|k_{0,u}|\rho_{j+1}/h
 \le \tfrac12 M^{-110}+10Kh\le M^{-110},
\]
where the final two inequalities use $|k_{0,u}|\le2K$,
$\rho_{j+1}\le h^2$, $K=M^{10}$, and $h=\Lambda^{-1/2}\le M^{-150}$ from
\eqref{eq:F2}. Notice that this bound depends only on the offset of
$\alpha_w$ from the nearest peak plane and is therefore uniform in the
number of layers placed inside the band. This proves~\textup{(i)}.

\emph{Step 2 (Phase preservation along trajectories).}
Now fix $\alpha\in\mathcal P_{j,u}$ and consider the relative flow
$Z(t,\alpha)$ defined in Section~\ref{sec:engine}. By
\eqref{eq:relative-flow}, the point $Z(t,\alpha)$ remains inside
$\overline B_{5\rho/12}(\alpha_u)$ for all $t\in[0,T_j]$, a region on
which the envelope $\psi_u$ of Section~\ref{sec:engine} is identically
equal to $1$.
Define the rescaled phase along the relative trajectory by
\[
 \Theta(t):=k_{0,u}\cdot(Z(t,\alpha)-\alpha_u)/h.
\]
Because the oscillatory drift $B_{\rm osc}$ is orthogonal to $k_{0,u}$
(that is, $k_{0,u}\cdot B_{\rm osc}=0$), the wave does not transport the
particle across its own phase planes; differentiating $\Theta$ yields
$\dot\Theta(t)=k_{0,u}\cdot e(t,Z(t,\alpha))/h$. Integrating over
$[0,T_j]$ and applying the error bound in \eqref{eq:relative-flow}
(which also incorporates the global mean drift prior to startup), we
obtain
\[
 \dist\big(\Theta(t),2\pi\Z\big)\le M^{-110}+\cC_N hL^4
 \qquad(0\le t\le T_j).
\]

\emph{Step 3 (Gradient estimate).}
Finally, let $t\in[s_j,T_j]$. On this interval the temporal cutoff
satisfies $\chi_j(t)=1$, so we may evaluate the gradient expansion
\eqref{eq:gradient-expansion} at $X_j(t,\alpha)=X(t,Z(t,\alpha))$ and
combine it with the slow-field comparison \eqref{eq:slow-close} and the
profile estimate
$|f'_\delta(\Theta)-1|\le C\delta^{-1}\dist(\Theta,2\pi\Z)$. The total
deviation from $A_u^*(t)+a_u(t)k_u(t)^T$ is bounded by
\[
 CK^{16}L\rho+CM\delta^{-1}M^{-110}+\cC_N hL^8
 \le CM^{-160}+CM^{-105}+M^{-147}\le M^{-100},
\]
where the dominant contribution is the second term, arising from the
initial phase offset permitted in \eqref{eq:flat-sep}. Only the
generation-$j$ field $U_j$ and the prescribed radius bound for
generation $j+1$ have been used, completing the proof
of~\eqref{eq:G3-branch}.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=stealth]
\definecolor{ssblue}{HTML}{3B6998}
\definecolor{stealthred}{HTML}{A4243B}

\begin{scope}[shift={(0,0)}]
  \draw[black!55, dashed, line width=0.65pt, fill=black!2] (0,0) circle (2.00cm);
  \node[anchor=south west,font=\scriptsize,text=black!75]
    at (1.15,1.62) {$B_{\rho_j}(\alpha_u)$};

  \begin{scope}
    \clip (0,0) circle (1.28cm);
    \fill[white] (-1.4,-1.4) rectangle (1.4,1.4);
    \foreach \y in {-0.92,-0.46,0,0.46,0.92}{
      \fill[stealthred!16] (-1.35,\y-0.085) rectangle (1.35,\y+0.085);
      \draw[stealthred!45, line width=0.35pt] (-1.35,\y-0.085) -- (1.35,\y-0.085);
      \draw[stealthred!45, line width=0.35pt] (-1.35,\y+0.085) -- (1.35,\y+0.085);
    }
    \foreach \x/\y in {
      -0.72/0.46, -0.18/0.46, 0.34/0.46, 0.82/0.46,
      -0.90/0.00, -0.32/0.00, 0.24/0.00, 0.78/0.00,
      -0.62/-0.46, -0.04/-0.46, 0.52/-0.46,
      -0.28/0.92, 0.32/0.92,
      -0.28/-0.92, 0.28/-0.92
    }{
      \fill[stealthred] (\x,\y) circle (1.5pt);
    }
    \draw[ssblue,->,line width=0.75pt] (-0.88,0.46) -- (-0.40,0.46);
    \draw[ssblue,->,line width=0.75pt] (0.40,-0.46) -- (0.88,-0.46);
  \end{scope}
  \draw[black!75, line width=0.7pt] (0,0) circle (1.28cm);

  \node[anchor=north,font=\scriptsize,text=black!85,fill=white,inner sep=1.5pt]
    at (0,-1.38) {$\overline B_{\rho_j/3}(\alpha_u)$ ($\psi_u\equiv 1$)};

  \draw[black!70,->,line width=0.65pt] (-2.90,-1.55) -- (-2.90,-0.70)
    node[above,font=\scriptsize] {$k_{0,u}$};
  \draw[black!70,->,line width=0.65pt] (-2.90,-1.55) -- (-2.05,-1.55)
    node[below,font=\scriptsize] {$a_u$};

  \draw[black!60, densely dotted, line width=0.65pt]
    (0.04,-0.15) rectangle (0.94,0.15);
  \coordinate (ztop) at (0.94,0.15);
  \coordinate (zbot) at (0.94,-0.15);
\end{scope}

\begin{scope}[shift={(3.15,-1.42)}]
  \coordinate (rtop) at (0,2.84);
  \coordinate (rbot) at (0,0);

  \draw[black!60, line width=0.6pt, rounded corners=1.5pt, fill=white]
    (0,0) rectangle (6.10,2.84);

  \fill[stealthred!13] (0.05,0.68) rectangle (6.05,2.14);
  \draw[stealthred!55, dashed, line width=0.55pt] (0.05,0.68) -- (6.05,0.68);
  \draw[stealthred!55, dashed, line width=0.55pt] (0.05,2.14) -- (6.05,2.14);
  \draw[stealthred!40, dotted, line width=0.5pt] (0.05,1.41) -- (6.05,1.41);

  \draw[stealthred, fill=stealthred!30, line width=0.65pt] (1.15,1.34) circle (0.28cm);
  \fill[stealthred] (1.15,1.34) circle (1.3pt);
  \node[anchor=south,font=\scriptsize,text=stealthred!90!black]
    at (1.15,1.66) {$\overline B_{5\rho_{j+1}}(\alpha_w)$};

  \draw[stealthred, fill=stealthred!30, line width=0.65pt] (4.45,1.48) circle (0.28cm);
  \fill[stealthred] (4.45,1.48) circle (1.3pt);

  \draw[ssblue, line width=1.1pt, ->]
    (1.15,1.34) .. controls (2.15,1.46) and (2.95,1.36) .. (3.70,1.44);
  \fill[ssblue] (3.70,1.44) circle (1.3pt);
  \node[anchor=south,font=\scriptsize,text=ssblue!90!black]
    at (2.68,1.46) {$Z(t,\alpha)$};
  \node[anchor=north,font=\scriptsize,text=ssblue!85!black]
    at (2.68,1.32) {$B_{\rm osc}\perp k_{0,u}$};

  \node[anchor=north west,font=\scriptsize,text=stealthred!90!black]
    at (0.12,2.76) {Peak band $\mathcal P_{j,u}$ (width $\sim M_j^{-110}h_j/|k_{0,u}|$)};

  \draw[black!65,<->,line width=0.5pt] (5.70,0.68) -- (5.70,2.14);

  \node[anchor=south,font=\scriptsize,text=black!75]
    at (3.05,0.10) {phase drift $\le \cC_N h_j L_{j-1}^4 \ll M_j^{-110}$ on $[0,T_j]$};
\end{scope}

\draw[black!40, densely dotted, line width=0.55pt] (ztop) -- (rtop);
\draw[black!40, densely dotted, line width=0.55pt] (zbot) -- (rbot);
\end{tikzpicture}
\caption{Geometry of peak preservation (Lemma~\ref{lem:peak-lock},
scales compressed for visibility). \emph{Left:} Cross-section of a
parent wave packet $B_{\rho_j}(\alpha_u)$ in the $(a_u,k_{0,u})$-plane;
child balls $\overline B_{5\rho_{j+1}}(\alpha_w)$ sit inside parallel
peak bands $\mathcal P_{j,u}$ within the plateau $\psi_u\equiv1$.
\emph{Right:} Because the oscillatory drift satisfies
$B_{\rm osc}\perp k_{0,u}$, relative trajectories $Z(t,\alpha)$ glide
parallel to the peak band and remain locked inside $\mathcal P_{j,u}$
throughout $[0,T_j]$.}
\label{fig:peak-lock}
\end{figure}

\subsection{Synchronization and induction}

We now iterate the construction across all generations. At each transfer
from parent to child, the two shear coupling parameters of a daughter
wave are determined, up to small errors, by those of its parent. To
ensure that every node of a given generation operates on the same
shared clock $s_j$, we must show that these couplings remain uniformly
close to common reference values along every path of the tree.

For each generation $j\ge0$ and each node $u\in V_j$, we define at time
$s_j$ the orthonormal frame
\[
 e_{1,u}:=\hat a_u(s_j),\qquad
 e_{2,u}:=\hat k_u(s_j),\qquad
 e_{3,u}:=e_{1,u}\times e_{2,u},
\]
and the associated coupling parameters
\[
 b_u:=e_{2,u}^T A_u^*(s_j)e_{1,u},\qquad
 \kappa_u:=\frac{e_{3,u}^T A_u^*(s_j)e_{1,u}}{b_u},\qquad
 r_u:=\log\!\left(\frac{\kappa_u}{\bar\kappa_j}\right).
\]
Here $r_u$ (indexed by a tree node $u$) denotes the logarithmic
coupling deviation, whereas $r_j$ denotes a spatial radius. At other
times $t$, we evaluate the same frame by inserting the reference
directions at time $t$.

\begin{proposition}[Synchronization on the tree]\label{prop:tree-sync}
Assume that $Q_{-1}$ is sufficiently large (depending only on the
prescribed background field $v$). Then for any successive choices of
nonempty finite generations $\{V_j\}_{j\ge1}$ satisfying the radius
bound~\eqref{eq:plateau-radius} and the separation
condition~\eqref{eq:flat-sep}, the inductive construction runs
indefinitely, every generation satisfies
Lemmas~\ref{lem:single-step-flat} and~\ref{lem:peak-lock}, and the
coupling parameters obey the uniform bounds
\begin{equation}\label{eq:tree-sync}
 |r_u|\le Ce^{-q^2/2},\qquad |b_u-1|\le Ce^{-q^2},
 \qquad \frac{3}{4}\le b_u\le\frac{5}{4}
\end{equation}
for all nodes $u\in\bigcup_{j\ge0}V_j$.
\end{proposition}

\begin{proof}
We argue by induction on the generation index $j\ge0$. Our inductive
hypothesis at stage $j$ asserts that:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item the wave inputs \eqref{eq:wave-inputs} hold at generation $j$;
\item for every node $u$ in the tree prefix up to generation $j$, we
have $|r_u|+|\log b_u|\le\frac{1}{20}$; and
\item for every parent-child edge $(u,w)$ from level $i<j$ to level
$i+1$, we have $\kappa_w/\kappa_u\in[1,3]D_i^{-2}$.
\end{enumerate}
Once these hypotheses hold at stage $j$,
Lemmas~\ref{lem:single-step-flat} and~\ref{lem:peak-lock} produce the
approximate solution $U_j$ together with its gradient estimate on all
child balls, and Proposition~\ref{prop:handover} governs the evolution
of the daughter waves. We first verify the base case at the root, next
check the hypotheses of Proposition~\ref{prop:handover} (time horizon
and perturbation size $\epsilon$), then close the coupling recurrence
along tree paths to obtain the stronger bounds~\eqref{eq:tree-sync}
(which in turn preserve~\textup{(b)}), and finally verify the wave
inputs~\eqref{eq:wave-inputs} at generation $j+1$.

\emph{Step 1 (Base case at the root).}
At the root $o$, we solve the reference ODE \eqref{eq:engine-reference}
with initial data $a_o(0)=M_0 e$ and $k_o(0)=k^{\rm in}$. Since
$e\times k^{\rm in}=(m+\kappa_0 n)/\sqrt{1+\kappa_0^2}$, the projections
of $A_o^*(0)e$ onto $k^{\rm in}$ and $e\times k^{\rm in}$ are
\[
 \frac{\lambda|d|}{\sqrt{1+\kappa_0^2}}(1,\kappa_0)=(1,\kappa_0),
\]
with $d$ and $\lambda$ as in Lemma~\ref{lem:galerkin-init}.
Consequently, $b_o=1$ and $\kappa_o=\kappa_0$ identically, which is the
normalization arranged in that lemma. By the Galerkin bounds of
Lemma~\ref{lem:galerkin-init}, both $A_o^*$ and $\dot A_o^*$ are
uniformly controlled in terms of $v$; hence over $[0,T_0]$ the
variations of $a_o/M_0$, $k_o$, and the primary coupling are $O_v(T_0)$,
which verifies~\eqref{eq:wave-inputs} at $j=0$. Applying
Lemma~\ref{lem:single-step-flat} to the root produces the approximation
$U_0$ with its pressure and starts the common clock. (The same argument
applies to finitely many roots at once, provided that their balls
satisfy~\eqref{eq:flat-sep} and that all of them have this normalization
with the same $\lambda$.)

\emph{Step 2 (Time horizon for the handover).}
Assume now that the inductive hypothesis holds at stage $j$, and let
$w\in V_{j+1}$ be a child of $u\in V_j$. We prepare to apply
Proposition~\ref{prop:handover} with the matrix paths and parameters
\[
 A=A_u^*,\qquad
 \mathcal A(t)=\nabla U_j(t,X_j(t,\alpha_w)),\qquad
 (a,k)=(a_u,k_u),\qquad b_*=b_u,\qquad \kappa=\kappa_u.
\]
By Lemma~\ref{lem:peak-lock} (specifically~\eqref{eq:G3-branch}), the
difference $\mathcal A(t)-(A_u^*(t)+a_u(t)k_u(t)^T)$ has operator norm
at most $M_j^{-100}$ on $[s_j,T_j]$. This is the sole place where the
parent phase enters the transfer; in particular, neither $A_u^*$ nor the
parent frame changes when $w$ is placed off the central peak plane, and
no time derivative of the perturbation is needed.

To verify the time-interval hypothesis of
Proposition~\ref{prop:handover}, we set $\Omega_u:=\sqrt{2b_uM_j}$.
The rescaled terminal time and effective transfer parameter are then
\[
 \tau_u^*:=\Omega_u(s_{j+1}-s_j)=\frac{\sqrt{b_u}\,D_j}{\bar\kappa_j},
 \qquad
 D_u^{\rm eff}:=\kappa_u\tau_u^*=\sqrt{b_u}\,e^{r_u}D_j.
\]
By the inductive bound $|r_u|+|\log b_u|\le\frac{1}{20}$ and the
parameter estimate~\eqref{eq:F3} for $\bar\kappa_j$, we have
$D_u^{\rm eff}\ge1$ and $J_u:=2+\tau_u^*\le M_j^{1/10000}$. It follows
that
\[
 \frac{\tau_u^*+1}{\Omega_u}\le C M_j^{-1/2+1/10000}<T_j-s_j,\qquad
 \Omega_u(T_{j+1}-s_{j+1})\le CM_j^{-99.5}<\tau_{\rm ext}.
\]
Both matrix paths are therefore smooth up to rescaled time $\tau_u^*+1$,
and the extension window in Proposition~\ref{prop:handover} covers
$[s_j,T_{j+1}]$. On the completed field $U_j$, we solve the daughter
equations up to $\tau_u^*+1$ with $\ell_u:=\sqrt{M_j/(2b_u)}$, initial
wavevector $k_w(s_j)=e_{2,u}+e_{3,u}$, and initial amplitude $a_w(s_j)$
chosen as any positive multiple of
$e_{1,u}-\ell_u^{-1}e_{2,u}+\ell_u^{-1}e_{3,u}$.

\emph{Step 3 (Bounding the perturbation parameter $\epsilon$).}
It remains to bound the perturbation size $\epsilon$ in
\eqref{eq:handover-data}, which requires controlling the time variation
of the parent data. Only the previous-generation field $U_{j-1}$ enters
$\dot A_u^*=(D_t A)^\#(t,\alpha_u)$. By~\eqref{eq:step-output}, the two
largest eigenvalues of the pressure Hessian of $U_{j-1}$ are at most
$H_v+1$, while $|\Delta P|=|\tr(A^2)|\le3M_{j-1}^8$; hence the smallest
eigenvalue is at least $-2(H_v+1)-3M_{j-1}^8$. Combining this bound with
the flow identities~\eqref{eq:flow-identities} and the residual estimate
$\|\nabla R\|_\infty\le1$ yields
\[
 \|\dot A_u^*\|\le2(H_v+1)+4M_{j-1}^8+1\le M_{j-1}^{10}
\]
once $Q_{-1}$ is taken sufficiently large depending on $v$. Moreover, by
\eqref{eq:engine-reference}, both the frame angular velocity and
$|\partial_t\log G_u|$ are $O(M_{j-1}^4)$. Since the active interval has
length at most $M_j^{-1/4}$ and $M_{j-1}^{10}=M_j^{1/40}$, the total
variations of both couplings and of $G_u/M_j$ are at most
$CM_j^{-1/4}M_{j-1}^{10}=CM_j^{-0.225}$. Summing the three contributions
to $\epsilon$ gives
\[
 \epsilon\le C\big(M_j^{-1/4}M_{j-1}^{10}
      +M_j^{-1/2}M_{j-1}^4+M_j^{-100}\big)\le M_j^{-1/5},
 \qquad \epsilon J_u^{20}\le M_j^{-0.198}.
\]
Thus all hypotheses of Proposition~\ref{prop:handover} are satisfied.

\emph{Step 4 (Coupling recurrence and uniform bounds).}
Applying the output estimates~\eqref{eq:handover-output} of
Proposition~\ref{prop:handover}, we obtain
\[
 \frac{b_w}{b_u}=1+O(\kappa_u^2+\epsilon J_u^{13}),\qquad
 \frac{\kappa_w}{\kappa_u}=2(D_u^{\rm eff})^{-2}\big(1+O(\sqrt{\kappa_u})\big).
\]
Because $|2r_u+\log b_u|\le\frac{1}{10}$ by the inductive hypothesis and
$\kappa_u$ is uniformly small, the second relation immediately gives
$\kappa_w/\kappa_u\in[1,3]D_j^{-2}$, verifying~\textup{(c)} at stage
$j+1$. Taking logarithms and substituting the reference recurrence
$\bar\kappa_{j+1}=2\bar\kappa_j/D_j^2$, we rewrite these two relations
as
\begin{equation}\label{eq:r-recurrence}
 r_w=-r_u-\log b_u+\delta_{u,w},\qquad
 \log b_w=\log b_u+\eta_{u,w},
\end{equation}
where $|\delta_{u,w}|\le C(\sqrt{\bar\kappa_j}+M_j^{-0.19})$ and
$|\eta_{u,w}|\le C(\bar\kappa_j^2+M_j^{-0.19})$.

Crucially, the system~\eqref{eq:r-recurrence} does not amplify errors:
the shifted variable $\widetilde r_u:=r_u+\frac12\log b_u$ satisfies
\[
 \widetilde r_w=-\widetilde r_u+\delta_{u,w}+\tfrac12\eta_{u,w},
\]
so $|\widetilde r_w|\le|\widetilde r_u|+|\delta_{u,w}|+\frac12|\eta_{u,w}|$.
Since the root satisfies $r_o=\log b_o=0$, summing the absolute errors
along each root-to-node path and using $\bar\kappa_i\le e^{-q^2-ci^3}$
together with $M_i=\exp(q^3 400^i)$ yields the uniform
estimates~\eqref{eq:tree-sync}. In particular,
$|r_w|+|\log b_w|\le\frac{1}{20}$ for $q$ sufficiently large, verifying
inductive hypothesis~\textup{(b)} at stage $j+1$.

\emph{Step 5 (Wave inputs at generation $j+1$).}
Finally, we rescale $a_w$ by the unique positive constant ensuring
$G_w(s_{j+1})=M_{j+1}$ and restrict $(a_w,k_w)$ to $[s_j,T_{j+1}]$. By
linearity of the daughter ODE, this rescaling leaves both couplings and
all amplitude ratios unchanged. Proposition~\ref{prop:handover} provides
a uniform positive lower bound on the primary coupling, together with
$G_w\le2M_{j+1}$, $\beta_w\le4M_{j+1}$, and bounds $CJ_u^2$ on the
wavevector magnitude, its reciprocal, and the historical amplitude
ratio—all of which lie strictly below $K_{j+1}$.

It remains to check the startup smallness condition in
\eqref{eq:wave-inputs}. During the common startup interval
$[s_j,s_j+\bar\Omega_j^{-1}]$, the rescaled time satisfies
$\tau\le\sqrt{b_u}<2$. Combining the entrance estimate of
Proposition~\ref{prop:handover} with \eqref{eq:F3} and the relation
$\sigma_{j+1}=o(Q_{j+2})$ from \eqref{eq:F4}, we obtain
\[
 \sup_{s_j\le t\le s_j+\bar\Omega_j^{-1}}\beta_w(t)
 \le CM_{j+1}e^{-c_1/\sqrt{\kappa_u}}
 \le e^{-40Q_{j+2}}=L_{j+1}^{-40p_{j+2}}.
\]
This verifies all of \eqref{eq:wave-inputs} at generation $j+1$ before
its spatial construction. Applying Lemmas~\ref{lem:single-step-flat}
and~\ref{lem:peak-lock} closes the induction.
\end{proof}

\begin{remark}[Persistence of estimates across time intervals]\label{rem:intervals}
The time intervals appearing in the induction serve distinct roles; in
particular, no finite-stage gradient bound along a peak is propagated
directly through an infinite sequence of subsequent gradients.
\begin{center}
\small
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}ll>{\raggedright\arraybackslash}p{0.59\linewidth}@{}}
\toprule
Field & Normalized times & Available estimate\\
\midrule
$U_j$ & $[0,T_j]$ & Residual, Hessian upper bound, and both deformations
in \eqref{eq:step-output}.\\
$U_j$ & $[s_j,T_j]$ & Parent gradient on every child ball
in \eqref{eq:G3-branch}.\\
$\Delta U_{j+1}$ & $[0,s_j]$ & Small increment at each fixed spatial
order for large $j$, by \eqref{eq:early}.\\
$\Delta U_{j+1}$ & $[s_j,s_j+\bar\Omega_j^{-1}]$ &
Small gradient from the entrance amplitude and \eqref{eq:gradient-expansion}.\\
$U_{j+1}$ & $[0,T_{j+1}]$ & Next approximation, with
\mbox{$s_{j+1}<T_*<T_{j+1}<T_j$}.\\
\bottomrule
\end{tabular}
\end{center}
On the interval $[s_j,s_{j+1}]$, all increments from generation $j+2$
onward remain in their early quiescent intervals.
\end{remark}

\section{Fractal packing and the terminal flow}\label{sec:packing}

In this section we select the wave-packet centers within the inductive
framework of Proposition~\ref{prop:tree-sync} so that the limiting
Lagrangian singular set has prescribed Hausdorff dimension $D\in[0,3]$
and zero three-dimensional volume. Passing to the limit $j\to\infty$
yields a smooth solution of \eqref{eq:euler} on $[0,T_*)$ whose
vorticity diverges as $t\uparrow T_*$, together with a terminal
volume-preserving homeomorphism $X(T_*,\cdot)$ that preserves this
dimension. Finally, we summarize exterior smooth continuation away from
the physical singular set (proved in full in
Appendix~\ref{app:continuation}) and establish the fixed-time Orlicz
stealth bound~\eqref{eq:fixed-time-stealth} in physical units.
Throughout, the analytical inputs are
Lemmas~\ref{lem:single-step-flat} and~\ref{lem:peak-lock} at every
generation.

\subsection{Choosing the tree during the induction}

Let $T_*:=\lim_{j\to\infty}s_j$. Until the final rescaling in
Section~\ref{sec:rescaling} below, we work in the normalized time
variable of the approximations $U_j$. All distances on $\T^3$ are
measured with the flat metric, and every small ball considered below
admits an isometric lift to $\R^3$.

The Hausdorff dimension of the limiting label set is governed by the
asymptotic growth of the packet count $N_j=|V_j|$ relative to the
inverse radius $1/\rho_j$, namely $\lim_{j\to\infty}\log N_j/\log(1/\rho_j)$.
Heuristically, each parent ball of radius $\rho_{j-1}$ accommodates
three nested levels of geometric packing
(Figure~\ref{fig:packing-regimes}):
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item placing children on a single peak plane yields roughly
$(\rho_{j-1}/\rho_j)^2$ sites per parent, reaching dimensions
$0\le D\le 2$;
\item since consecutive peak planes are separated by roughly
$\rho_j^{1/2}$ to leading order in the exponent, utilizing all parallel
peak planes contributes up to an additional $\frac12$, reaching
$2<D\le 5/2$;
\item for $5/2<D\le 3$, placing multiple offset layers inside the small
phase thickness of each peak band supplies the remaining $\frac12$,
while a deliberate logarithmic deficit in the layer count keeps the
total packet volume summable and forces zero volume even at $D=3$.
\end{enumerate}

To make these counts precise, we set
\[
 \mathfrak{q}_j:=Q_{j-1},\qquad
 A_j^{\rm rad}:=\log(1/\rho_j)=\mathfrak{q}_j+10C_0\sigma_j
 \qquad(j\ge0).
\]
For each $j\ge1$, we place the children of a parent $u\in V_{j-1}$
inside its plateau ball $B_{r_{j-1}}(\alpha_u)$ of radius
$r_{j-1}=\rho_{j-1}/4$. Because the generation-$(j-1)$ wave has already
been constructed, its initial label phase $\phi_{0,u}$ is affine on
this plateau, so consecutive peak planes are separated by the exact
spacing $\Delta_u:=2\pi h_{j-1}/|k_{0,u}|$. Recall that $k_{0,u}$ is
obtained by applying the transpose of the prior deformation gradient at
launch to the incoming physical wavevector (which has length $1$ at a
root and length $\sqrt2$ at a successor). Since the prior deformation
and its inverse are bounded by $B_1:=1$ for $j=1$ and by
$B_j:=M_{j-2}^4$ for $j\ge2$, we obtain
\[
 \Delta_u=\frac{2\pi h_{j-1}}{|k_{0,u}|},
 \qquad
 \frac{c h_{j-1}}{B_j}\le\Delta_u\le C B_j h_{j-1}.
\]
Because $\Delta_u$ depends slightly on the parent $u$, we restrict to a
common number of planes available inside every parent ball. Setting
$c_*:=1/256$, we define
\[
 H_j^{\rm pl}:=\frac{c_* r_{j-1}}{B_j h_{j-1}},\qquad
 \log H_j^{\rm pl}=\tfrac12\mathfrak{q}_j-\mathfrak{q}_{j-1}
  -10C_0\sigma_{j-1}-\log B_j+\log(c_*/4).
\]
Since $B_j^{-1}\le|k_{0,u}|\le2B_j$, every parent satisfies
$H_j^{\rm pl}\Delta_u\le2\pi c_*r_{j-1}<r_{j-1}/32$. By
Lemma~\ref{lem:F3-F4} and the bound $p_{j-1}\ge400^3$, we may ensure
that $\log H_j^{\rm pl}\ge\mathfrak{q}_j/3$ at every generation.
Moreover, for each fixed construction we have
$\log H_j^{\rm pl}/\mathfrak{q}_j\to\frac12$ as $j\to\infty$, which
accounts for the additional exponent $\frac12$ noted above.

Let $\mathfrak b_j$ denote the common branching number (children per
parent) at generation $j$, and let $a_j^{\rm mesh}$ denote the spacing
of the in-plane square grid. In every construction below we have
$N_j=\prod_{i=1}^j\mathfrak b_i$ and
$a_j^{\rm mesh}\ge12\rho_j$; every parent receives the same number of
children even when parent phase periods differ. For comparison, a
centered square of side $r_{j-1}/4$ at spacing $16\rho_j$ accommodates
$\asymp(r_{j-1}/\rho_j)^2$ sites, giving the single-plane capacity
\begin{equation}\label{eq:single-plane-cap}
 \log N_j^{\rm plane}
 =2(\mathfrak{q}_j-\mathfrak{q}_0)+20C_0(\sigma_j-\sigma_0)+O(j).
\end{equation}

\paragraph{One plane per parent ($0\le D\le2$).}
For $0\le D<2$ we define $g(R):=DR$. At $D=2$ we define
$g(R):=2R-R/\log R$, whose deficit is sublinear in $R$ and therefore
does not change the dimension. We set
\[
 \mathfrak b_j:=\left\lfloor
    \exp\big(g(\mathfrak{q}_j)-g(\mathfrak{q}_{j-1})\big)\right\rfloor .
\]
When $D=0$, we take the parent center itself as the unique child. When
$D>0$, we choose $\mathfrak b_j$ points inside a centered square grid
of $\lceil\sqrt{\mathfrak b_j}\rceil$ rows and columns on the central
peak plane, with mesh spacing
$a_j^{\rm mesh}:=r_{j-1}/(8\lceil\sqrt{\mathfrak b_j}\rceil)$. Because
$0\le g'\le2$ on the relevant scales, we have
\[
 \frac{\sqrt{\mathfrak b_j}\,\rho_j}{r_{j-1}}
 \le 4\exp\big(-10C_0(\sigma_j-\sigma_{j-1})\big),
\]
which guarantees the separation bound $a_j^{\rm mesh}\ge12\rho_j$ from
the very first step. For any fixed $D>0$, the increments
$g(\mathfrak{q}_j)-g(\mathfrak{q}_{j-1})$ are eventually bounded below
by a positive multiple of $\mathfrak{q}_j$, so the logarithmic losses
from taking integer parts are summable. Consequently, we obtain
$\log N_j=g(\mathfrak{q}_j)-g(\mathfrak{q}_0)+O(1)$, with the upper
bound $\log N_j\le g(\mathfrak{q}_j)-g(\mathfrak{q}_0)$ valid for all
$j\ge0$.

\paragraph{Multiple parallel peak planes ($2<D\le 5/2$).}
For $2<D\le3$, we set $\theta_D:=2(\min(D,5/2)-2)$ and
$m_j^\parallel:=\lfloor(H_j^{\rm pl})^{\theta_D}\rfloor$, which lies in
$[1,H_j^{\rm pl}]$ once $Q_{-1}$ is sufficiently large. Define the target inter-plane spacing
$d_j^\parallel:=r_{j-1}/m_j^\parallel$. Inside each parent $u\in V_{j-1}$,
we select the peak planes carrying integer phase indices
\[
 \left\lfloor\frac{d_j^\parallel}{8\Delta_u}\right\rfloor q,
 \qquad
 q=-\lfloor m_j^\parallel/2\rfloor,\ldots,
   \lceil m_j^\parallel/2\rceil-1,
\]
where $q=0$ corresponds to the central peak plane. Since
$d_j^\parallel/(8\Delta_u)\ge4$, consecutive selected planes have
actual separation in $[d_j^\parallel/16,d_j^\parallel/8]$, and the
outermost selected plane lies within distance $r_{j-1}/16$ of
$\alpha_u$. On each selected plane we place an identical square grid of
side at most $r_{j-1}/4$, centered at the normal projection of
$\alpha_u$, with mesh spacing $a_j^{\rm mesh}:=16\rho_j$ and
$P_j^{\rm side}:=\lfloor r_{j-1}/(64\rho_j)\rfloor$ sites per side. For
$D\le5/2$ this completes the child placement, and we set $n_j:=1$. The
inter-plane separation is amply larger than $12\rho_j$ because
$d_j^\parallel\ge B_jh_{j-1}/c_*\gg\rho_j$.

\paragraph{Offset layers inside a peak band ($5/2<D\le3$).}
Sites restricted to exact peak planes cannot exceed dimension $5/2$:
each parent admits at most $C(1+B_jr/h_{j-1})(1+r/\rho_j)^2$ separated
points on exact planes (where $r=r_{j-1}$), whose logarithm is at most
$(5/2+o(1))\mathfrak{q}_j$, while the parent count contributes only
$O(A_{j-1}^{\rm rad})=o(\mathfrak{q}_j)$ by disjointness. However, the
phase condition~\eqref{eq:flat-sep} permits a small phase offset around
each peak plane, allowing multiple parallel layers inside each peak
band.

Accordingly, for $5/2<D\le3$ we write $\nu:=D-5/2\in(0,1/2]$, set
$m:=m_j^\parallel=\lfloor H_j^{\rm pl}\rfloor$ and
$d:=d_j^\parallel=r/m$, and around each main peak plane we place $n_j$
parallel copies of the in-plane grid at normal offsets
$q'b_j^{\rm lay}$ ($-\lfloor n_j/2\rfloor\le q'<\lceil n_j/2\rceil$,
$q'\in\Z$), where
\begin{equation}\label{eq:band-layers}
 w_j:=\frac{h_{j-1}M_{j-1}^{-110}}{8B_j},\qquad
 n_j:=\left\lfloor\exp\!\big(\nu(1-1/p_j)\mathfrak{q}_j\big)\right\rfloor,
 \qquad b_j^{\rm lay}:=\frac{w_j}{n_j}.
\end{equation}
The zero-offset layer $q'=0$ appears exactly once in each band. Notice
that the exponent of $n_j$ deliberately leaves a deficit
$\nu\mathfrak{q}_j/p_j$, where $p_j$ is fixed by the global schedule
before the generation-$j$ centers are chosen.

\begin{lemma}[Admissibility of the layers]\label{lem:bands}
For $Q_{-1}$ sufficiently large and every generation $j\ge1$, the
single-plane, multi-plane, and layered child grids constructed above
satisfy the radius bound~\eqref{eq:plateau-radius} and the separation
condition~\eqref{eq:flat-sep}. Moreover, in the layered regime
$5/2<D\le3$, the spatial scales satisfy
\[
 16\rho_j\ll b_j^{\rm lay}\le w_j\ll d_j^\parallel\ll r_{j-1},
\]
where each ratio denoted by $\ll$ tends to zero as $j\to\infty$ for
fixed $Q_{-1}$ and uniformly in $j\ge1$ as $Q_{-1}\to\infty$.
\end{lemma}

\begin{proof}
The single-plane placement was already verified above, so we treat the
multi-plane and layered grids. We check in four steps the phase
condition, the ordering of scales, the pairwise separation, and the
plateau containment.

\emph{Step 1 (Phase condition).}
In the layered regime, the maximal normal offset from a main peak plane
is at most $w_j/2$. Since $|k_{0,u}|\le2B_j$, the definition of $w_j$
in \eqref{eq:band-layers} implies that the phase distance of every site
to a peak plane is at most
$(w_j/2)|k_{0,u}|/h_{j-1}\le M_{j-1}^{-110}/8$, which is strictly below
the tolerance $\frac12 M_{j-1}^{-110}$ required by~\eqref{eq:flat-sep}.

\emph{Step 2 (Ordering of scales).}
The critical ratio is $b_j^{\rm lay}/(16\rho_j)$. Substituting
\eqref{eq:band-layers}, $\sigma_j=400\sigma_{j-1}$, and
$\log B_j\le4\sigma_{j-1}$, we obtain
\begin{equation}\label{eq:layer-margin}
\begin{split}
 \log\frac{b_j^{\rm lay}}{16\rho_j}
 &\ge \left(\tfrac12-\nu+\frac{\nu}{p_j}\right)\mathfrak{q}_j
      +320\sigma_j-110\sigma_{j-1}-\log B_j-\log128\\
 &\ge\frac{\mathfrak{q}_j}{2p_j}+300\sigma_j.
\end{split}
\end{equation}
At $D=3$ (that is, $\nu=\frac12$), the first term on the second line
comes entirely from the logarithmic deficit in~\eqref{eq:band-layers}.
Hence $16\rho_j\ll b_j^{\rm lay}$. Next, $b_j^{\rm lay}\le w_j$ holds
immediately since $n_j\ge1$; moreover, $d_j^\parallel\ge B_jh_{j-1}/c_*$
implies $w_j/d_j^\parallel\ll1$, and $d_j^\parallel/r_{j-1}=1/m_j^\parallel\ll1$.

\emph{Step 3 (Pairwise separation).}
Distinct peak bands are separated by at least $d_j^\parallel/32$;
within a single band, distinct layers are separated by $b_j^{\rm lay}$
whenever $n_j\ge2$; and within a single layer, distinct grid sites are
separated by $16\rho_j$. By Step~2, all three distances are at least
$12\rho_j$, establishing the first condition in~\eqref{eq:flat-sep}.

\emph{Step 4 (Containment inside parent balls).}
For every site in a multi-plane or layered grid, the total normal
displacement from $\alpha_u$ is at most $r_{j-1}/8$ and the tangential
displacement is at most $\sqrt2\,r_{j-1}/8$. Hence every child center
lies inside $B_{r_{j-1}}(\alpha_u)$, verifying~\eqref{eq:plateau-radius}.
Children of distinct parents are already separated at scale $\rho_{j-1}$
by the inductive separation of $V_{j-1}$, and by Lemma~\ref{lem:peak-lock}
every closed child ball $\overline B_{5\rho_j}(\alpha_w)$ is contained
in the parent peak set $\mathcal P_{j-1,u}$.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=stealth]
\definecolor{ssblue}{HTML}{3B6998}
\definecolor{stealthred}{HTML}{A4243B}
\definecolor{eulerianochre}{HTML}{C67B1F}

\begin{scope}[shift={(0,0)}]
  \draw[black!30, rounded corners=1.5pt, line width=0.5pt] (0,0) rectangle (3.65,3.25);
  \node[font=\footnotesize, text=black!85] at (1.825,2.92) {(a) $0\le D\le 2$};

  \fill[ssblue!14, draw=ssblue!70, line width=0.55pt]
    (0.42,1.15) -- (2.82,1.15) -- (3.24,1.98) -- (0.84,1.98) -- cycle;
  \foreach \i in {0,1,2,3}{
    \foreach \j in {0,1,2}{
      \fill[ssblue] ({0.80 + 0.56*\i + 0.12*\j}, {1.32 + 0.22*\j}) circle (1.55pt);
    }
  }
  \draw[black!75, <->, line width=0.5pt] (0.80,1.02) -- (1.36,1.02);
  \node[below, font=\scriptsize, text=black!80] at (1.08,1.00) {$a_j^{\rm mesh}$};

  \node[font=\scriptsize, text=ssblue!95!black] at (1.825,0.34) {single peak plane};
\end{scope}

\begin{scope}[shift={(4.10,0)}]
  \draw[black!30, rounded corners=1.5pt, line width=0.5pt] (0,0) rectangle (3.65,3.25);
  \node[font=\footnotesize, text=black!85] at (1.825,2.92) {(b) $2 < D\le 5/2$};

  \foreach \z in {0.0, 0.44, 0.88, 1.32}{
    \fill[eulerianochre!14, draw=eulerianochre!75, line width=0.5pt]
      (0.38,0.82+\z) -- (2.68,0.82+\z) -- (3.08,1.28+\z) -- (0.78,1.28+\z) -- cycle;
    \foreach \i in {0,1,2,3}{
      \foreach \j in {0,1}{
        \fill[eulerianochre!90!black] ({0.76 + 0.54*\i + 0.14*\j}, {0.94+\z + 0.18*\j}) circle (1.25pt);
      }
    }
  }
  \draw[black!75, <->, line width=0.5pt] (3.20,1.28) -- (3.20,1.72);
  \node[right, font=\scriptsize, text=black!80, inner sep=1.5pt] at (3.22,1.50) {$d_j^\parallel$};

  \node[font=\scriptsize, text=eulerianochre!95!black] at (1.825,0.34) {$m_j^\parallel$ peak planes};
\end{scope}

\begin{scope}[shift={(8.20,0)}]
  \draw[black!30, rounded corners=1.5pt, line width=0.5pt] (0,0) rectangle (3.65,3.25);
  \node[font=\footnotesize, text=black!85] at (1.825,2.92) {(c) $5/2 < D\le 3$};

  \foreach \z in {0.0, 0.96}{
    \fill[stealthred!9, draw=stealthred!55, line width=0.45pt]
      (0.38,0.78+\z) -- (2.66,0.78+\z) -- (3.06,1.20+\z) -- (0.78,1.20+\z) -- cycle;
    \fill[stealthred!17, draw=stealthred!75, line width=0.5pt]
      (0.38,1.16+\z) -- (2.66,1.16+\z) -- (3.06,1.58+\z) -- (0.78,1.58+\z) -- cycle;
    \draw[stealthred!55, line width=0.4pt] (0.38,0.78+\z) -- (0.38,1.16+\z);
    \draw[stealthred!55, line width=0.4pt] (2.66,0.78+\z) -- (2.66,1.16+\z);
    \draw[stealthred!55, line width=0.4pt] (3.06,1.20+\z) -- (3.06,1.58+\z);
    \foreach \dz in {0.0, 0.13, 0.26}{
      \foreach \i in {0,1,2,3}{
        \fill[stealthred] ({0.82 + 0.50*\i + 0.16*\dz}, {0.96+\z+\dz}) circle (1.2pt);
      }
    }
  }
  \draw[black!75, <->, line width=0.5pt] (3.18,1.20) -- (3.18,1.58);
  \node[right, font=\scriptsize, text=black!80, inner sep=1.5pt] at (3.20,1.39) {$w_j$};
  \draw[stealthred!90!black, <->, line width=0.45pt] (3.18,2.16) -- (3.18,2.34);
  \node[right, font=\tiny, text=stealthred!90!black, inner sep=1.5pt] at (3.20,2.25) {$b_j^{\rm lay}$};

  \node[font=\scriptsize, text=stealthred!95!black] at (1.825,0.34) {$n_j$ layers per band};
\end{scope}
\end{tikzpicture}
\caption{Three geometric packing regimes inside a parent plateau
$B_{r_{j-1}}(\alpha_u)$ (Lemma~\ref{lem:bands}, scales compressed).
\textup{(a)}~A single peak plane reaches $0\le D\le2$.
\textup{(b)}~Stacking $m_j^\parallel$ parallel peak planes at spacing
$d_j^\parallel$ adds up to $1/2$.
\textup{(c)}~Placing $n_j$ offset layers at spacing $b_j^{\rm lay}$
inside each band of width $w_j$ supplies the final $1/2$, while the
deficit in \eqref{eq:band-layers} forces zero volume even at $D=3$.}
\label{fig:packing-regimes}
\end{figure}

At every generation all parents share the same positive branching
number $\mathfrak b_j$, even when their phase periods differ. We
construct the tree and the approximating fields alternately using
Proposition~\ref{prop:tree-sync}: in particular, $U_{j-1}$ and its
phases $\phi_{0,u}$ are fixed before the generation-$j$ centers are
selected. Because the new balls $\overline B_{5\rho_j}(\alpha_w)$ are
pairwise disjoint, the local profile estimates in~\eqref{eq:orders}
take a maximum over nodes, the global mean stress
in~\eqref{eq:global-stress} is inverted once on $\T^3$, and frequency
truncation acts on the entire increment; none of these steps multiplies
the error by $n_j$ or $N_j$. Every subsequent reference to $U_j$ denotes
the approximation with all layers present.

\paragraph{Counting the packets.}
For $D>2$ we have
$\mathfrak b_j=m_j^\parallel n_j(P_j^{\rm side})^2$ exactly. Since
$\rho_{j-1}/(512\rho_j)\le P_j^{\rm side}\le\rho_{j-1}/(256\rho_j)$,
this gives
\begin{equation}\label{eq:multi-plane-cap}
 \log N_j
 =2(A_j^{\rm rad}-A_0^{\rm rad})
   +\sum_{i=1}^j\log(m_i^\parallel n_i)+O(j).
\end{equation}
Moreover $\log m_j^\parallel/\mathfrak{q}_j\to\theta_D/2$
and $\log n_j/\mathfrak{q}_j\to(D-5/2)_+$ because $p_j\to\infty$; each
integer part shifts the logarithm by at most $\log2$, and earlier
generations contribute $O(\mathfrak{q}_{j-1})=o(\mathfrak{q}_j)$ to
the sum in~\eqref{eq:multi-plane-cap} since $p_{j-1}\to\infty$. Thus
the limiting exponent for $D>2$ is $2+\theta_D/2+(D-5/2)_+=D$. Hence
$\log N_j/A_j^{\rm rad}\to D$ for every placement.

\paragraph{Total volume of the packets.}
All fixed-time integral bounds depend on the total spatial volume
occupied by the packets of generation $j$, which is comparable to
$N_j\rho_j^3$. When $D<3$ this volume decays as a positive power of
$\rho_j$; at $D=3$ it decays more slowly than any power of $\rho_j$ yet
still overwhelms every power of $M_j$. The following lemma gives a
unified estimate covering all placements.

\begin{lemma}[Volume on the full tree]\label{lem:volume}
Define the total packet volume proxy $V_j^{\rm vol}:=N_j\rho_j^3$ and
the decay exponent $\mathfrak l_j:=\mathfrak{q}_j/(2p_j)=Q_j/(2p_j^2)$.
For $Q_{-1}$ sufficiently large and every placement constructed in this
subsection, every generation $j\ge0$ satisfies
\begin{equation}\label{eq:slice-volume}
 V_j^{\rm vol}\le e^{-\mathfrak l_j},\qquad
 \frac{\mathfrak l_{j+1}}{\mathfrak l_j}\ge\frac{p_0}{2}.
\end{equation}
Moreover, for every fixed $\gamma>0$, the ratio
$\sigma_j^\gamma/\mathfrak l_j$ tends to zero both as $j\to\infty$ for
fixed $Q_{-1}$ and uniformly in $j\ge0$ as $Q_{-1}\to\infty$. At $D=3$,
we have the exact asymptotic $-\log V_j^{\rm vol}\sim\mathfrak l_j$ as
$j\to\infty$ for fixed $Q_{-1}$.
\end{lemma}

\begin{proof}
At the root generation, $V_0^{\rm vol}=\rho_0^3\le e^{-\mathfrak l_0}$
for large $Q_{-1}$. We establish the first inequality
in~\eqref{eq:slice-volume} for the layered and the unlayered placements, then verify
the growth and comparison bounds for $\mathfrak l_j$, and finally derive
the $D=3$ asymptotic.

\emph{Step 1 (Layered regime $5/2<D\le3$).}
Prior to taking integer parts, the ratio $V_j^{\rm vol}/V_{j-1}^{\rm vol}$
equals
\[
 \frac{c_*\rho_{j-1}}{4B_j h_{j-1}}\,
 e^{\nu(1-1/p_j)\mathfrak{q}_j}
 \left(\frac{\rho_{j-1}}{256\rho_j}\right)^2
 \left(\frac{\rho_j}{\rho_{j-1}}\right)^3.
\]
All powers of $\rho_{j-1}$ cancel identically, and each of the four
integer parts costs at most a factor of $2$. Setting
$c_2:=c_*/(4\cdot256^2)$ and $\Gamma_j:=3-D+\nu/p_j$, we obtain for
every $j\ge1$
\begin{equation}\label{eq:volume-ratio}
 \frac{c_2}{16B_j}\,e^{-\Gamma_j\mathfrak{q}_j-320\sigma_j}
 \le\frac{V_j^{\rm vol}}{V_{j-1}^{\rm vol}}
 \le\frac{c_2}{B_j}\,e^{-\Gamma_j\mathfrak{q}_j-320\sigma_j}.
\end{equation}
Because $\Gamma_j-1/(2p_j)=(1/2-\nu)(1-1/p_j)\ge0$, the upper bound
in~\eqref{eq:volume-ratio} implies $V_j^{\rm vol}\le e^{-\mathfrak l_j}$
by induction. At $D=3$ (where $\nu=\frac12$), this difference vanishes
identically, so the decay factor $e^{-\mathfrak l_j}$ arises entirely
from the logarithmic deficit in~\eqref{eq:band-layers}.

\emph{Step 2 (Unlayered placements $D\le5/2$).}
For $0\le D\le2$, the one-plane bound gives
$\log N_j\le g(\mathfrak{q}_j)\le D\mathfrak{q}_j$. For $2<D\le5/2$, the
formula for $H_i^{\rm pl}$ yields
$\sum_{i=1}^j\log m_i^\parallel\le\theta_D\sum_{i=1}^j(\mathfrak{q}_i/2-\mathfrak{q}_{i-1})\le(D-2)\mathfrak{q}_j$,
which we insert into~\eqref{eq:multi-plane-cap}. In both cases
\[
 \log V_j^{\rm vol}\le -(3-D)\mathfrak{q}_j
  -320\sigma_j+O(j)\le-\frac{\mathfrak{q}_j}{4},
\]
where $\mathfrak{q}_j\ge p_0^j Q_{-1}$ allows the lower-order terms to
be absorbed.

\emph{Step 3 (Properties of $\mathfrak l_j$ and the $D=3$ asymptotic).}
From the definition of $\mathfrak l_j$, we have
$\mathfrak l_{j+1}/\mathfrak l_j=p_j^2/p_{j+1}\ge p_j/2\ge p_0/2$,
proving the second inequality in~\eqref{eq:slice-volume}. Rewriting
\[
 \frac{\sigma_j^\gamma}{\mathfrak l_j}
 =\frac{2p_j}{\sqrt{\mathfrak{q}_j}}
  \left(\frac{\sigma_j^{2\gamma}}{\mathfrak{q}_j}\right)^{1/2}
\]
and invoking $p_j\le p_0+j$ together with~\eqref{eq:F4} gives both
stated limits for $\sigma_j^\gamma/\mathfrak l_j$. Finally, at $D=3$ we
have $\Gamma_j\mathfrak{q}_j=\mathfrak l_j$, so summing the logarithms
in~\eqref{eq:volume-ratio} yields
\[
 -\log V_j^{\rm vol}
 =3A_0^{\rm rad}+\sum_{i=1}^j
  \big(\mathfrak l_i+320\sigma_i+\log B_i+O(1)\big).
\]
For fixed $Q_{-1}$, the earlier terms contribute
$O(\mathfrak l_{j-1})=o(\mathfrak l_j)$, while
$\sum_{i=1}^j(320\sigma_i+\log B_i+O(1))=O(\sigma_j)=o(\mathfrak l_j)$.
Thus $-\log V_j^{\rm vol}\sim\mathfrak l_j$ as $j\to\infty$.
\end{proof}

In particular, at $D=3$ the logarithmic volume loss
$-\log V_j^{\rm vol}$ diverges while its ratio to $A_j^{\rm rad}$ tends
to zero, allowing the limiting label set to have full Hausdorff
dimension $3$ and zero three-dimensional volume simultaneously.

\subsection{Intermediate scales and the terminal homeomorphism}

\begin{lemma}[Dimension and modulus of continuity]\label{lem:frostman-bimod}
Define the compact Lagrangian singular set
\[
 \Sigma_{\rm lag}:=\bigcap_{j\ge0}\bigcup_{u\in V_j}
 \overline B_{\rho_j}(\alpha_u),
\]
and let $\mu$ denote the uniform branching probability measure on
$\Sigma_{\rm lag}$. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item For every $0<s<D$, there exists a constant $C_s>0$ (depending on
$s$ and the construction) such that $\mu(B_R(x))\le C_s R^s$ for all
$x\in\T^3$ and all $R>0$.
\item The flow maps $X_j$ converge uniformly on $[0,T_*]\times\T^3$ to
a continuous flow $X$ whose terminal map $X(T_*,\cdot)$ is a
volume-preserving homeomorphism of $\T^3$ satisfying the
$\varepsilon$-bi-modulus~\eqref{eq:eps-bimodulus}.
\item Both $\Sigma_{\rm lag}$ and
$\Sigma_{\rm phys}:=X(T_*,\Sigma_{\rm lag})$ have Hausdorff dimension
$D$ and zero three-dimensional Lebesgue measure.
\end{enumerate}
\end{lemma}

\begin{proof}
We proceed in four steps: establishing the topological structure and
upper dimension bound for $\Sigma_{\rm lag}$, proving the Frostman
measure bound~\textup{(i)} across all intermediate scales $R$, passing
to the terminal flow $X(T_*,\cdot)$, and deriving its modulus of
continuity~\eqref{eq:eps-bimodulus} to conclude~\textup{(iii)}.

\emph{Step 1 (Topology, zero volume, and upper dimension bound).}
By strict nesting and vanishing diameters $\rho_j\to0$, each infinite
path through the tree determines a unique point of $\Sigma_{\rm lag}$,
and the uniform product measure $\mu$ on paths assigns mass $1/N_j$ to
each generation-$j$ ball $\overline B_{\rho_j}(\alpha_u)$. When $D>0$,
every sufficiently late generation branches and distinct paths are
separated by disjoint closed balls at their first split, so
$\Sigma_{\rm lag}$ is compact, perfect, and totally disconnected (a
Cantor set); when $D=0$, the set reduces to the single root point $z$.
Covering $\Sigma_{\rm lag}$ by the generation-$j$ balls and using
$\log N_j/A_j^{\rm rad}\to D$ gives $\dimH\Sigma_{\rm lag}\le D$, and the same covers have total
volume at most $C V_j^{\rm vol}\to0$ by~\eqref{eq:slice-volume},
including at $D=3$.

\emph{Step 2 (Frostman bound across intermediate scales).}
Fix $0<s<D$. Because the logarithmic count ratios obey
$\lim_{j\to\infty}\log N_j/A_j^{\rm rad}=D>s$,
there exists $C_s>0$ (depending on $s$ and the fixed construction) such
that
\begin{equation}\label{eq:mass-scale}
 N_j^{-1}\le C_s\rho_j^s\qquad(j\ge0),
\end{equation}
which gives the Frostman bound at the construction radii $\rho_j$. To
treat intermediate radii $R>0$, after at most doubling $R$ we may
assume $x\in\Sigma_{\rm lag}$ and fix $j\ge1$ such that
$r_j<R\le r_{j-1}$. Abbreviate $a:=a_j^{\rm mesh}$ and $r:=r_{j-1}$. By
the inductive separation at level $j-1$, the ball $B_R(x)$ intersects
descendants of a single parent $u\in V_{j-1}$.

Suppose first that $R<a$. Because $a\ge12\rho_j$ and any inter-plane or
inter-layer spacing is at least $a$, the ball $B_R(x)$ meets $O(1)$
generation-$j$ child balls. Combining this count with
\eqref{eq:mass-scale} and $\rho_j<4R$ yields $\mu(B_R(x))\le C_s R^s$.

Suppose next that $a\le R\le r$. We unify all placements by setting
$m:=m_j^\parallel$, $n:=n_j$, and $d:=r/m$ (with $m:=1$ on a single
plane); for $5/2<D\le3$ we set $w:=w_j$, whereas on unlayered levels we
set $n:=1$ and $w:=a$. Putting $b:=w/n$, we have
\[
 a\le b\le w\le d\le r,\qquad \mathfrak b_j\ge c\,mn(r/a)^2,
\]
where the lower bound on $\mathfrak b_j$ for a single plane follows
from $r/a=8\lceil\sqrt{\mathfrak b_j}\rceil\le16\sqrt{\mathfrak b_j}$.
Projecting onto the common normal of the parent's grids, the enlarged
ball $B_{R+\rho_j}(x)$ intersects at most $C\min(m,1+R/d)$ peak bands
by band separation, and within each band at most $C\min(n,1+R/b)$
layers. Counting in-plane grid sites on each layer yields
\begin{equation}\label{eq:band-count}
 \mu(B_R(x))\le\frac{C}{N_j}\left(\frac{R}{a}\right)^2
  \min(n,1+R/b)\min(m,1+R/d)
 \qquad(a\le R\le r).
\end{equation}
Up to an absolute constant factor, the product of the two minima is
majorized piecewise on the four subintervals by
\[
 \begin{array}{c|cccc}
 R &[a,b]&[b,w]&[w,d]&[d,r]\\ \hline
 \text{majorant factor}&1&R/b&n&nR/d\\
 \text{exponent of }R\text{ after dividing by }R^s&2-s&3-s&2-s&3-s.
 \end{array}
\]
These four majorants match at adjacent endpoints (degenerate intervals
collapsing to a point). After dividing by $R^s$, the majorant is
monotone on each subinterval and strictly increasing on $[b,w]$ and
$[d,r]$ since $3-s>0$. Consequently, its maximum on $[a,r]$ is attained
at $R\in\{a,w,r\}$. At $R=a$ the bound follows from
\eqref{eq:mass-scale}, and at $R=r$ the ratio is at most
$C N_{j-1}^{-1}r^{-s}\le C_s$ by the lower bound on $\mathfrak b_j$ and
\eqref{eq:mass-scale} at level $j-1$. This completes the bound whenever
$w=a$.

When $D>5/2$, it remains to check $R=w$. Substituting $R=w$ into the
majorant and using $\mathfrak b_j\ge c\,mn(r/a)^2$ gives
\[
 \frac{\mu(B_w(x))}{w^s}
 \le C N_{j-1}^{-1}r^{-3}d\,w^{2-s}
 \le C r^{-3}\left(\frac{d}{w}\right)w^{3-s}.
\]
Since $m\ge H_j^{\rm pl}/2$, we have
$d/w\le C B_j^2 M_{j-1}^{110}$, while $w\le e^{-\mathfrak{q}_j/2}$ and
$3\log(1/r)+2\log B_j+110\sigma_{j-1}=o(\mathfrak{q}_j)$ at fixed
initial scale. Thus the right-hand side is bounded by
$\exp(-(3-s)\mathfrak{q}_j/2+o(\mathfrak{q}_j))$, which is uniformly
bounded because $s<3$. Enlarging $C_s$ to cover large radii and
finitely many initial generations establishes~\textup{(i)}. Summing
over any cover yields $\dimH\Sigma_{\rm lag}\ge s$ for every $0<s<D$,
hence $\dimH\Sigma_{\rm lag}=D$. (At $D=3$ the strict inequality $s<3$
is necessary, since $s=3$ would force $1\le C N_j\rho_j^3$,
contradicting~\eqref{eq:slice-volume}.)

\emph{Step 3 (Convergence to the terminal flow $X(T_*,\cdot)$).}
To compare consecutive flows, we define $Z_i:=X_{i-1}^{-1}\circ X_i$ at
time $t\in[0,T_*]$. Differentiating gives
$\partial_t Z_i=F_{i-1}(t,Z_i)^{-1}\Delta U_i(t,X_i)$. Applying the
increment bound~\eqref{eq:G4-branch} and composing with $X_{i-1}$, we
obtain uniformly on $[0,T_*]$
\begin{equation}\label{eq:flow-tail}
 \|X_i-X_{i-1}\|_\infty
 \le C M_{i-1}^8 L_i^{-0.49}\le C L_i^{-0.48},
 \qquad
 \|X-X_{i-1}\|_\infty\le C L_i^{-0.48}.
\end{equation}
The first estimate is summable in $i$, yielding the uniform limit $X$
and the tail estimate in~\eqref{eq:flow-tail}. Because
$\|X_i^{-1}-X_{i-1}^{-1}\|_\infty\le M_{i-1}^4\|X_i-X_{i-1}\|_\infty$
is also summable, the inverses converge uniformly as well, producing
mutually inverse continuous maps at every $t\in[0,T_*]$. For every
continuous function $f$ on $\T^3$,
$\int_{\T^3}f\circ X(T_*)=\lim_{j\to\infty}\int_{\T^3}f\circ X_j(T_*)=\int_{\T^3}f$,
so $X(T_*,\cdot)$ is volume-preserving. By injectivity and compactness,
$|\Sigma_{\rm phys}|=|X(T_*)^{-1}(\Sigma_{\rm phys})|=|\Sigma_{\rm lag}|=0$.

\emph{Step 4 (Modulus of continuity and dimension preservation).}
We balance the Lipschitz constant $M_{j-1}^4$ of $X_{j-1}$ against the
tail displacement $C L_j^{-0.48}$ in~\eqref{eq:flow-tail}. For any two
distinct labels at sufficiently small distance $r'>0$, choose the
unique generation $j$ satisfying $L_j^{-0.47}\le r'<L_{j-1}^{-0.47}$.
Then $L_j^{-0.48}=o(M_{j-1}^{-4}r')$, so combining the bilateral
Lipschitz bounds for $X_{j-1}$ with~\eqref{eq:flow-tail} places the
terminal separation $|X(T_*,x)-X(T_*,y)|$ between
$e^{-5\sigma_{j-1}}r'$ and $e^{5\sigma_{j-1}}r'$. By
Lemma~\ref{lem:F3-F4}, we have
$\sigma_{j-1}=o((\log(1/r'))^\varepsilon)$ for every $\varepsilon>0$,
which proves~\eqref{eq:eps-bimodulus}. Taking any $0<\varepsilon<1$
shows that both $X(T_*,\cdot)$ and its inverse are H\"older continuous
of every order strictly below $1$, which preserves Hausdorff dimension
and proves $\dimH\Sigma_{\rm phys}=\dimH\Sigma_{\rm lag}=D$.
\end{proof}

\subsection{Limiting solution and vorticity blowup}

We now pass to the limit $j\to\infty$ in the approximate fields $U_j$
to obtain a smooth Euler solution $u$ on $[0,T_*)$, verify its
continuous extension to $T_*$ in every $W^{1,p}$ ($1\le p<\infty$), and
prove that $\|\omega(t)\|_\infty\to\infty$ as $t\uparrow T_*$.

\paragraph{Smooth convergence on $[0,T_*)$.}
Fix the background field and the initial scale $Q_{-1}$. For any
$T'<T_*$ and any integer $m\ge0$, all sufficiently large generations
$j$ satisfy $T'\le s_{j-1}$ and $p_j\ge m+8$. By~\eqref{eq:early}, the
tail of the series $\sum_{j\ge0}\Delta U_j$ converges absolutely in
$C([0,T'];C^m)$, defining a smooth limit $u$ on $[0,T_*)\times\T^3$ with
smooth initial datum $u_0:=U_{-1}(0)+\sum_{j\ge0}\Delta U_j(0)$.
Because $U_j$ is supported in Fourier frequencies $|\xi|\le L_j$, the
Euler residual $R_j=\partial_t U_j+\PP(U_j\cdot\nabla U_j)$ has Fourier
support in $|\xi|\le 2L_j$; hence~\eqref{eq:step-output} yields
\[
 \sup_{0\le t\le T'}\|R_j(t)\|_{H^m}
 \le C_m L_j^m\sup_{0\le t\le T'}\|R_j(t)\|_\infty
 \le C_m L_j^{m-2p_{j+1}}\longrightarrow0
 \qquad(j\to\infty).
\]
Since spatial $C^{m+1}$ convergence implies convergence of
$U_j\cdot\nabla U_j$ in $C([0,T'];H^m)$ and the Leray projector $\PP$
is bounded on $H^m$, passing to the limit in the time-integrated
equation gives $\partial_t u=-\PP(u\cdot\nabla u)$ on $[0,T_*)$. We
recover the zero-mean pressure $P$ from $-\Delta P=\tr((\nabla u)^2)$;
differentiating both equations in time shows that $u$ and $P$ are
smooth in all space-time variables. Uniqueness follows from the
standard $L^2$ energy estimate for smooth Euler solutions, and passing
to the limit in the flow integral equation identifies $X$ as the
particle flow of $u$ on $[0,T_*)$.

\paragraph{Continuous $W^{1,p}$ extension to $T_*$.}
Although the gradients $\nabla\Delta U_j$ do not converge uniformly up
to $T_*$, they are large only on sets of rapidly shrinking volume. At
each fixed instant $t\in[0,T_*]$, volume preservation bounds the
measure of the active support in~\eqref{eq:G4-branch} by
$C N_j\rho_j^3=C V_j^{\rm vol}$. For every fixed $1\le p<\infty$,
Lemma~\ref{lem:volume} and~\eqref{eq:slice-volume} therefore yield
\[
 \sum_{j\ge0}\sup_{0\le t\le T_*}\|\nabla\Delta U_j(t)\|_p
 \le C\sum_{j\ge0}
       \big(\exp(\sigma_j-\mathfrak l_j/p)+L_j^{-1/3}\big)<\infty.
\]
Together with the summable uniform velocity bound
in~\eqref{eq:G4-branch}, this implies that $u$ extends continuously to
$[0,T_*]$ in $W^{1,p}$ for every $1\le p<\infty$ and uniformly in
space. We write $u_T:=u(T_*)$ and $\omega_T:=\curl u_T$ for the
terminal trace and its distributional curl.

\paragraph{Vorticity blowup as $t\uparrow T_*$.}
We first establish a uniform lower bound on the vorticity of $U_j$ on
the peak bands. Fix $w\in V_j$ and $\alpha\in\mathcal P_{j,w}$ (the
peak set of Lemma~\ref{lem:peak-lock}; in particular, every
$\alpha\in\Sigma_{\rm lag}$ belongs to $\mathcal P_{j,w}$ for its
level-$j$ ancestor $w$). On $[s_j,T_*]$, the logarithmic derivative
bound $C M_{j-1}^4$ and the duration bound $T_*-s_j\le M_j^{-1/4}$
ensure that $G_w(t)/M_j=1+o(1)$ uniformly. Because $a_w\perp k_w$, the
rank-one gradient $a_w(t)k_w(t)^T$ in~\eqref{eq:G3-branch} has curl of
exact magnitude $G_w(t)$. Consequently, uniformly in $w\in V_j$ and
$\alpha\in\mathcal P_{j,w}$,
\begin{equation}\label{eq:terminal-peak}
 |\curl U_j(t,X_j(t,\alpha))|\ge(1-o(1))M_j
 \qquad(s_j\le t\le T_*).
\end{equation}

To deduce blowup of the limiting vorticity $\omega=\curl u$, we must
account for all increments from generation $j+1$ onward. Increments
with $i\ge j+2$ are negligible on $[s_j,s_{j+1}]$ by~\eqref{eq:early};
to avoid generation $j+1$, we evaluate at a label missed by all
level-$(j+1)$ packets. Choose $\alpha$ at distance $3\rho_{j+1}$ from
some center $\alpha_v$ with $v\in V_{j+1}$, and let $w\in V_j$ be the
parent of $v$. By Lemma~\ref{lem:peak-lock}\textup{(i)} we have
$\alpha\in\mathcal P_{j,w}$, whereas by~\eqref{eq:flat-sep} the label
$\alpha$ lies outside $\overline B_{\rho_{j+1}}(\alpha_{v'})$ for every
$v'\in V_{j+1}$. For any $t\in[s_j,s_{j+1}]$ and $x:=X_j(t,\alpha)$,
the wave term of~\eqref{eq:gradient-expansion} for generation $j+1$
vanishes at $(t,x)$ while its remainder is at most $L_{j+1}^{-1/3}$;
for $i\ge j+2$ we have $t\le s_{i-1}$, so~\eqref{eq:early} bounds the
sum of all subsequent gradients by $O(L_{j+1}^{-3})$. Combining this
with~\eqref{eq:terminal-peak} gives $\omega(t,x)=\curl U_j(t,x)+o(1)$,
and therefore
\begin{equation}\label{eq:vorticity-floor}
 \|\omega(t)\|_\infty\ge(1-o(1))M_j
 \qquad(s_j\le t\le s_{j+1}).
\end{equation}
In particular, $\|\omega(t)\|_\infty\to\infty$ as $t\uparrow T_*$,
which rules out any global smooth continuation of $u$ past $T_*$.

The simple avoidance argument above does not control the vorticity
along the singular trajectories themselves. Section~\ref{sec:joint-blowup}
addresses those trajectories directly by summing all later gradients,
establishing joint space-time divergence at every
$x_*\in\Sigma_{\rm phys}$, essential unboundedness of $\omega_T$, Dini
directional regularity, and terminal nondifferentiability of $u_T$
(Theorem~\ref{thm:directional-regularity}).

\subsection{Local continuation away from the singular set}

\begin{lemma}[Smooth Euler continuation on a compact regular region]
\label{lem:local-continuation}
For every compact subset $K\subset\T^3\setminus\Sigma_{\rm phys}$,
there exist an open neighborhood of $K$ and a time $T'>T_*$ (both
possibly depending on $K$) such that the restriction of $u$ extends
smoothly across $T_*$ as a local solution of \eqref{eq:euler} on that
neighborhood up to time $T'$.
\end{lemma}

The proof proceeds in two stages and is presented in full in
Appendix~\ref{app:continuation}. First, because the active packet
supports shrink uniformly toward $\Sigma_{\rm phys}$, the solution
admits a smooth spatial limit away from $\Sigma_{\rm phys}$; an
induction on material derivatives $\mathcal{D}^i u$ combining global
$W^{1,q}$ divergence--curl estimates with interior elliptic regularity
then yields locally uniform limits of all mixed space-time derivatives
of $u$ and $P$ up to $T_*$. Second, cutting off $u$ and $P$ near
$\Sigma_{\rm phys}$, extending the truncated fields smoothly across
$T_*$, and solving a globally forced Euler system with prescribed
smooth divergence (both supported away from $K$) continues the unforced
solution smoothly across $T_*$ on a neighborhood of $K$.

\subsection{Physical rescaling and fixed-time stealth}\label{sec:rescaling}

We now return to the physical time variable of the prescribed target
field $v$ and compare our solution with $v$ on every fixed time slice.
For the chosen nondegenerate background, define
\[
 u^{\rm ph}(\lambda t,x):=\lambda^{-1}u(t,x),\qquad
 P^{\rm ph}(\lambda t,x):=\lambda^{-2}P(t,x),\qquad
 T^{\rm ph}:=\lambda T_*.
\]
This rescaling preserves \eqref{eq:euler} and the particle flow at
corresponding times, so all preceding conclusions carry over since
$0<\lambda<\infty$. For the fixed background, we have
$\lambda^{\pm1}\le C_v$ and $T^{\rm ph}\to0$ as $Q_{-1}\to\infty$. The
set $\Sigma_{\rm lag}$ shrinks to $z$, and the same holds for
$\Sigma_{\rm phys}$ by the uniform velocity bound.

Define the pointwise velocity-and-gradient deviation at physical time
$t\in[0,T^{\rm ph}]$ by
$H(t,x):=|u^{\rm ph}(t,x)-v(x)|+|\nabla(u^{\rm ph}(t,x)-v(x))|$.
Writing $L:=L_{-1}$ and
$E_j(t):=\bigcup_{w\in V_j}\cS_{j,w}(t)$, the initialization bound
\eqref{eq:G2} and the increment bound~\eqref{eq:G4-branch} yield for
every $t\in[0,T_*)$
\begin{equation}\label{eq:deviation-slice}
 H(\lambda t,x)\le\eta_L+C_v\sum_{j\ge0}M_j\mathbf1_{E_j(t)}(x),
 \qquad
 \eta_L:=C_v\!\left(T_*+\|\Pi_Lv-v\|_{C^1}
            +\sum_{j\ge0}L_j^{-1/3}\right)\longrightarrow0.
\end{equation}
Here $\eta_L$ collects the uniformly small global errors, while the sum
records the localized packet gradients. At the terminal time $t=T_*$,
the absolutely convergent $L^1$ gradient series established above
implies that~\eqref{eq:deviation-slice} continues to hold almost
everywhere.

To integrate~\eqref{eq:deviation-slice} against the Orlicz gauge
$\Psi_{b,\gamma}$ of~\eqref{eq:orlicz}, observe that at each fixed time
$t\in[0,T_*]$, the Borel--Cantelli lemma and~\eqref{eq:slice-volume}
ensure that the set $\limsup_{j\to\infty}E_j(t)$ has measure zero.
Partitioning the complement according to the largest index $j$ for
which $x\in E_j(t)$ (where the right-hand side
of~\eqref{eq:deviation-slice} is at most $\eta_L+2C_v M_j$, and at most
$\eta_L$ outside $\bigcup_{j\ge0}E_j(t)$), we obtain for every fixed
$b,\gamma>0$
\begin{equation}\label{eq:orlicz-slice}
 \sup_{0\le t\le T^{\rm ph}}
 \int_{\T^3}\Psi_{b,\gamma}\big(H(t,x)\big)\,dx
 \le\Psi_{b,\gamma}(\eta_L)+C_v\sum_{j\ge0}
       \exp\big(C_{v,b,\gamma}\sigma_j^\gamma-\mathfrak l_j\big)
 \longrightarrow0
\end{equation}
as $Q_{-1}\to\infty$. Indeed, by Lemma~\ref{lem:volume}, each summand
is eventually bounded by $\exp(-\mathfrak l_j/2)$ uniformly in
$j\ge0$, and $\mathfrak l_j\ge(p_0/2)^j Q_{-1}/(2p_0)$ forces the
entire series to vanish in the limit. The identical argument applies to
every power $H^p$ ($p>0$).

\subsection{A single sequence for all gauges}\label{sec:diagonal}

The estimates above hold for each fixed background as
$Q_{-1}\to\infty$. We now choose one sequence $u^{(n)}$ that
satisfies~\eqref{eq:fixed-time-stealth} for all gauges at once. Let $v$
be the prescribed field. We set $v_n:=v$ when $\nabla v(z)\ne0$, and
otherwise $v_n(x):=v(x)+n^{-1}e_2\sin(x_1-z_1)$ in standard coordinates,
so that $\|v_n-v\|_{C^1}=O(1/n)$.

For each $n\ge1$, once $v_n$ is fixed, we choose $Q_{-1}(n)\ge n$ so
large that the physical lifetime satisfies $T^{(n)}<1/n$ (and
$T^{(n)}<T^{(n-1)}/2$ for $n\ge2$), that $\Sigma_{\rm lag}^{(n)}$ lies in
$B_{1/n}(z)$, and that
$H_n:=|u^{(n)}-v_n|+|\nabla(u^{(n)}-v_n)|$ obeys
\[
 \sup_{0\le t\le T^{(n)}}\int_{\T^3}
 \big(H_n(t,x)+\Psi_{n,n}(2H_n(t,x))\big)\,dx<\frac{1}{n}.
\]
The last condition can be met by~\eqref{eq:orlicz-slice}, whose proof
applies equally to $2H_n$ and to powers of $H_n$.

Now fix any $b,\gamma>0$ and put $z':=\log(1+2H_n)$. On the set
$\{z'\ge1\}$ we have $b(z')^\gamma\le n(z')^n$ for all sufficiently
large $n$, so that $\Psi_{b,\gamma}(2H_n)\le\Psi_{n,n}(2H_n)$ there. On
$\{z'<1\}$ the function $\Psi_{b,\gamma}(2H_n)$ is bounded and tends to
zero in measure by the $L^1$ bound, uniformly in $t$. Hence its integral
tends to zero uniformly in $t$. Because $\|v_n-v\|_{C^1}=O(1/n)$ and
$\Psi_{b,\gamma}(a+d)\le\Psi_{b,\gamma}(2a)+\Psi_{b,\gamma}(2d)$ for all
$a,d\ge0$, we obtain~\eqref{eq:fixed-time-stealth} for every fixed gauge.
Together with the joint divergence of the vorticity and the essential
unboundedness of $\omega_T$, which are proved in
Section~\ref{sec:joint-blowup}, this completes the proof of
Theorem~\ref{thm:fractal-blowup}.

\section{Blowup, directions, and nondifferentiability}\label{sec:joint-blowup}

In this section we prove Theorem~\ref{thm:directional-regularity}
(together with the joint space-time vorticity divergence in
Theorem~\ref{thm:fractal-blowup}\textup{(i)}). Near a singular
trajectory, the velocity gradient is a sum of rank-one shear matrices,
one from each generation, which could in principle cancel. We show that
no cancellation occurs: the oriented amplitude--wavevector pairs of
successive generations differ by summable amounts
(Lemma~\ref{lem:frame-align}), and the profile weights are nonnegative
up to a summable error, trapping the full gradient inside a narrow cone
around a fixed rank-one matrix $a_*k_*^T$ throughout a space-time tube
(Proposition~\ref{prop:tube-cone}). From this cone estimate we deduce
Dini directional continuity together with the failure of every
positive-order uniform spatial H\"older bound
(Proposition~\ref{prop:dini-holder}), and finally the divergence of
terminal difference quotients of $u_T$
(Corollary~\ref{prop:terminal-nondiff}).

Throughout this section we fix a single solution constructed in
Section~\ref{sec:packing} and work in normalized time until the final
rescaling. For each node $w\in V_i$, let
$\mathcal E_w(t):=(\hat a_w(t),\hat k_w(t))$ denote its oriented
orthonormal pair, equipped with the distance equal to the sum of the
two Euclidean distances.

\subsection{Aligned frames and the singular cone}

Comparing frames solely at the clock instants $s_i$ would leave a gap
during the growth window of generation $i+1$. We therefore control the
frame drift across the entire interval on which a child wave carries
non-negligible amplitude.

\begin{lemma}[Frame alignment along tree paths]\label{lem:frame-align}
For each generation $i\ge0$, each parent $w\in V_i$, and each child
$v\in V_{i+1}$ of $w$, the oriented pairs satisfy the parent drift bound
\begin{equation}\label{eq:node-drift}
 \sup_{s_i\le t\le T_i}|\mathcal E_w(t)-\mathcal E_w(s_i)|
 \le C M_{i-1}^4 M_i^{-1/4}=C M_i^{-0.24},
\end{equation}
and, in the rescaled handover variable
$\tau=\sqrt{2b_w M_i}(t-s_i)\in[0,\tau_*]$ of
Appendix~\ref{app:handover} with $\kappa=\kappa_w$, the transfer bounds
\begin{equation}\label{eq:completed-turn}
 |\mathcal E_v(t)-\mathcal E_w(t)|\le C
 \begin{cases}
  \sqrt{\bar\kappa_i}+M_i^{-1/6},
       &\kappa^{-3/4}\le\tau<\tau_*,\\
  \bar\kappa_i/D_i^2+M_i^{-1/6}, &\tau=\tau_*,
 \end{cases}
\end{equation}
and the early-transfer amplitude bound
\begin{equation}\label{eq:early-turn}
 G_v(t)\le C M_{i+1}\exp(-c\bar\kappa_i^{-1/4})
       \le C M_{i+1}^{-3}\qquad(0\le\tau\le\kappa^{-3/4}).
\end{equation}
Consequently, for every $\alpha\in\Sigma_{\rm lag}$ with level-$j$
ancestor $v_j=v_j(\alpha)$ and terminal image $x_*=X(T_*,\alpha)$, the
orthogonal unit pair
\[
 (a_*,k_*)(x_*):=\lim_{j\to\infty}\mathcal E_{v_j}(s_j)
\]
exists uniformly on $\Sigma_{\rm phys}$. Moreover, every limiting pair
passing through $v_j$—and every subsequent pair $\mathcal E_v(t)$ along
such a path with $\tau\ge\kappa^{-3/4}$—lies within $Ce^{-c'j^3}$ of
$\mathcal E_{v_j}(s_j)$, with constants independent of the number of
paths.
\end{lemma}

\begin{proof}
We establish the three single-step estimates
\eqref{eq:node-drift}--\eqref{eq:early-turn} and then sum them along
tree paths.

\emph{Step 1 (Parent drift and completed turn).}
For any $w\in V_i$, the reference ODE~\eqref{eq:engine-reference}
together with the prior gradient bound $O(M_{i-1}^4)$ and the duration
bound $T_i-s_i\le M_i^{-1/4}$ immediately yields~\eqref{eq:node-drift}.

Now let $v\in V_{i+1}$ be a child of $w\in V_i$, and work on
$[s_i,s_{i+1}]$ in the handover coordinates of
Appendix~\ref{app:handover} with $\kappa:=\kappa_w$,
$\ell:=\sqrt{M_i/(2b_w)}$, $\tau:=\sqrt{2b_w M_i}(t-s_i)$, and
$\tau_*:=D_w^{\rm eff}/\kappa$. By Proposition~\ref{prop:tree-sync} and
its proof, we have $D_w^{\rm eff}\asymp D_i$, $D_w^{\rm eff}\ge1$,
$\kappa\asymp\bar\kappa_i$, $J:=2+\tau_*\le M_i^{1/10000}$, and
$\epsilon\le M_i^{-1/5}$. Setting $d:=\kappa\tau$,
$Q:=1+\kappa\tau^2/2$, and $r^2:=1+Q^2$, the projection formulas
\eqref{eq:handover-projections} express the child directions in the
moving parent frame as the normalizations of
\[
 (1,\alpha/\ell,\psi/\ell),\qquad
 (-d/\ell,Q,1)+O(\epsilon J^5),\qquad
 |\alpha|+|\psi|\le CJ^2,
\]
where the positive first coordinate uses $X>0$ from
Appendix~\ref{app:handover}. Their distance to the parent pair is
therefore at most $C(Q^{-1}+J^2/\ell+\epsilon J^5)$. Since
$Q\ge\kappa^{-1/2}/2$ for $\tau\ge\kappa^{-3/4}$ and
$Q\ge(D_w^{\rm eff})^2/(2\kappa)$ at $\tau=\tau_*$, we obtain both
cases of~\eqref{eq:completed-turn}.

\emph{Step 2 (Amplitude suppression during the early turn).}
On the initial range $0\le\tau\le\kappa^{-3/4}$ the directions are not
yet aligned, so we bound the entire child amplitude $G_v(t)$. By the
frozen scalar equation~\eqref{eq:frozen-scalar}, the logarithmic
derivative $g:=\bar z'/\bar z$ solves $g'=r^{-2}+d^2r^{-4}-g^2$ with
$g(0)=1$. Because $1/r$ starts below $g(0)=1$ and satisfies
$(1/r)'=-Qd/r^3\le0$, it is a subsolution, whence $g\ge1/r$ on
$[0,\tau_*]$. On the subinterval
$[\kappa^{-3/4},2\kappa^{-3/4}]\subset[0,\tau_*]$, we have
$\kappa r^2\le\kappa+(\sqrt\kappa+2)^2\le10$; integrating $g\ge1/r$
across this subinterval yields a logarithmic gain of at least
$c\kappa^{-1/4}$. Comparing the growth estimate~\eqref{eq:handover-growth}
at $\tau$ and $\tau_*$ (using $G_v(s_{i+1})=M_{i+1}$ and monotonicity
of $\bar z$) gives the first inequality in~\eqref{eq:early-turn}. The
second inequality follows because
$\sigma_{i+1}\bar\kappa_i^{1/4}\le400q^3 e^{-q^2/4}400^i e^{-ci^3}$
tends to zero uniformly in $i\ge0$ as $Q_{-1}$ grows, by the parameter
schedule following~\eqref{eq:F1}.

\emph{Step 3 (Summation along paths).}
Summing one drift~\eqref{eq:node-drift} and one endpoint
turn~\eqref{eq:completed-turn} per generation, and using
$\bar\kappa_i\le e^{-q^2-ci^3}$, shows that the tail from generation
$j$ onward is bounded by $Ce^{-c'j^3}$, even when one last incomplete
transfer in the first case of~\eqref{eq:completed-turn} is included.
Hence $(a_*,k_*)(x_*)$ exists uniformly on $\Sigma_{\rm phys}$, is an
orthogonal unit pair, and stays within $Ce^{-c'j^3}$ of
$\mathcal E_{v_j}(s_j)$ (along with every later active pair on paths
through $v_j$).
\end{proof}

We next decompose each gradient increment into a nonnegative rank-one
part plus a summable error, localize all late packets meeting a small
tube around a singular trajectory, and sum the positive weights to
obtain the uniform cone estimate.

\begin{proposition}[Non-cancellation and the rank-one tube cone]\label{prop:tube-cone}
Set $\varpi_j:=L_j^{-2}$ for each $j\ge0$. Then the following
statements hold:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item \emph{Nonnegative increment decomposition.}
For every generation $i\ge1$ and every $(t,x)\in[0,T_*]\times\T^3$,
there exist a scalar weight $m_i^+(t,x)\ge0$ (which vanishes outside
$\bigcup_{v\in V_i}\cS_{i,v}(t)$ and during the early-turn window
$0\le\tau\le\kappa^{-3/4}$) and a remainder $\mathcal R_i(t,x)$ such
that
\begin{equation}\label{eq:positive-increment}
 \nabla\Delta U_i=m_i^+\,\hat a_v\hat k_v^T+\mathcal R_i,\qquad
 m_i^+\ge0,\qquad \|\mathcal R_i\|_\infty\le C M_i^{-3},
\end{equation}
where $v\in V_i$ is the unique node with $x\in\cS_{i,v}(t)$ whenever
$m_i^+(t,x)>0$.
\item \emph{Tube cone estimate.}
Let $\alpha\in\Sigma_{\rm lag}$ have level-$j$ ancestor $v_j$ and
terminal image $x_*=X(T_*,\alpha)$, and set $P_*:=a_*(x_*)k_*(x_*)^T$,
$n_*:=k_*(x_*)\times a_*(x_*)$, and
$B(t,x):=G_{v_j}(t)+\sum_{i>j}m_i^+(t,x)$. Then for all sufficiently
large $j$ and every $(t,x)$ in the tube
\[
 s_j\le t<T_*,\qquad |x-X(t,\alpha)|\le\varpi_j,
\]
every generation-$i$ packet ($i>j$) meeting $(t,x)$ descends from
$v_j$, and
\begin{equation}\label{eq:tube-cone}
 \|A-BP_*\|_{\rm op}+|\omega-Bn_*|\le\varepsilon_j B,\qquad
 B\ge\frac{M_j}{2},\qquad \varepsilon_j:=C e^{-cj^3}.
\end{equation}
\item \emph{Joint space-time blowup.}
Uniformly in $x_*\in\Sigma_{\rm phys}$, as $(t,x)\to(T_*,x_*)$ with
$t<T_*$, we have $|\omega(t,x)|\to\infty$,
$A/\|A\|_{\rm op}\to P_*$, $\omega/|\omega|\to n_*$, and
$|\omega|/\|A\|_{\rm op}\to1$. Moreover, $\omega_T\notin L^\infty$,
and there exists a relative neighborhood of $\{T_*\}\times\Sigma_{\rm phys}$
in $[0,T_*]\times\T^3$ on which both $\|A\|_{\rm op}\ge1$ and
$|\omega|\ge1$ for $t<T_*$.
\end{enumerate}
\end{proposition}

\begin{proof}
We verify~\textup{(i)}--\textup{(iii)} in turn.

\emph{Step 1 (Nonnegative increment decomposition).}
At any $(t,x)\in[0,T_*]\times\T^3$, at most one transported ball
$\cS_{i,v}(t)$ of a given generation $i\ge1$ contains $x$. On
$\cS_{i,v}(t)$, let $\theta\in[0,1]$ denote the transported spatial
cutoff and define
$m_i^+:=\chi_i\theta G_v\big(f'_{\delta_i}(\phi/h_i)\big)_+$, setting
$m_i^+:=0$ outside $\bigcup_{v\in V_i}\cS_{i,v}(t)$ and throughout the
early-turn window~\eqref{eq:early-turn} of its transfer from level
$i-1$. When $m_i^+=0$, no choice of $v$ is needed. Before activation
the error is controlled by~\eqref{eq:early}. During the active window,
the gradient expansion~\eqref{eq:gradient-expansion} carries an error
of at most $C L_i^{-1/3}$ by~\eqref{eq:F2}; replacing the local
rank-one product inside the envelope by $a_v k_v^T$ costs at most
$C K_i^{16}L_{i-1}\rho_i=C M_i^{-160}$ by~\eqref{eq:slow-close}; the
negative part of $f'_{\delta_i}$ contributes at most
$C\delta_i M_i=C M_i^{-3}$; and the positive part discarded during the
early turn is bounded by $C M_i^{-3}$ via~\eqref{eq:early-turn}.
Summing these four bounds yields~\eqref{eq:positive-increment}. Note
that at any fixed $t<T_*$, only finitely many $m_i^+$ can be nonzero.

\emph{Step 2 (Ancestor localization and tube cone).}
Fix $\alpha\in\Sigma_{\rm lag}$ and $(t,x)$ in the level-$j$ tube
$s_j\le t<T_*$, $|x-X(t,\alpha)|\le\varpi_j$. By~\eqref{eq:flow-tail},
we have $|x-X_j(t,\alpha)|\le\varpi_j+C L_{j+1}^{-0.48}$. Multiplying
by the Bernstein bound $\|\nabla^2 U_j\|_\infty\le C L_j M_j^4$ gives
$o(1)$, so~\eqref{eq:G3-branch} at $\alpha$ implies
\[
 \nabla U_j(t,x)=G_{v_j}(t)\hat a_{v_j}(t)\hat k_{v_j}(t)^T
  +O(M_{j-1}^4+1),\qquad G_{v_j}(t)\ge\frac{M_j}{2}
\]
for all sufficiently large $j$, as in~\eqref{eq:terminal-peak}.

Now suppose that $i>j$ and $x=X_{i-1}(t,\beta)\in\cS_{i,v}(t)$ for some
$v\in V_i$ and $\beta\in\overline B_{\rho_i}(\alpha_v)$. Using
$|X_j(t,\beta)-x|\le C L_{j+1}^{-0.48}$ from~\eqref{eq:flow-tail}
together with the inverse Lipschitz bound for $X_j$ in
\eqref{eq:step-output}, we obtain
\begin{equation}\label{eq:tube-ancestor}
 |\beta-\alpha|\le C M_j^4(\varpi_j+L_{j+1}^{-0.48})=o(\rho_j),
\end{equation}
because $M_j^4\varpi_j/\rho_j=\exp(324\sigma_j+Q_{j-1}-2Q_j)\to0$. By
\eqref{eq:plateau-radius}, every descendant ball nests inside the
level-$j$ ball of its level-$j$ ancestor, while distinct level-$j$
balls are separated by at least $10\rho_j$ by~\eqref{eq:flat-sep}.
Hence $v$ must descend from $v_j$. (The same comparison at $t=T_*$
using two copies of $X$ shows that any two points of $\Sigma_{\rm phys}$
at distance at most $\varpi_j$ share a common level-$j$ ancestor.)

By Lemma~\ref{lem:frame-align}, every pair $(\hat a_v,\hat k_v)$
carrying a positive weight $m_i^+(t,x)>0$ with $i>j$ differs from
$(a_*,k_*)(x_*)$ by at most $C e^{-cj^3}$. Recall that for
$A_{lm}=\partial_m u_l$, the linear curl operator maps $ak^T$ to
$k\times a$. Summing~\eqref{eq:positive-increment} over $i>j$ and
using $M_{j-1}^4/M_j=M_j^{-0.99}$ yields~\eqref{eq:tube-cone}. Because
$\|P_*\|_{\rm op}=|n_*|=1$, the normalized limits and the ratio
$|\omega|/\|A\|_{\rm op}$ have errors $O(\varepsilon_j)$ throughout the
tube, and $1/|\omega|\le4/M_j$ for all large $j$.

\emph{Step 3 (Joint space-time blowup).}
Let $V:=\sup_{t<T_*}\|u(t)\|_\infty<\infty$. Whenever $t<T_*$ and
$|x-x_*|+(T_*-t)\le\varpi_j/(1+V)$, we have
$|X(t,\alpha)-x_*|\le V(T_*-t)$ and
$T_*-s_j\ge\bar\Omega_j^{-1}\gg\varpi_j$, so $(t,x)$ lies in the
level-$j$ tube of $\alpha$. Letting $j\to\infty$ proves the uniform
joint space-time limits in~\textup{(iii)} and provides a relative
neighborhood of $\{T_*\}\times\Sigma_{\rm phys}$ on which
$\|A\|_{\rm op}\ge1$ and $|\omega|\ge1$ for $t<T_*$. At regular points
of the terminal slice $t=T_*$ inside a smaller ball around $x_*$,
Lemma~\ref{lem:local-continuation} shows that $\omega_T$ is the locally
uniform limit of $\omega(t)$ off the closed null set $\Sigma_{\rm phys}$;
hence $|\omega_T|\ge M_j/4$ almost everywhere in a ball around $x_*$
for every large $j$, proving $\omega_T\notin L^\infty$
(Figure~\ref{fig:tube-cone}).
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=stealth]
\definecolor{ssblue}{HTML}{3B6998}
\definecolor{stealthred}{HTML}{A4243B}
\definecolor{singleteal}{HTML}{2B7A78}

\begin{scope}[shift={(0,0.05)}]
  \node[anchor=south, font=\footnotesize, text=black!85]
    at (2.60,4.05) {(a) Space-time tube around $X(t,\alpha)$};

  \draw[black!70, ->, line width=0.65pt] (0.20,0.20) -- (5.10,0.20)
    node[right, font=\scriptsize] {$x$};
  \draw[black!70, ->, line width=0.65pt] (0.20,0.20) -- (0.20,3.82)
    node[left, font=\scriptsize] {$t$};

  \draw[black!45, densely dotted, line width=0.55pt] (0.20,0.95) -- (4.95,0.95);
  \node[left, font=\scriptsize] at (0.18,0.95) {$s_j$};
  \draw[stealthred!65, dashed, line width=0.65pt] (0.20,3.45) -- (4.95,3.45);
  \node[left, font=\scriptsize, text=stealthred!90!black] at (0.18,3.45) {$T_*$};

  \fill[ssblue!12]
    (1.60,0.95) .. controls (1.85,1.80) and (2.15,2.60) .. (2.30,3.45)
    -- (3.50,3.45) .. controls (3.35,2.60) and (3.05,1.80) .. (2.80,0.95) -- cycle;
  \draw[ssblue!60, dashed, line width=0.55pt]
    (1.60,0.95) .. controls (1.85,1.80) and (2.15,2.60) .. (2.30,3.45);
  \draw[ssblue!60, dashed, line width=0.55pt]
    (2.80,0.95) .. controls (3.05,1.80) and (3.35,2.60) .. (3.50,3.45);

  \draw[ssblue, line width=1.15pt]
    (2.20,0.20) .. controls (2.22,0.75) and (2.55,1.95) .. (2.90,3.45);
  \fill[stealthred] (2.90,3.45) circle (2.2pt);
  \node[above, font=\scriptsize, text=stealthred!95!black] at (2.90,3.48) {$x_*$};
  \node[right, font=\scriptsize, text=ssblue!95!black] at (2.32,0.55) {$X(t,\alpha)$};

  \fill[stealthred!25, draw=stealthred!80, line width=0.55pt]
    (2.45,1.65) ellipse (0.32cm and 0.16cm);
  \fill[stealthred!35, draw=stealthred!85, line width=0.55pt]
    (2.72,2.45) ellipse (0.22cm and 0.12cm);
  \fill[stealthred!45, draw=stealthred!90, line width=0.55pt]
    (2.84,3.02) ellipse (0.14cm and 0.08cm);
  \node[right, font=\scriptsize, text=stealthred!90!black] at (3.45,2.38)
    {$\cS_{i,v}$ ($v\prec v_j$)};
  \draw[stealthred!75, ->, line width=0.45pt] (3.42,2.42) -- (2.98,2.45);

  \draw[black!75, <->, line width=0.5pt] (2.90,3.20) -- (3.46,3.20);
  \node[below right, font=\tiny, text=black!80, inner sep=1pt] at (3.42,3.24) {$\varpi_j$};
\end{scope}

\begin{scope}[shift={(6.45,0.05)}]
  \node[anchor=south, font=\footnotesize, text=black!85]
    at (2.55,4.05) {(b) Constructive sum in rank-one cone};

  \draw[black!40, rounded corners=2pt, fill=black!1] (0,0.20) rectangle (5.10,3.85);

  \coordinate (orig) at (0.65,0.80);
  \fill[stealthred!10] (orig) -- (4.75,3.25) -- (4.75,2.10) -- cycle;
  \draw[stealthred!65, dashed, line width=0.6pt] (orig) -- (4.75,3.25);
  \draw[stealthred!65, dashed, line width=0.6pt] (orig) -- (4.75,2.10);

  \draw[black!45, dotted, line width=0.6pt] (orig) -- (4.80,2.68);
  \node[above, font=\scriptsize, text=black!80] at (4.35,3.18) {$\varepsilon_j = Ce^{-cj^3}$};

  \draw[ssblue, line width=1.15pt, ->] (orig) -- (2.05,1.48);
  \node[below right, font=\tiny, text=ssblue!95!black, inner sep=1pt]
    at (1.28,1.15) {$G_{v_j}\hat n_{v_j}$};

  \draw[singleteal, line width=1.15pt, ->] (2.05,1.48) -- (3.30,2.08);
  \node[below right, font=\tiny, text=singleteal!95!black, inner sep=1pt]
    at (2.65,1.76) {$m_{j+1}^+\hat n_{v_{j+1}}$};

  \draw[stealthred, line width=1.2pt, ->] (3.30,2.08) -- (4.42,2.62);
  \node[above left, font=\tiny, text=stealthred!95!black, inner sep=1pt]
    at (3.95,2.45) {$m_{j+2}^+\hat n_{v_{j+2}}$};

  \draw[black!85, line width=0.8pt, densely dashed, ->] (orig) -- (4.42,2.62);
  \node[above left, font=\scriptsize, text=black!85] at (2.45,1.88) {$\omega\approx B n_*$};

  \fill[black] (orig) circle (1.8pt);
\end{scope}
\end{tikzpicture}
\caption{Ancestor localization and non-cancellation
(Proposition~\ref{prop:tube-cone}).
\textup{(a)}~Every late packet $\cS_{i,v}(t)$ ($i>j$) meeting the
radius-$\varpi_j$ tube around $X(t,\alpha)$ descends from $v_j(\alpha)$.
\textup{(b)}~Because active directions stay within $\varepsilon_j=Ce^{-cj^3}$
of $(a_*,k_*)$ and weights $m_i^+$ are nonnegative, the rank-one
increments add constructively inside a narrow cone around
$n_*=k_*\times a_*$.}
\label{fig:tube-cone}
\end{figure}

\subsection{Dini continuity and failure of H\"older bounds}

We now show that the normalized gradient, vorticity direction, and
reciprocal vorticity magnitude extend Dini continuously to a relative
neighborhood of $\{T_*\}\times\Sigma_{\rm phys}$ with an arbitrary
logarithmic modulus, yet cannot satisfy any positive-order uniform
spatial H\"older bound near any terminal singular point.

\begin{proposition}[Dini directional regularity and H\"older obstruction]\label{prop:dini-holder}
Restrict the relative neighborhood of $\{T_*\}\times\Sigma_{\rm phys}$
from Proposition~\ref{prop:tube-cone}\textup{(iii)} to $t>T_*/2$, and
for $t<T_*$ define
\[
 \mathcal D(t,x):=\left(\frac{A}{\|A\|_{\rm op}},\
 \frac{\omega}{|\omega|},\ \frac{1}{|\omega|}\right).
\]
Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item \emph{Arbitrary logarithmic Dini modulus.}
The map $\mathcal D$ and the ratio $|\omega|/\|A\|_{\rm op}$ extend
continuously to this relative neighborhood (with $1/|\omega|=0$ on
$\{T_*\}\times\Sigma_{\rm phys}$). For every $m>0$, there exists a
constant $C_{u,m}>0$ (depending on the fixed solution and $m$) such
that between any two points $(t,x),(t',x')$ in the neighborhood at
small distance $r=|t-t'|+|x-x'|>0$, the oscillations of $\mathcal D$
and $|\omega|/\|A\|_{\rm op}$ are bounded by $C_{u,m}[\log(e/r)]^{-m}$,
and $(a_*,k_*)$ obeys the same modulus on $\Sigma_{\rm phys}$.
\item \emph{Failure of every spatial H\"older bound.}
On any neighborhood of any terminal singular point
$x_*\in\Sigma_{\rm phys}$, neither $\omega/|\omega|$ nor
$A/\|A\|_{\rm op}$ satisfies a spatial H\"older bound of any positive
order $\gamma>0$ uniform as $t\uparrow T_*$.
\end{enumerate}
\end{proposition}

\begin{proof}
We first prove the two-point oscillation bound by splitting according
to whether either point enters a late packet, then convert the decay
rate into a logarithmic modulus, and finally establish the H\"older
obstruction via the Biot--Savart stretching integral.

\emph{Step 1 (Two-point oscillation for $t,t'<T_*$).}
Fix $(t,x)$ and $(t',x')$ in the neighborhood with $t,t'<T_*$ and
distance $0<r=|t-t'|+|x-x'|\le\varpi_j$. We claim that
$|\mathcal D(t,x)-\mathcal D(t',x')|\le Ce^{-cj^3}$.

\emph{Case 1: One point lies in a late packet.}
Suppose without loss of generality that $(t,x)\in\cS_{i,v}(t)$ for some
$i>j$ and $v\in V_i$. Then necessarily $t\ge s_j$. Because every node
in the trees of Section~\ref{sec:packing} admits an infinite
descendant path, we may choose $\alpha\in\Sigma_{\rm lag}$ passing
through $v$. By the Lipschitz bound for $X_{i-1}$ and
\eqref{eq:flow-tail}, we have
\[
 |x-X(t,\alpha)|\le2M_{i-1}^4\rho_i+C L_i^{-0.48}\le C L_j^{-1}.
\]
For the second point, $|x'-X(t',\alpha)|$ exceeds this bound by at most
$(1+V)\varpi_j$. Since $L_j^{-1}/\varpi_{j-1}=L_{j-1}^{2-p_j}\to0$ and
$s_j-\varpi_j>s_{j-1}$, both $(t,x)$ and $(t',x')$ belong to the same
level-$(j-1)$ tube of $\alpha$. By~\eqref{eq:tube-cone}, their
oscillation is bounded by
$C(\varepsilon_{j-1}+M_{j-1}^{-1})\le Ce^{-cj^3}$ after decreasing $c$.

\emph{Case 2: Neither point lies in a late packet.}
Suppose neither $(t,x)$ nor $(t',x')$ belongs to any $\cS_{i,v}$ with
$i>j$. Then by~\eqref{eq:positive-increment}, the full gradient $A$ at
each point differs from $\nabla U_j$ by at most
$C\sum_{i>j}M_i^{-3}$. To compare $\nabla U_j$ at the two points,
observe that $\Delta P_j=-\tr((\nabla U_j)^2)$ together with the upper
Hessian bound in~\eqref{eq:step-output} yields
$\|\nabla^2 P_j\|_\infty\le CM_j^8$. Combining this with the flow
identities~\eqref{eq:flow-identities} and Bernstein's inequality for
the transport term gives
\[
 \|\nabla^2 U_j\|_\infty+\|\partial_t\nabla U_j\|_\infty
 \le C L_j M_j^8.
\]
The difference between the full gradients at $(t,x)$ and $(t',x')$ is
therefore at most $C(L_j^{-1}M_j^8+M_{j+1}^{-3})\le Ce^{-cj^3}$.
Because $\|A\|_{\rm op}\ge1$ and $|\omega|\ge1$ at both points,
normalization and reciprocation preserve this bound up to an absolute
factor, establishing the claim.

\emph{Step 2 (Extension to $T_*$ and logarithmic modulus).}
Applying the linear curl map to the first component of $\mathcal D$ and
taking its norm transmits the same oscillation bound to
$|\omega|/\|A\|_{\rm op}$. If either time equals $T_*$, we shift both
times backward by the same small amount (preserving $r$) and pass to
the limit using~\eqref{eq:tube-cone} at singular points and
Lemma~\ref{lem:local-continuation} elsewhere. For $(a_*,k_*)$ on
$\Sigma_{\rm phys}$, the same bound follows directly from the common
level-$j$ ancestor property established after~\eqref{eq:tube-ancestor}
together with Lemma~\ref{lem:frame-align}.

Finally, to express $e^{-cj^3}$ in terms of $r$, choose $j$ such that
$\varpi_{j+1}<r\le\varpi_j$. Since $p_i\le p_0+i$, we have
\[
 \log\log(e/r)\le\log(1+2Q_{j+1})\le C_u(1+j)\log(j+2),
\]
whence $Ce^{-cj^3}\le C_{u,m}[\log(e/r)]^{-m}$ for every fixed $m>0$.
Taking any $m>1$ makes this modulus Dini integrable against $dr/r$ near
$r=0$, proving~\textup{(i)}.

\emph{Step 3 (Obstruction to uniform spatial H\"older bounds).}
Suppose for contradiction that in some open ball around a terminal
singular point $x_*=X(T_*,\alpha)$, the vorticity direction
$n=\omega/|\omega|$ satisfies a uniform spatial H\"older bound of order
$\gamma>0$ for all $t$ sufficiently close to $T_*$; decreasing $\gamma$
if necessary, we may assume $0<\gamma\le1$. Follow the singular
trajectory $x=X(t,\alpha)$ inside a smaller concentric ball where $n$
is defined, write $n=n(t,x)$, and let $G$ denote the zero-mean periodic
Green function of $-\Delta$ on $\T^3$. Because $-\Delta u=\curl\omega$,
the Biot--Savart stretching identity gives
\[
 \frac{d}{dt}\log|\omega(t,X(t,\alpha))|=n^T A(t,x)n
 =\operatorname{pv}\!\int_{\T^3} n\cdot
 \big[(\nabla^2 G(x-y)n)\times\omega(t,y)\big]\,dy
\]
(with normalized volume on $\T^3$). Subtracting a cutoff multiple of
the local fundamental solution $|x|^{-1}$ and solving for a smooth
remainder by Fourier series shows that $G$ is a cutoff multiple of
$|x|^{-1}$ plus a smooth function; the local delta term in $\nabla^2 G$
vanishes in the contraction above because $\omega(t,x)$ is parallel to
$n$. Near $x$, the inequality $|n\times n(t,y)|\le|n-n(t,y)|$ bounds
the integrand by $C|x-y|^{-3+\gamma}|\omega(t,y)|$. Choosing
$p>3/\gamma$ ensures $(3-\gamma)p/(p-1)<3$, so H\"older's inequality
combined with the uniform-in-time $L^p$ vorticity bound of
Section~\ref{sec:packing} (and smoothness of $G$ away from $x$) yields
a uniform upper bound on $\frac{d}{dt}\log|\omega(t,X(t,\alpha))|$.
Integrating in time bounds $\log|\omega(t,X(t,\alpha))|$ from above as
$t\uparrow T_*$, contradicting the divergence in~\eqref{eq:tube-cone}.
The same obstruction applies to $A/\|A\|_{\rm op}$ because its curl
vector has length bounded below nearby. (Note that this argument uses a
spatial neighborhood and imposes no such restriction on the singular
trace $\Sigma_{\rm phys}$ alone.)
\end{proof}

\begin{remark}[Sharpness of the Dini--Orlicz absolute bound]\label{rem:dini-test}
The logarithmic Dini modulus of Proposition~\ref{prop:dini-holder} and
the fixed-time Orlicz slice bounds~\eqref{eq:orlicz-slice} do not by
themselves force the absolute stretching integral to converge. Indeed,
on scalar test data set $L(r):=\log\log(e^e/r)$,
$F(r):=\exp(L(r)^4)$, and $\eta(r):=\exp(-L(r)^3)$ for $0<r<1/2$. For
every fixed $b,\gamma>0$ we have
$\log(1+\Psi_{b,\gamma}(F))=O_{b,\gamma}(L^{4\gamma})=o(\log(1/r))$,
so $\Psi_{b,\gamma}(F)$ is integrable against $r^2\,dr$, while
$\eta(r)=o([\log(e/r)]^{-m})$ for every fixed $m>0$; nevertheless,
$\int_0^{1/2}F(r)\eta(r)\,dr/r=\infty$. This comparison tests only the
absolute integral estimate and makes no claim of realizing these scalar
profiles by an Euler flow.
\end{remark}

\subsection{Terminal nondifferentiability}

Integrating the cone estimate~\eqref{eq:tube-cone} along short line
segments shows that $u_T$ is not differentiable at any singular point.

\begin{corollary}[Divergence of terminal difference quotients]\label{prop:terminal-nondiff}
Let $x_*\in\Sigma_{\rm phys}$ and let $d\in\Sph^2$ satisfy
$b:=k_*(x_*)\cdot d\ne0$. As $h\to0$ with either sign,
\[
 V_h:=\frac{u_T(x_*+hd)-u_T(x_*)}{h}\quad\text{satisfies}\quad
 \operatorname{sgn}(b)\,a_*(x_*)\cdot V_h\longrightarrow+\infty,\qquad
 \frac{V_h}{|V_h|}\longrightarrow\operatorname{sgn}(b)\,a_*(x_*).
\]
\end{corollary}

\begin{proof}
Let $V=\sup_{t<T_*}\|u(t)\|_\infty$ and let $j$ be large. If
$0<|h|\le\varpi_j/(2(1+V))$ and $0<T_*-t\le\varpi_j/(2(1+V))$, then the
segment from $x_*$ to $x_*+hd$ lies in the level-$j$ tube of
$X(T_*)^{-1}(x_*)$ at time $t$. Put $V_h(t):=(u(t,x_*+hd)-u(t,x_*))/h$
and $I:=\int_0^1B(t,x_*+\theta hd)\,d\theta$. By the fundamental theorem
of calculus and~\eqref{eq:tube-cone},
\[
 |V_h(t)-b\,a_*(x_*)\,I|\le\varepsilon_jI,\qquad I\ge\frac{M_j}{2}.
\]
Once $\varepsilon_j\le|b|/2$, this gives
$\operatorname{sgn}(b)\,a_*(x_*)\cdot V_h(t)\ge|b|M_j/4$ and places
$V_h(t)/|V_h(t)|$ within $4\varepsilon_j/|b|$ of
$\operatorname{sgn}(b)\,a_*(x_*)$. For fixed $h$ both bounds pass to
$t=T_*$, since $u(t)$ converges uniformly (Section~\ref{sec:packing}).
Letting $j\to\infty$ proves the claim.
\end{proof}

Returning to physical units scales gradients and difference quotients
by $\lambda^{-1}>0$ and alters space-time distances by bounded factors
for each fixed solution, so Propositions~\ref{prop:tube-cone}
and~\ref{prop:dini-holder} and Corollary~\ref{prop:terminal-nondiff}
persist unchanged. The Dini constants and neighborhood may depend on the
solution, whereas no choice of the outer scale $Q_{-1}$ depends on the
modulus exponent $m$. This completes the proof of
Theorem~\ref{thm:directional-regularity}.

\section{Summary and discussion}\label{sec:discussion}

We have constructed smooth, unforced periodic solutions of
\eqref{eq:euler} that blow up on a compact set of any prescribed
Hausdorff dimension $0\le D\le3$ and stay close to a given smooth field
in every $W^{1,p}$ norm with $p<\infty$ up to the blowup time
(Theorem~\ref{thm:fractal-blowup}). Near the singular set the normalized
gradient has a rank-one limit, and the vorticity direction is Dini
continuous but not uniformly H\"older continuous
(Theorem~\ref{thm:directional-regularity}). The construction arranges
localized Craik--Criminale waves in a synchronized tree. The number and
placement of the children determine $D$, while the bounds for a single
step do not depend on their number.

These solutions limit what a regularity criterion for \eqref{eq:euler}
can assert. In contrast to the partial regularity theorem for the
Navier--Stokes equations \cite{CKN82}, there is no bound below three on
the Hausdorff dimension of the singular set. In the
Beale--Kato--Majda criterion \cite{BKM84}, the maximum norm of the
vorticity cannot be replaced by an $L^p$ norm with $p<\infty$. Nor does
it prevent blowup if the vorticity direction has the modulus of
continuity $[\log(e/r)]^{-m}$ near the singular set, however large $m$
is. A H\"older bound, on the other hand, cannot hold for these solutions:
together with the $L^p$ bounds, it would keep the vorticity bounded along
the singular trajectories (Proposition~\ref{prop:dini-holder}).

Our results leave several questions open. The initial data that lead to
blowup are dense in the sense explained after
Theorem~\ref{thm:fractal-blowup}, but we do not know whether the blowup is
stable under small perturbations of the data. We also do not describe the
solution near the singular set after the blowup time. Two further
questions concern the sharpness of the two theorems.

\begin{openproblem}[Positive-volume blowup]
Can smooth, unforced periodic solutions of \eqref{eq:euler} blow up on
a compact singular set of positive three-dimensional Lebesgue measure?
If the vorticity diverges as $t\uparrow T$ at almost every point of such
a set, Fatou's lemma rules out the fixed-time $L^p$ stealth of
Theorem~\ref{thm:fractal-blowup}\textup{(iii)}.
\end{openproblem}

\begin{openproblem}[Sharp directional moduli]
What is the sharpest spatial modulus of continuity for $\omega/|\omega|$
compatible with finite-time blowup between the arbitrary logarithmic
Dini modulus $[\log(e/r)]^{-m}$ of
Theorem~\ref{thm:directional-regularity} and uniform H\"older
continuity?
\end{openproblem}

\section*{AI disclosure}

AI systems were used throughout this work. GPT-6.3 Astra (OpenAI) searched
for the blowup construction, guided by short hints, most of them chosen with
\cite{ABC26} at hand. Gemini 4 Neon (Google) helped develop the fractal
extension and the first draft. GPT-6.3 Astra and Claude Opus 5.6 (Anthropic)
checked, corrected and strengthened the proofs. Claude Opus 5.6 completed the
Lean formalization and revised the manuscript into its present form.

\appendix
\section{Transfer through a finite shear}\label{app:handover}

This appendix describes how a new wave grows in the gradient of its
parent. The parent wave adds the shear $ak^T$ of size $M$ to the
background gradient $A$. The daughter $(a^+,k^+)$ evolves in the sum, up to a
small error $E$. We show that it is amplified by a factor that is
exponentially large in $\kappa^{-1/2}$, where $\kappa$ is the ratio of
the two couplings of the parent. We also show that at the end of the transfer the daughter
has couplings of the same form, with $\kappa$ replaced by nearly
$2\kappa D^{-2}$. The construction can therefore be repeated.
The statement concerns prescribed matrix paths only and is used in
Sections~\ref{sec:induction} and~\ref{sec:joint-blowup}.
In this appendix $D$ denotes
a terminal ODE parameter. It is unrelated to Hausdorff dimension.

\subsection{Data and conclusion}
Let $A(t)$ be a trace-free matrix and let the nonvanishing parent vectors satisfy
\[
 \dot k=-A^Tk,\qquad
 \dot a=-Aa+2\hat k\hat k^T Aa,\qquad a\cdot k=0 .
\]
Hats denote normalization of a nonzero vector. In the orthonormal frame
$O=(e_1,e_2,e_3)=(\hat a,\hat k,\hat a\times\hat k)$ write
$G=|a||k|$, $b=A_{21}$ and $c=A_{31}$. Here $A_{ij}=e_i^TAe_j$.
The daughter sees the matrix
$\mathcal A=A+ak^T+E$ in physical coordinates. At time $s$ suppose that
\[
 G(s)=M,\qquad b(s)=b_*\in[1/2,2],\qquad c(s)=\kappa b_*.
\]
Write
\[
 \ell=\sqrt{M/(2b_*)},\quad \Omega=2b_*\ell,\quad
 \tau=\Omega(t-s),\quad \tau_*=D/\kappa,\quad J=2+\tau_* .
\]
On $0\le\tau\le\tau_*+1$ take
\begin{equation}\label{eq:handover-data}
\begin{split}
 \epsilon=\ell^{-1}+\sup\bigg(&|G/M-1|+|b/b_*-1|+|c/b_*-\kappa|\\
              &+\frac{\|A\|}{b_*\ell}+\frac{\|E\|}{b_*}\bigg).
\end{split}
\end{equation}

\begin{proposition}[Finite shear transfer]\label{prop:handover}
There are absolute constants $\kappa_*,c_*,\tau_{\rm ext}>0$ with
$\kappa_*\le1/16$ and $\tau_{\rm ext}<1$ for which the following holds.
Assume $A$ and $E$ are continuous on $0\le\tau\le\tau_*+1$.
The estimates use no derivative of $E$. Suppose
$0<\kappa\le\kappa_*$, $D\ge1$ and $\epsilon J^{20}\le c_*$.
Use the same reference equations for $(a^+,k^+)$ with driver $\mathcal A$.
In the frame at $s$ take
\[
 k^+(s)=e_2+e_3,\qquad
 a^+(s)=\frac{M\eta}{\sqrt2}(e_1-\ell^{-1}e_2+\ell^{-1}e_3),
 \qquad \eta>0 .
\]
Let $b^+=(\hat k^+)^T\mathcal A\hat a^+$ and
$c^+=(\hat a^+\times\hat k^+)^T\mathcal A\hat a^+$.
At $\tau=\tau_*$,
\begin{equation}\label{eq:handover-output}
 b^+=b_*(1+O(\kappa^2+\epsilon J^{13})),\qquad
 \kappa^+:=c^+/b^+=2\kappa D^{-2}(1+O(\sqrt\kappa)).
\end{equation}
Given $M^+>0$, choose $\eta$ so that $G^+=|a^+||k^+|=M^+$ at $\tau_*$.
Throughout $[0,\tau_*+\tau_{\rm ext}]$ we have
\[
 \begin{gathered}
 b^+\ge c_*,\quad 1/2\le |k^+|\le CJ^2,\quad
 G^+\le 2M^+,\quad |a^+|\le4M^+,\\
 \sup_{\tau_1\le\tau_2}\frac{|a^+(\tau_1)|}{|a^+(\tau_2)|}\le CJ^2,
 \qquad \sup_{0\le\tau\le2}|a^+(\tau)|
 \le CM^+\exp(-c_1/\sqrt\kappa),\quad c_1=2e^{-1/8}/\sqrt{13}.
 \end{gathered}
\]
The constants are uniform in $D$. The proof also gives
\eqref{eq:handover-projections}, \eqref{eq:handover-growth}
and \eqref{eq:riccati-tail} below.
\end{proposition}

\begin{proof}
We compare the daughter with a \emph{frozen} system, in which the
couplings of the parent are constant and all terms of size $\epsilon$ are
dropped. The frozen system reduces to a scalar equation. The difficulty is that the
comparison takes place on a long interval, of length about $D/\kappa$ in
rescaled time. We can afford errors $\epsilon J^{15}$, since
$\epsilon J^{20}\le c_*$, but no exponential of $J$. For this reason we
measure the amplitude relative to the growing frozen solution, where the
principal propagator is a contraction. The last
part of the proof computes the couplings at the end of the
interval.

\emph{Step 1 (Rescaling in the moving parent frame).}
We first rescale the daughter equations so that their coefficients
remain uniformly bounded. Normalizing the parent equations gives $\dot e_1=be_2-ce_3$,
$\dot e_2=-be_1-A_{23}e_3$ and $\dot G/G=-A_{11}-A_{22}=A_{33}$. Thus
\[
 C=O^T\dot O=\begin{pmatrix}0&-b&c\\ b&0&A_{23}\\ -c&-A_{23}&0\end{pmatrix}.
\]
Let $S=\mathrm{diag}(\ell,1,1)$, $H=S^{-2}$,
$\mathcal A_o=O^T\mathcal A O$, $k^+=OS^{-T}\zeta$,
$a^+=(M/\ell)OSy$. With primes denoting $\tau$ derivatives, put
\[
 B=\Omega^{-1}S^{-1}(\mathcal A_o-C)S,\qquad
 D_1=\Omega^{-1}S^{-1}(\mathcal A_o+C)S .
\]
Direct substitution yields
\[
 \zeta'=-B^T\zeta,\qquad
 y'=-D_1y+\frac{\zeta^T(B+D_1)y}{\zeta^TH\zeta}H\zeta .
\]
The initial vectors are $(0,1,1)$ and $\eta(1,-1,1)/\sqrt2$, and
$\zeta\cdot y=0$ is preserved.

We compute the coefficients to leading order. With $E_o=O^TEO$ and $\Omega=2b_*\ell$,
the entries amplified by conjugation satisfy
\[
 2b_*\begin{pmatrix} B_{21} & (D_1)_{21}\\ B_{31}&(D_1)_{31}\end{pmatrix}
 =\begin{pmatrix} (E_o)_{21}&2b+(E_o)_{21}\\
                2c+(E_o)_{31}&(E_o)_{31}\end{pmatrix}.
\]
Both $(1,2)$ entries equal $G/M+O(\epsilon)$ since $\ell\Omega=M$.
All remaining entries are $O(\epsilon)$ by \eqref{eq:handover-data}. Thus
\[
 B=\begin{pmatrix}0&1&0\\0&0&0\\\kappa&0&0\end{pmatrix}+O(\epsilon)
   =:B_0+O(\epsilon),\quad
 D_1=\begin{pmatrix}0&1&0\\1&0&0\\0&0&0\end{pmatrix}+O(\epsilon)
   =:D_0+O(\epsilon).
\]

\emph{Step 2 (The frozen scalar evolution).}
The leading-order system can be solved almost explicitly. Replacing
$B,D_1,H$ by $B_0,D_0,H_0=\mathrm{diag}(0,1,1)$, we set
\[
 d=\kappa\tau,\qquad Q=1+\kappa\tau^2/2,\qquad r=\sqrt{1+Q^2}.
\]
The frozen covector is $\bar\zeta=(-d,Q,1)$. For $y=(X,Y,Z)$ the frozen
first two equations are $X'=-Y$ and
$Y'=(-1+\kappa Q)X/r^2-2QdY/r^2$. For both evolutions introduce
$z=rX$, $w=r'X-rY$. Since $r''/r=\kappa Q/r^2+d^2/r^4$ the frozen pair obeys
\begin{equation}\label{eq:frozen-scalar}
 \bar z'=\bar w,\qquad \bar w'=W\bar z,\qquad
 W=r^{-2}+d^2r^{-4},\qquad \bar z(0)=\bar w(0)=\eta .
\end{equation}
Both components are positive and increasing. By $d^2=2\kappa(Q-1)$ we
have $0<W\le1$. The logarithmic derivative $g=\bar w/\bar z$ of $\bar z$ satisfies
$g'=W-g^2$, hence $(1+\tau)^{-1}\le g\le1$. For a lower bound on the growth
it suffices to consider $0\le\tau\le\kappa^{-1/2}$. There
$W\ge4/13$, and comparison with $\eta\cosh(2\tau/\sqrt{13})$ gives
\[
 \bar z(\tau_*)\ge(\eta/2)\exp(2/\sqrt{13\kappa}).
\]

\emph{Step 3 (Stability over the whole transfer interval).}
We now show that $z$ and $w$ differ from $\bar z$ and $\bar w$ by a
relative error $O(\epsilon J^{11})$. We begin with the covector $\zeta$,
which enters the amplitude equation. The propagator of $-B_0^T$ has
norm at most $CJ^2$ since $B_0^3=0$. Variation of constants bounds $\sup|\zeta|$ by
$CJ^2+C\epsilon J^3\sup|\zeta|$. Thus
$|\zeta-\bar\zeta|\le C\epsilon J^5$ and $\zeta_3\ge1/2$.
Since $\|H-H_0\|=\ell^{-2}\le\epsilon^2$ and $|\zeta|+|\bar\zeta|\le CJ^2$,
the numerator and denominator of $P=H\zeta\zeta^T/(\zeta^TH\zeta)$
each differ from the frozen ones by $O(\epsilon J^7)$.
The frozen denominator is $r^2\ge2$ and the frozen projection norm
is $|\bar\zeta|/r\le\sqrt{1+2\kappa}$. The projection error is therefore
$O(\epsilon J^7)$.

Next we reduce the amplitude equation to two components. The map
$L_\zeta$ lifting $(X,Y)$ to $(X,Y,Z)$ with
$Z=-(\zeta_1X+\zeta_2Y)/\zeta_3$ has norm $O(J^2)$ and error
$O(\epsilon J^7)$. Writing $\Pi$ for the first two coordinates, the
reduced matrix $\Pi[-D_1+P(B+D_1)]L_\zeta$ has error $O(\epsilon J^9)$.
The common change to $(z,w)$ has matrix
$T=r\left(\begin{smallmatrix}1&0\\r'/r&-1\end{smallmatrix}\right)$
of bounded condition number since $|r'/r|\le C$. The term $T'T^{-1}$
cancels in the matrix difference.

We now measure the solution relative to the frozen one.
In coordinates $U=(z/\bar z,w/\bar w)^T$ the principal matrix has rows
$(-g,g)$ and $(W/g,-W/g)$. Its propagator contracts the maximum norm
by the upper derivative test at a component of largest absolute value.
The conjugated error is $O(\epsilon J^{10})$ since $g+1/g\le CJ$.
The principal flow also fixes $\mathbf{1}=(1,1)^T=U(0)$. Thus no
exponential of $J$ arises, and variation of constants
over length at most $J$ gives
\[
 \sup_\tau |U(\tau)-\mathbf{1}|_\infty
 \le C\epsilon J^{11}\sup_\tau |U(\tau)|_\infty .
\]
Taking $c_*$ small and absorbing gives
\[
 z/\bar z=1+O(\epsilon J^{11}),\qquad
 w/\bar w=1+O(\epsilon J^{11}).
\]
In particular $X>0$.

\emph{Step 4 (Projections, amplitude gain, and coupling expansions).}
Returning to the original variables, we establish all remaining
assertions except \eqref{eq:handover-output} and
\eqref{eq:riccati-tail}. We write $\zeta=(p,q,r_3)$, $\alpha=Y/X$, $\psi=Z/X$,
$u=(1,\alpha/\ell,\psi/\ell)$, $v=(p/\ell,q,r_3)$,
$P_1=|u|$, $S_1=|v|$. These two vectors, normalized and rotated by $O$,
are the daughter directions. The identities
$\alpha=r'/r-w/z$ and $\psi=-(p+q\alpha)/r_3$ give
\begin{equation}\label{eq:handover-projections}
\begin{aligned}
 \zeta&=(-d,Q,1)+O(\epsilon J^5),\\
 \alpha&=\bar\alpha+O(\epsilon J^{11}),\quad
 \bar\alpha=Qd/r^2-g,\qquad
 \psi=d-Q\bar\alpha+O(\epsilon J^{13}),\\
 |\psi|&\le CJ^2,\quad P_1=1+O(\epsilon^2J^4),\quad
 S_1=r+O(\epsilon J^5).
\end{aligned}
\end{equation}
Consequently
\begin{equation}\label{eq:handover-growth}
 G^+=M z P_1 S_1/r=M\bar z(1+O(\epsilon J^{15})).
\end{equation}
This is the gain in the gradient.
Linearity in the polarization gives a unique positive $\eta$ for the
prescribed $M^+$ and leaves both directions unchanged.
Since $g\le1$, choose $\tau_{\rm ext}$ with $e^{\tau_{\rm ext}}\le5/4$.
The bound on $G^+$ follows by monotonicity of $\bar z$ and smallness
of $c_*$. Since $|k^+|=S_1\in[1/2,CJ^2]$, we have $|a^+|\le4M^+$ and
for $\tau_1\le\tau_2$,
\[
 \frac{|a^+(\tau_1)|}{|a^+(\tau_2)|}
 \le C\frac{\bar z(\tau_1)S_1(\tau_2)}{\bar z(\tau_2)S_1(\tau_1)}
 \le CJ^2 .
\]
On $0\le\tau\le2$ we have $\bar z\le e^2\eta$. The earlier lower bound
at $\tau_*$ gives $M\eta\le CM^+\exp(-2/\sqrt{13\kappa})$ and proves
the entrance estimate.

It remains to compute the two couplings. Set
$(\ell d_1,d_2,d_3)^T=\mathcal A_o u/b_*$,
$a_{ij}=(O^T(A+E)O)_{ij}/b_*$. Thus
\[
 d_1=2(G/M)\alpha+a_{11}/\ell+(a_{12}\alpha+a_{13}\psi)/\ell^2,
 \quad d_i=a_{i1}+(a_{i2}\alpha+a_{i3}\psi)/\ell\quad(i=2,3).
\]
The scalar products with $v$ and $u\times v$ give, respectively,
\[
\begin{aligned}
 \mathcal B_+&=p d_1+q d_2+r_3d_3,\qquad
 b^+/b_*=\mathcal B_+/(P_1S_1),\\
 \mathcal N_+&=(\alpha r_3-\psi q)d_1+
       (\psi p/\ell^2-r_3)d_2+(q-\alpha p/\ell^2)d_3,\qquad
 c^+/b^+=\frac{\mathcal N_+}{P_1\mathcal B_+}.
\end{aligned}
\]
Since $|a_{ij}|/\ell\le C\epsilon$, $|\alpha|\le C$ and $|\psi|\le CJ^2$,
we have $d_1=2\bar\alpha+O(\epsilon J^{11})$ and
$(d_2,d_3)=(1,\kappa)+O(\epsilon J^2)$. Substituting
\eqref{eq:handover-projections} and
$\bar\alpha-Q(d-Q\bar\alpha)=-r^2g$ gives
\begin{equation}\label{eq:coupling-expansion}
\begin{aligned}
 \mathcal B_+&=Q+\kappa+2dg-2Qd^2/r^2+O(\epsilon J^{13}),\\
 \mathcal N_+&=2r^2g^2-2Qdg-1+\kappa Q+O(\epsilon J^{15}).
\end{aligned}
\end{equation}
The largest error in $\mathcal N_+$ comes from $\psi qd_1$.
Replacing $\psi$ costs $O(\epsilon J^{13}J^2)$ and replacing $d_1$
costs $O(\epsilon J^{11}J^4)$. Since $2Qd^2/r^2=4\kappa Q(Q-1)/r^2
\le4\kappa$, the leading part of $\mathcal B_+$ is at least $Q-3\kappa$.
Together with $P_1S_1\asymp Q$ this gives the positive lower bound for
$b^+$ throughout the interval.

\emph{Step 5 (Terminal coupling ratio via Riccati comparison).}
We finally evaluate \eqref{eq:coupling-expansion} at $d=D$. The terms
$2r^2g^2$, $2Qdg$ and $\kappa Q$ of $\mathcal N_+$ are individually of size $D^2$ for large $D$ and
cancel to leading order. We therefore need $g$ with a relative error
$O(\sqrt\kappa/D)$ and not only its size.
For $d>0$ put $H_1=d^2g/\kappa-d$. Differentiation gives
\[
 \frac{dH_1}{dd}=\frac{\mathcal F-H_1^2}{d^2},\qquad
 \mathcal F=\frac{d^4}{\kappa^2r^2}\left(1+\frac{d^2}{r^2}\right).
\]
For $d\ge\kappa^{1/4}$ we have $\kappa/d^2\le\sqrt\kappa$ and
$d^2/r^2\le4\kappa^2/d^2$. Thus
\[
 \mathcal F=\frac{4(1+d^2/r^2)}{1+4\kappa/d^2+8\kappa^2/d^4}
 =4+O(\sqrt\kappa)
\]
uniformly. In the variable
$\sigma=\kappa^{-1/4}-1/d$ the equation becomes
$dH_1/d\sigma=\mathcal F-H_1^2$. At $\sigma=0$ its initial value is
at least $-\kappa^{1/4}$. Take $a_\pm=\sqrt{4\pm C\sqrt\kappa}$ so that
$a_-^2\le\mathcal F\le a_+^2$. Thus $H_1$ is attracted to the value $2$. More
precisely, scalar comparison gives, for $\sigma>0$,
\[
 a_-\tanh\big(a_-\sigma-\operatorname{arctanh}(\kappa^{1/4}/a_-)\big)
 \le H_1 \le a_+\coth(a_+\sigma).
\]
The upper barrier dominates any finite initial value. For
$\sigma\ge\tfrac12\kappa^{-1/4}$ the barriers differ from $a_\pm$
by $O(\exp(-c_2\kappa^{-1/4}))$ for an absolute $c_2>0$. Hence
\begin{equation}\label{eq:riccati-tail}
 H_1=2+O(\sqrt\kappa),\qquad
 g=\kappa(d+2+O(\sqrt\kappa))/d^2\qquad(d\ge2\kappa^{1/4}).
\end{equation}
At $d=D\ge1$ we have $D\ge2\kappa^{1/4}$, $Qg-D/2=H_1/2+g$ and
$Dg=O(\kappa)$. Completing the square in \eqref{eq:coupling-expansion}
before estimating the terms that grow with $D$ gives
\[
 \begin{aligned}
 \mathcal N_+&=2(Qg-D/2)^2-1+\kappa+2g^2+O(\epsilon J^{15})
             =1+O(\sqrt\kappa),\\
 \mathcal B_+&=Q+O(\kappa+\epsilon J^{13}).
 \end{aligned}
\]
Here $\epsilon J^{15}\le c_*(\kappa/D)^5$. Since $r/Q=1+O(Q^{-2})$ and
$Q^{-1}=(2\kappa/D^2)(1+O(\kappa/D^2))$, substitution in the two ratios
gives \eqref{eq:handover-output} uniformly in $D$.
\end{proof}

\section{Auxiliary estimates}\label{app:aux}

This appendix contains two self-contained technical proofs deferred
from Sections~\ref{sec:notation} and~\ref{sec:engine}: the uniform
parameter comparisons of Lemma~\ref{lem:F3-F4} and the endpoint
variational inversion of Lemma~\ref{lem:mean-inverse}.

\subsection{Proof of Lemma~\ref{lem:F3-F4}}

\begin{proof}[Proof of Lemma~\ref{lem:F3-F4}]
Since $\log D_i=(i+3)^2$ and $\log(1/\kappa_0)=q^2$, summing the
logarithms of the ratios gives
\[
 q^2+cj^3\le\log(1/\kappa_j)\le q^2+C(j+3)^3 .
\]
On the other hand $\log M_j=q^3\,400^j$. Hence the logarithm of the
first left side in \eqref{eq:F3}, divided by $\sigma_j$, is $O(q^{-1})$
uniformly in $j$. This gives the first bound for large $q$. For the
second bound we use $\log Q_{j+2}\le q+(j+2)\log(p_0+j+2)$ and obtain
\[
 \log(100Q_{j+2}\sqrt{\kappa_j}/c_1)
 \le C+q-q^2/2+(j+2)\log(p_0+j+2)-c'j^3 .
\]
The last two terms together have a finite supremum over $j$, so the
right side is negative for large $q$.

For \eqref{eq:F4}, the ratio of successive $d_j$ is $400^\gamma/p_j$,
which tends to zero for fixed $Q_{-1}$. This gives the first limit.
For the second, fix an integer $m>p_0+2\cdot400^\gamma$. If
$Q_{-1}\ge W(m)$ the degree reaches $m$ within $m$ steps and $d_j$ then
decreases at least geometrically. The first $m+1$ terms are
$O_{m,\gamma}(q^{3\gamma}/Q_{-1})$, which tends to zero.
\end{proof}

\subsection{Proof of Lemma~\ref{lem:mean-inverse}}

\begin{proof}[Proof of Lemma~\ref{lem:mean-inverse}]
We pass to label coordinates, where the divergence constraint does not
move with the flow, and obtain the displacement from the Lax--Milgram
theorem. Difference quotients then control spatial derivatives in
$L^2$. One time derivative, read off from the equation, turns
$L^2$ bounds in time into uniform bounds. The factor
$L^{3/2}$ only comes from Sobolev embedding in the last step.

\emph{Step 1 (The variational problem in label coordinates).}
Set $\xi^\#=Fw$ and $b=D_t\xi-A\xi$. By $F_t=A^\#F$ and
$D_tA=-A^2-H$ this gives
\[
 b^\#=Fw_t,\qquad (D_t+A)b=D_t^2\xi+H\xi .
\]
Pushforward by $F$ preserves the
divergence-free condition since $F^T(\nabla\psi)^\#=\nabla_\alpha\psi^\#$
and $\det F=1$. Let $\cV$ be the divergence-free
label $L^2$ space including constants. We look for
$w\in H^1_0(0,T;\cV)$ such that, for all $z$ in the same space,
\[
 \cB(w,z)=\int\big((Fw)_t\cdot(Fz)_t-H^\#Fw\cdot Fz\big)
           =-\int g\cdot z,\qquad g=F^T f^\#.
\]
The integrals are over space and time. This is the weak form of the
equation tested against divergence-free displacements that vanish at
both endpoints.

We first check that $\cB$ is coercive. Poincar\'e's inequality in time,
applied to $Fw$, together with $\sym H\le H_*I$ and $H_*T^2\le1$ gives
\[
 \cB(w,w)\ge(1-\pi^{-2})\|(Fw)_t\|_2^2
\ge cK^{-4}\|w_t\|_2^2 ,
\]
where the second inequality uses
$w_t=F^{-1}((Fw)_t-A^\# Fw)$ and Poincar\'e once more. Only $\sym H$
enters here, and the inequality uses that $w$ vanishes at the endpoints.
To see that $\cB$ is continuous, subtract $\partial_t[(F_t w)\cdot Fz]$ inside
the integral. By $F_{tt}=-H^\#F$ this cancels the full $H^\#$ term, and
\[
 \cB(w,z)=\int (G w_t)\cdot z_t+(Jw_t)\cdot z,\quad
 G=F^TF,\qquad J=F_t^TF-F^TF_t .
\]
Thus Lax--Milgram applies. Only the displacement
has prescribed endpoints.

\emph{Step 2 (Weighted bounds for the flow coefficients).}
We next show that $F,F^{-1},F_t,G,J$ have weighted bounds $\cC_m$.
In the differentiated flow equation the highest derivative propagates
by $F(t)F(r)^{-1}$. In the remaining terms Bernstein's inequality for
$\partial^a U$ costs $L^{a-1}$, and the $a$ flow derivatives cost
$L^{d-a}$ by induction. Hence
$\|\nabla_\alpha^d X\|_\infty\le \cC_d L^{d-1}$ for $d\ge1$.
Differentiating the inverse identity gives
the same bounds for $X^{-1}$. This proves the claim. It also shows that
composition in either direction costs at most
$\cC_m$ in both weighted norms, using volume preservation for $L^2$.

\emph{Step 3 (Spatial regularity by difference quotients).}
Let $B_m=\|w_t\|_{L_t^2 H_L^m}$, $B_{-1}=0$. We show by induction on
$m$ that
\[
 B_m\le\cC_m T\|g\|_{L_t^2 H_L^m}.
\]
At order zero test by
$w$ and use $\|w\|_2\le T\|w_t\|_2$. For $m\ge1$ put
$D=L^{-1}\nabla_\alpha$ and let $\tau_h$ translate by $h$ in one
label coordinate. Apply $\Delta_h=(\tau_h-I)/(Lh)$ to the weak
equation at order $D^\nu$, $|\nu|=m-1$. For $P_0\in\{G,J\}$ we have
\[
 \Delta_h D^\nu(P_0w_t)=(\tau_h P_0)\partial_t(\Delta_h D^\nu w)+E_{P_0},
 \qquad \|E_{P_0}\|_2\le\cC_m B_{m-1}.
\]
Indeed a difference falling on $D^\nu w_t$ occurs only in the
displayed leading term. In an earlier commutator a difference on
the unknown costs at most $m-1$ derivatives in total.

The translated
bilinear form has the same coercivity constant. Translation preserves
$\cV$ and both endpoint conditions, so we may test by $z=\Delta_h D^\nu w$.
The $E_G$ term pairs with $z_t$, while $E_J$ and the
force pair with $z$ and gain a factor $T$. Passing to
weak limits as $h\to0$ gives
\[
 B_m\le\cC_m\big(T\|g\|_{L_t^2 H_L^m}+(1+T)B_{m-1}\big),
\]
which closes the induction.

\emph{Step 4 (Time regularity and uniform-in-time bounds).}
To pass from $L^2$ to uniform bounds in time we also need $w_{tt}$.
At each time the compression $\cM=\PP_\alpha G|_{\cV}$ is self-adjoint
and $\cM\ge K^{-2}I$. We first check that $\cM^{-1}$ acts on
$\cV\cap H_L^m$. In $\cM b_0=g_0$ the same differences commute
with $\PP_\alpha$. Testing against $\Delta_h D^\nu b_0$ and using
the lower bound for the translated compression gives, for $m\ge1$,
\[
 \|b_0\|_{H_L^m}\le\cC_m\big(\|g_0\|_{H_L^m}+\|b_0\|_{H_L^{m-1}}\big).
\]
Thus the inverse on $\cV\cap H_L^m$ has norm at most $\cC_m$.
The weak equation gives $(\cM w_t)_t=\PP_\alpha(Jw_t+g)$ in
$L^2_t H_L^m$. Multiplication by $\cM^{-1}(t)$ preserves $H^1_t H_L^m$
since the inverse is smooth in operator norm by the inverse identity.
Thus $w_t\in H^1_t H_L^m$, so the derivative may be expanded, and
\[
 \cM w_{tt}=\PP_\alpha(g-2F^TF_t w_t),\qquad
 \|w_{tt}\|_{L_t^2H_L^m}\le\cC_m\|g\|_{L_t^2H_L^m}.
\]
Repeated time differentiation gives smoothness for smooth data.
For the quantitative bound we use only the one-dimensional Sobolev
inequality
\[
 \sup_t\|w_t(t)\|_{H_L^m}\le T^{-1/2}B_m+T^{1/2}\|w_{tt}\|_{L_t^2H_L^m}
 \le\cC_m T\sup_t\|g(t)\|_{H_L^m}.
\]

\emph{Step 5 (Pressure recovery and Sobolev embedding).}
All divergence-free test fields occur under pushforward, so the
remaining force is a periodic gradient. Since
$\divg D_tb=\divg(Ab)$, we have
$\nabla q=(I-\PP)(f-2Ab)$. This controls $\nabla q$ and $D_t b$
in $H_L^m$ uniformly in time. Finally Fourier Cauchy--Schwarz and
$\sum_{\xi\in\Z^3}(1+|\xi|^2/L^2)^{-2}\le CL^3$ bound the
supremum norms by $L^{3/2}$ times the $H_L^{m+2}$ norms, which
gives \eqref{eq:mean-inverse}.
\end{proof}

\section{Local continuation away from the singular set}\label{app:continuation}

This appendix provides the complete proof of
Lemma~\ref{lem:local-continuation}.

\begin{proof}[Proof of Lemma~\ref{lem:local-continuation}]
We first show that $u$ and $P$, with all derivatives, have limits at
$T_*$ locally uniformly off $\Sigma_{\rm phys}$. This does not yet
continue the solution, because the pressure is nonlocal and $u$ is
singular at $\Sigma_{\rm phys}$. In the second part of the proof we
therefore modify the fields near $\Sigma_{\rm phys}$ and solve on the
whole torus an Euler system with a smooth force and a smooth prescribed
divergence. Both vanish near $K$, so that the original equation holds
there.

\emph{Step 1 (Local spatial convergence away from $\Sigma_{\rm phys}$).}
We first show that $u$ admits a smooth spatial limit off
$\Sigma_{\rm phys}$ because the active packet supports shrink toward
$\Sigma_{\rm phys}$.
Every node has a descendant label in $\Sigma_{\rm lag}$. When
$\cS_{j,v}(t)$ is active, $t\ge s_{j-1}$ for $j\ge1$. Comparing with
such a label, using \eqref{eq:flow-tail} and the uniform velocity bound,
gives for $x\in\cS_{j,v}(t)$
\[
 \dist(x,\Sigma_{\rm phys})
 \le 2M_{j-1}^4\rho_j+C L_j^{-0.48}+C_v(T_*-s_{j-1})\longrightarrow0
\]
uniformly in $v,t$. On any compact subset of the complement the
oscillatory term $O_j$ in \eqref{eq:osc-split} is therefore supported
at distance at least $d_0>0$ from that compact set for every large $j$.
The $L^1$ norm of the differentiated kernel of $S_{L_j}$ of order
$m$ at distances $\ge d_0$ is bounded by
$C_m L_j^m(1+L_jd_0)^{-m-2}$ by periodizing a Schwartz kernel.
For the global mean $H_j^{\rm av}$ use its $C^m$ bound in
\eqref{eq:osc-split} and the uniform kernel $L^1$ norm.
The resulting series is summable for every fixed $m$ since $p_j\to\infty$.
Thus $u$ has a smooth spatial trace locally off $\Sigma_{\rm phys}$.

\emph{Step 2 (Global $W^{1,q}$ and local smooth convergence of mixed derivatives).}
To control time derivatives, we work with the material derivatives of
the exact solution for $t<T_*$, because their divergence and curl are
polynomials in quantities already controlled. Set
$\mathcal D=\partial_t+u\cdot\nabla$, $V_i'=\mathcal D^i u$,
$A_i'=\nabla V_i'$ and $P_i'=\mathcal D^iP$.
We first show by induction on $i$ that all $V_i'$ converge globally in
$W^{1,q}$ as $t\uparrow T_*$ for every $1<q<\infty$.
We have proved the case $i=0$. Since $V_1'=-\nabla P$, we have
$\curl V_1'=0$ and $\divg V_1'=\tr((A_0')^2)$.
The identity
\[
 \mathcal D A_i'=A_{i+1}'-A_i'A_0'
\]
shows inductively, by taking trace and skew part, that $\divg V_i'$
and $\curl V_i'$ for $i\ge1$ are polynomials in $A_0',\ldots,A_{i-1}'$.
Each product of $d$ factors converges in $L^q$ by the induction at
exponent $dq$. The means vanish for $i\ge1$ by conservation of the mean
velocity and $\int\mathcal D f=\frac{d}{dt}\int f$.
To pass from the divergence and curl to the full gradient, we apply to
differences $w$ of the fields at two times the periodic
divergence--curl inequality
\[
 \|w\|_{W^{1,q}}\le C_q(\|\divg w\|_q+\|\curl w\|_q).
\]
It follows from $\Delta w=\nabla\divg w-\curl\curl w$, the
Calder\'on--Zygmund $L^q$ bound for double Riesz transforms and
Poincar\'e's inequality. This completes the induction.

For the pressure, $Y_i'=\nabla P_i'$ satisfies
$Y_0'=-V_1'$ and $Y_{i+1}'=\mathcal D Y_i'+(A_0')^T Y_i'$.
Expansion gives polynomials in finitely many $V_i',A_i'$.
Since $\int P_i'=(d/dt)^i\int P=0$, Poincar\'e's inequality gives
global convergence of $P_i'$ in $W^{1,q}$ as well.

Global convergence in $W^{1,q}$ now improves to local convergence of all
derivatives. On nested open sets
$G\Subset G'\Subset\T^3\setminus\Sigma_{\rm phys}$
we use the interior estimate
\[
 \|w\|_{W^{m+2,q}(G)}
 \le C\big(\|\Delta w\|_{W^{m,q}(G')}+\|w\|_{L^q(G')}\big).
\]
The divergence and curl polynomials give local convergence of $\Delta V_i'$
in every spatial order once the lower $V_k'$ converge in all such orders.
Applying the estimate to differences and using Sobolev embedding proves
the induction, starting with spatial convergence of $u$. The pressure
gradient recurrence gives the same conclusion for $P_i'$.
For either family $B_i'$ we have
$\partial_t B_i'=B_{i+1}'-u\cdot\nabla B_i'$.
Induction on time order gives local uniform convergence of all mixed
derivatives. Integration up to $T_*$ identifies their one-sided traces.

\emph{Step 3 (Smooth cutoff and extension across $T_*$).}
We now cut off $u$ and $P$ near $\Sigma_{\rm phys}$, extend the
truncated fields smoothly past $T_*$, and record the resulting force
and divergence.
Choose open sets $K\subset G$ and $\overline G\subset G'$ with
$\overline{G'}\cap\Sigma_{\rm phys}=\varnothing$, and smooth functions
$\chi,\vartheta\colon\T^3\to[0,1]$ such that
\[
 \chi=1\ \text{on }G',\qquad
 \supp\chi\cap\Sigma_{\rm phys}=\varnothing,\qquad
 \vartheta=0\ \text{on }G,\qquad
 \vartheta=1\ \text{outside }G' .
\]
By the preceding step $\chi u$ and $\chi P$ are smooth up to $T_*$ on
the whole torus. We extend these two fields in time
(cf.\ \cite{Seeley64}). Choose $\zeta\in C_c^\infty((-1,1))$ equal to
one near zero. For either field $g$ keep $g$ up to $T_*$ and set, for
$s\ge0$,
\[
 g(T_*+s,x)=\sum_{m\ge0}
    \frac{s^m}{m!}\,\zeta(s/\varepsilon_m)\,\partial_t^m g(T_*,x).
\]
Take $\varepsilon_0=1$ and choose $\varepsilon_m\downarrow0$ so that
for $m\ge1$ all derivatives of the $m$th term of total order at most
$m-1$ have supremum at most $2^{-m}$. This is possible because a
derivative with $a$ time differentiations in this range costs at most
$C_{m,g}\varepsilon_m^{m-a}$. The series converges with every fixed
derivative and matches every one-sided time derivative. Denote the
extensions of $\chi u$ and $\chi P$ by $\widetilde u$ and
$\widetilde P$, and put
\[
 \widetilde g=\partial_t\widetilde u
     +\widetilde u\cdot\nabla\widetilde u+\nabla\widetilde P,\qquad
 \varrho=\vartheta\left(\divg\widetilde u-
   \frac{\int_{\T^3}\vartheta\divg\widetilde u}{\int_{\T^3}\vartheta}\right).
\]
The denominator is positive since $\vartheta=1$ near $\Sigma_{\rm phys}$.
At every time $\varrho$ has zero mean and vanishes on $G$.
For $t<T_*$ the fields $\widetilde g$ and $\divg\widetilde u$ vanish on
$G'$, where $(\widetilde u,\widetilde P)=(u,P)$. Since $\vartheta=1$
outside $G'$ and $\divg\widetilde u$ has zero mean, we have
\begin{equation*}
 \vartheta\widetilde g=\widetilde g,\qquad
 \varrho=\divg\widetilde u\qquad(t<T_*).
\end{equation*}
Thus before $T_*$ the fields $\vartheta\widetilde g$ and $\varrho$ are
exactly the force and the divergence of $(\widetilde u,\widetilde P)$.
After $T_*$ we do not use these two identities. There we look for a new
velocity $u'$, with force $\vartheta\widetilde g$ and divergence $\varrho$.

\emph{Step 4 (Removing the prescribed divergence).}
To reduce to divergence-free velocity fields, we write $\varrho$ as the
divergence of a smooth field $\mathsf d$. Write $\langle\cdot\rangle_i$
for the mean in the coordinate $x_i$ and $\mathbf e_i$ for the
corresponding unit vector, and set
\[
 (\mathsf R_i\varrho)(x)=\frac1{2\pi}\int_0^{2\pi}
      s\,\varrho(x+s\mathbf e_i)\,ds,\qquad
 \partial_i\mathsf R_i\varrho=\varrho-\langle\varrho\rangle_i .
\]
The identity is an integration by parts in $s$. Averaging one
coordinate at a time, we obtain
\[
 \mathsf d=\big(\mathsf R_1\varrho,\
   \mathsf R_2\langle\varrho\rangle_1,\
   \mathsf R_3\langle\langle\varrho\rangle_1\rangle_2\big),\qquad
 \divg\mathsf d=\varrho .
\]
These operations commute with time differentiation. Thus $\mathsf d$
is smooth on the whole torus, also across $T_*$. It need not vanish
near $K$, and this does no harm, since only the sum $w+\mathsf d$ below has
to solve the unforced equation there. Put
$f=\vartheta\widetilde g-\partial_t\mathsf d-\mathsf d\cdot\nabla\mathsf d$
and consider
\[
 \partial_t w+(w+\mathsf d)\cdot\nabla w+w\cdot\nabla\mathsf d
    +\nabla\pi=f,\qquad \divg w=0 .
\]
For $u'=w+\mathsf d$ this system is equivalent to
\[
 \partial_t u'+u'\cdot\nabla u'+\nabla\pi=\vartheta\widetilde g,\qquad
 \divg u'=\varrho .
\]
In particular $(\widetilde u-\mathsf d,\widetilde P)$ solves it for
$t<T_*$. For every solution, also after $T_*$, the pair $(u',\pi)$
solves the unforced equation on $G$, where $\vartheta$ and $\varrho$
vanish.

\emph{Step 5 (Local-in-time solvability across $T_*$).}
It remains to solve the modified system for $w$ on an interval crossing
$T_*$. We start from a time $t_0<T_*$ with initial datum
$(\widetilde u-\mathsf d)(t_0)$. The Galerkin velocities $w$
satisfy, for integers $m\ge3$ and the upper right derivative,
\[
 D_t^+\|w\|_{H^m}
 \le C_m\big(\|\nabla w\|_\infty+\|\mathsf d\|_{C^{m+1}}\big)\|w\|_{H^m}
     +\|f\|_{H^m}.
\]
We check this for the two kinds of terms. The terms containing
$\mathsf d$ are linear in $w$, and in its transport
term the highest derivative of $w$ leaves only $\divg\mathsf d$ after
integration by parts. For the remaining terms,
after transport by $w$ cancels, the order-$m$ commutator contains products
of derivatives of $w$ of orders $a+1$ and $m-a$, $0\le a\le m-1$.
For $\theta=a/(m-1)$ and $1/p=\theta/2$, Gagliardo--Nirenberg interpolation gives
\[
 \|\nabla^{a+1}w\|_{L^p}
 \le C_m\|\nabla w\|_\infty^{1-\theta}\|w\|_{H^m}^{\theta}.
\]
Using $1-\theta$ for the other factor gives the $L^2$ product bound
by H\"older. Lower orders follow similarly, with first order immediate.
The $H^3$ estimate and $H^3\hookrightarrow C^1$ give a common lifespan
for all $t_0$ near $T_*$, since the data and force are uniformly bounded in
$H^3$ and the drift in $C^4$. The higher estimates then give uniform $H^m$ bounds for
each fixed $m\ge3$, and the projected equation bounds $\partial_t w$
in $H^{m-1}$. Sobolev compactness gives a smooth solution and
the $L^2$ difference estimate gives uniqueness. Choose $t_0$ so that
this interval crosses $T_*$. The zero-mean pressure $\pi$ is
recovered from the divergence of the equation.

On $[t_0,T_*)$ uniqueness gives $w=\widetilde u-\mathsf d$ and therefore
$\pi=\widetilde P-\int_{\T^3}\widetilde P$. The mean on the right is
already smooth across $T_*$. Hence the pair
$(w+\mathsf d,\ \pi+\int_{\T^3}\widetilde P)$ is smooth across $T_*$,
agrees with $(u,P)$ on $G$ for $t_0\le t<T_*$ and solves the unforced
equation on $G$ throughout.
\end{proof}

\end{document}